\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype,xcolor}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage[unicode,colorlinks=true,allcolors=magenta,linkcolor=blue,
  citecolor=magenta,urlcolor=blue,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Matthew Rosenzweig},pdftitle={The Chen\textendash{}Holmer cycle regularity hypothesis in the derivation of the Boltzmann equation from quantum many-body dynamics}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cL}{\mathcal L}
\newcommand{\pa}{\partial}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}

\allowdisplaybreaks[2]
\newcommand{\br}[1]{\langle #1\rangle}
\newcommand{\id}{\mathrm{id}}
\newcommand{\cH}{\mathcal H}
\newcommand{\Op}{\operatorname{Op}}
\newcommand{\wh}{\widehat}
\newcommand{\bfx}{\mathbf x}
\newcommand{\bfv}{\mathbf v}
\newcommand{\bfu}{\mathbf u}
\newcommand{\bfq}{\mathbf q}
\newcommand{\bfp}{\mathbf p}
\newcommand{\bfy}{\mathbf y}
\newcommand{\bfX}{\mathbf X}
\newcommand{\B}{\mathcal B}

\title[The Chen--Holmer cycle regularity hypothesis]{The Chen--Holmer cycle regularity hypothesis\\
in the derivation of the Boltzmann equation\\
from quantum many-body dynamics}
\author[M. Rosenzweig]{Matthew Rosenzweig}
\thanks{I am an ``author'' in the armchair sense. I directed the work,
and OpenAI's Astra-6.3 wrote the paper.}
\thanks{M.R. was supported by NSF grants DMS-2441170, DMS-2345533, and
DMS-2342349. This work was supported in part by a grant of access to
OpenAI models through the ChatGPT for Academic Researchers program.}
\address{Matthew Rosenzweig, Carnegie Mellon University,\newline
Department of Mathematical Sciences, Pittsburgh, PA}
\email{mrosenz2@andrew.cmu.edu}
\urladdr{\url{https://matthewrosenzweigwork-max.github.io/}}
\date{January 2, 2027}

\begin{document}

\begin{abstract}
In their work on the derivation of the classical Boltzmann equation
from quantum many-body dynamics in the weak coupling limit, Chen and
Holmer~\cite{CH} introduced the \emph{cycle regularity condition} on the reduced
density matrices. We show that if the two-particle marginal alone
satisfies this condition on a fixed time interval, then the limiting
one-particle distribution solves the free transport equation on that
interval. For a nonzero, real-valued, even Schwartz interaction, we
obtain two obstructions to cycle regularity even when the Boltzmann
and free transport evolutions coincide, as for a global Maxwellian.
For tensor product initial data, we prove a quantitative lower bound
for the growth of the cycle norms on the microscopic time scale,
assuming that the initial one-particle Wigner functions satisfy
suitable weighted Sobolev bounds and have a nonzero weak limit.
We next allow for correlations in the initial state. Assuming the
cycle regularity condition at every fixed level and nonnegativity of
the full Wigner function throughout the time interval, we show that
a nonzero weak limit of the initial one-particle Wigner functions
forces all sufficiently high velocity moments of the first marginal
to diverge uniformly in time. If the number of spatial derivatives
per particle exceeds five quarters, the weak limit is necessarily zero.
\end{abstract}
\maketitle

\section{Introduction}\label{s:intro}

The Boltzmann equation
\begin{equation}\label{boltz}
 \begin{cases}
 \pa_t f+v\cdot\nabla_x f=Q(f,f),\\
 f|_{t=0}=f_0,
 \end{cases}
 \qquad (t,x,v)\in [0,T]\times\R^3\times\R^3
\end{equation}
describes the evolution of the one-particle distribution function
of a dilute gas undergoing binary collisions. We are interested here
in the derivation of \eqref{boltz} from the Schr\"odinger equation
in the weak coupling limit. In this setting, the collision operator
is given by
\begin{equation}\label{collision}
 \begin{aligned}
 Q(f,g)(v)&\coloneqq\int_{\R^3\times\mathbb S^2}
 K(q)\big(f(v-q)g(w+q)-f(v)g(w)\big)\dd w\dd\omega,\\
 K(q)&\coloneqq\frac{|q|}{8\pi^2}|\wh\phi(q)|^2,\qquad
 q\coloneqq((v-w)\cdot\omega)\omega,
 \end{aligned}
\end{equation}
where $\phi$ is the pair interaction, $d\omega$ denotes surface
measure, and we have suppressed the common dependence on $(t,x)$
in the right-hand side of \eqref{collision}. Here and throughout
this article, our convention for the Fourier transform is
$\wh b(\xi)=\int e^{-\ii x\cdot\xi}b(x)\dd x$.

We emphasize that \eqref{boltz} is the \emph{classical} Boltzmann
equation, with the quantum mechanical cross section given by the
Born approximation (see \cite{B04} and \cite[(2.29)--(2.32)]{B08}).
Only the direct term occurs in the cross section in \eqref{collision}.
Moreover, there are no Bose enhancement or Pauli blocking factors,
so that $Q(f,f)$ is quadratic in $f$ (see also \cite[arXiv version, p.~4]{H25}
and \cite[arXiv version, p.~3]{GPTW}).

For the quantum Boltzmann equation with Bose or Fermi statistics, we
refer to \cite{N,UU,BCEP} and, for a lattice gas, to \cite{ESY}.
See also T.~Chen and Hott \cite{H23,H25} on fluctuations about a
Bose--Einstein condensate.

\subsection{Background}
A peculiarity of this derivation is that one can quite easily obtain
a different equation by assuming sufficient regularity of the
two-particle distribution functions. To see this, let $N$ denote the
number of particles and set $h=N^{-1/3}$. The first equation of the
BBGKY hierarchy reads
\begin{equation}\label{intro:first}
 \thinmuskip=2mu \medmuskip=3mu \thickmuskip=4mu
 (\pa_t-\ii\nabla_x\cdot\nabla_u)R_1(t,x,u)
 =-\frac{\ii(1-1/N)}{\sqrt h}\int_{\R^3}
 \underbrace{\big(\phi(z+u/2)-\phi(z-u/2)\big)}_{\eqqcolon V(z,u)}
 R_2(t,x,x-hz,u,0)\dd z.
\end{equation}
Here, $R_k$ denotes the Fourier transform in velocity of the
$k$-particle Wigner function, evaluated at $-\bfu$. Since
$V(\cdot,u)$ has mean zero, we can replace $R_2$ in the right-hand
side of \eqref{intro:first} by
\begin{equation}
 R_2(t,x,x-hz,u,0)-R_2(t,x,x,u,0).
\end{equation}
If, for instance, the gradient of $R_2$ in its second spatial
variable is bounded uniformly in $N$, then the right-hand side of
\eqref{intro:first} is $O(\sqrt h)$ locally uniformly in $(x,u)$, so
that in the limit we obtain the free transport equation.

This observation was already made by Benedetto, Castella, Esposito,
and Pulvirenti (see \cite[(2.19)--(2.22)]{B08} and, for a single
interaction acting on the freely evolved initial data,
\cite[(2.7)--(2.8)]{B04}). See also Bobylev, Pulvirenti, and Saffirio \cite[(17)--(21)]{BPS} for a similar observation
in the classical weak coupling limit. For factorized initial data,
Benedetto et al.\ proved convergence of a subseries of the expansion
of the one-particle Wigner function in \cite{B04} and subsequently
term-by-term convergence of the expansion in \cite{B08}. For quasi-free
initial data, they compared the expansion to second order in the
interaction potential with that of the solution of the Uehling--Uhlenbeck
equation \cite[(3.7)--(3.9)]{BCEP}.

One can also see directly that the regularity assumed by Chen and
Guo in \cite[Theorem~1]{CG} implies free transport for the limiting
first marginal. For $q\ne0$, let $j$ be such that $|q_j|\ge
|q|/\sqrt3$. Integrating by parts four times in $x_{2,j}$ against
$e^{\ii q\cdot(x_1-x_2)/h}$ in \cite[(1.1)]{CG} and using that
$Nh^4/\sqrt h=\sqrt h$, we find that
\begin{equation}
 \|(\pa_t+v\cdot\nabla_x)f_1\|_1
 \lesssim \sqrt h\sum_{j=1}^3\|\pa_{x_{2,j}}^4 f_2\|_1
\int_{\R^3}\frac{|\wh\phi(q)|}{|q|^4}\dd q,
\end{equation}
where the integral is finite by their assumption that $\wh\phi$
vanishes to order at least eleven at the origin.

In their conditional derivation of \eqref{boltz}--\eqref{collision},
Chen and Holmer \cite{CH} point out that already a little more than
one spatial derivative per particle in an appropriate $L^2$ space
leads to free transport (see the discussion following \cite[(1.11)]{CH}).
They introduce the \emph{cycle regularity condition}, which allows
for terms in $R_2$ having considerably less regularity in $(x_1,x_2)$.
Roughly speaking, the idea is to recover the missing regularity by
interchanging two arguments of the integral kernel of the two-particle
density matrix.

Our first result is that even with this loss of regularity, the
limiting one-particle distribution necessarily solves the free
transport equation. This leaves open the case in which the free
transport and Boltzmann evolutions of the initial datum coincide.
Consider, for instance,
the global Maxwellian (cf.\ \cite[Theorem~A]{BGGL})
\begin{equation}\label{gaussian}
 f(t,x,v)=\pi^{-3}\exp(-|x-tv|^2-|v|^2).
\end{equation}
Evidently, $f$ solves the free transport equation. For fixed
$(t,x)$, the product $f(t,x,v)f(t,x,w)$ depends only on $v+w$ and
$|v|^2+|w|^2$, both of which are invariant under
$(v,w)\mapsto(v-q,w+q)$. It follows that $Q(f,f)=0$, so that $f$
also solves \eqref{boltz}. We shall see that even in this example,
taking tensor products of a one-particle density matrix with Wigner
function $f_0$ leads to a violation of the cycle regularity
condition in a time of order $h$. The case of general, possibly
correlated, initial data is more delicate.

\subsection{The cycle regularity condition}
We fix $T>0$ independently of $N$ and let $N\to\infty$ through
the integers, with $h=N^{-1/3}$. Given a nonzero, real-valued, even
$\phi\in\cS(\R^3)$, we consider the $N$-body Hamiltonian and the
associated von Neumann equation
\begin{equation}\label{e:hn}
 H_N=-\frac{h^2}{2}\sum_{j=1}^N\Delta_{y_j}
 +\sqrt h\sum_{i<j}\phi\left(\frac{y_i-y_j}{h}\right),
 \qquad \ii h\pa_t\Gamma_N=[H_N,\Gamma_N],
\end{equation}
where $\Gamma_N(0)$ is a positive trace-one operator on $L^2(\R^{3N})$
commuting with all particle permutations. Thus, its kernel is
invariant under simultaneous permutations of the two lists of
arguments. We do not require $\Gamma_N$ to be supported on the
bosonic or fermionic subspace. For $1\le k\le N$, we denote by
\begin{equation}
 \gamma_k(t)\coloneqq\Tr_{k+1,\ldots,N}\Gamma_N(t)
\end{equation}
the $k$-particle marginal of $\Gamma_N(t)$ and by $f_k(t)$ its
Wigner transform. We suppress the dependence on $N$ and, when
there is no risk of confusion, on $t$. With
$\bfx=(x_1,\ldots,x_k)$ and similarly for other lists of
variables, our convention is that
\begin{equation}\label{e:W}
 R_k(\bfx,\bfu)=\gamma_k(\bfx+h\bfu/2,\bfx-h\bfu/2)
 =\int e^{\ii\bfu\cdot\bfv} f_k(\bfx,\bfv)\dd\bfv .
\end{equation}

For the same density matrix $\gamma_k$, our convention \eqref{e:W}
and that of \cite[(1.5)]{CH} are related by
\begin{equation}
 f_k(\bfx,\bfv)=\frac1{(2\pi)^{3k}}
 \int e^{-\ii\bfu\cdot\bfv}R_k(\bfx,\bfu)\dd\bfu
 =f_k^{\rm CH}(\bfx,-\bfv).
\end{equation}
Our choice of sign gives forward transport. The regularity bounds
below are invariant under this reflection. After the change of variables
$x_2=x-hz$, the coefficients of the exterior interaction in the
first equation for the partial traces of \eqref{e:hn} and in the
first equation of \cite[(1.6)]{CH} are, respectively,
\begin{equation}
 \frac{h^3(N-1)}{\sqrt h}=\frac{1-1/N}{\sqrt h},\qquad
 \frac{h^3N}{\sqrt h}=\frac1{\sqrt h}.
\end{equation}
The estimate of Theorem~\ref{tcyc} applies to either equation.
Theorems~\ref{t:heavy} and~\ref{t:oneinstant} concern the partial
traces of a positive operator $\Gamma_N$ evolving according to
\eqref{e:hn}. In Theorem~\ref{t:oneinstant}, we require
$f_N(t)\ge0$ for each $N$ and $t\in[0,T]$.

In \cite[Theorem~1.1]{CH}, Chen and Holmer assume that
$\wh\phi(0)=0$ and $\nabla\wh\phi(0)=0$, the latter being automatic
for even $\phi$. They also assume asymptotic molecular chaos in the
sense that, for every fixed $k\ge1$,
\begin{equation}\label{chaos}
 f_k(0)\rightharpoonup f_0^{\otimes k}\quad\text{in }L^2,\qquad
 \|\br{\nabla_x}^{1+\sigma}\br v^{1/2+\tau}f_0\|_2<\infty
 \quad\text{for some }\sigma,\tau>0 .
\end{equation}
If, in addition, the Wigner functions are nonnegative and satisfy
the cycle regularity condition on $[0,T]$, the conclusion of
\cite[Theorem~1.1]{CH} is weak $L^2$ convergence of $f_k(t)$ to
$f(t)^{\otimes k}$ for every fixed $k$ and every $t\in[0,T]$,
with $f$ solving \eqref{boltz}.

We recall the parts of the cycle regularity condition relevant to our
results. For $\pi\in S_k$, let
\begin{equation}\label{e:chart}
 p_j^\pi=(y_{\pi(j)}+y'_j)/2,\qquad
 q_j^\pi=(y_{\pi(j)}-y'_j)/h,\qquad
 \bfy=\bfx+h\bfu/2,\quad \bfy'=\bfx-h\bfu/2 .
\end{equation}
Our $p$ is half that of \cite[(1.17)]{CH}, and our $q$ has the
opposite sign. With $x=y+y'$ and $\xi=(y'-y)/h$, as in \cite{CH}
immediately after (1.17), their (3.40) gives $(2p^\pi,-q^\pi)$ in
our notation. In \eqref{e:W}, $x$ is the midpoint. The change of
variables $(\bfx,\bfu)\mapsto(\bfp^\pi,\bfq^\pi)$ has absolute
Jacobian one. We write
\begin{equation}\label{decomp}
 R_k=\sum_{\pi\in S_k}G_{k,\pi}(\bfp^\pi,\bfq^\pi),\qquad
 \norm{G}_{\cH_k^s}=
 \norm{\prod_{j=1}^k\br{\nabla_{p_j}}^s G}_{L^2_{\bfp,\bfq}},
 \qquad \br{\nabla}=(1-\Delta)^{1/2}.
\end{equation}
As usual, $\br x\coloneqq(1+|x|^2)^{1/2}$. We call $G_{k,\id}$ the
core term and write $F_{k,\id}$ for its Wigner function as in
\eqref{e:W}. For a given $k$, the Sobolev bound we will use is
\begin{equation}\label{e:cycle}
 \sup_{N\ge k,\,t\in[0,T],\,\pi\in S_k}\norm{G_{k,\pi}}_{\cH_k^s}<\infty,\qquad s>1 .
\end{equation}
For $k=2$, we shall also use the bound (cf.\ \cite[(1.16)]{CH})
\begin{equation}\label{e:core}
 \sup_{N,t}
 \norm{\br{\nabla_{x_1}}^s\br{\nabla_{x_2}}^s F_{2,\id}}_{L^2_{\bfx}L^1_{\bfv}}
 <\infty .
\end{equation}
In \cite[(1.12)--(1.18)]{CH}, the bounds are of the form $C^k$.
For the core, one also assumes
\begin{equation}\label{weighted}
 \begin{aligned}
  \|W_{1/2+\epsilon_1}D_{\bfx}^s F_{k,\id}\|_2+
  \|W_{2+\epsilon_2}D_{\bfx}^s F_{k,\id}\|_{L^2_{\bfx}L^\infty_{\bfv}}
  &\le C^k,\\
  D_{\bfx}^s=\prod_{j=1}^k\br{\nabla_{x_j}}^s,\qquad
  W_b(\bfv)&=\prod_{j=1}^k\br{v_j}^b,
 \end{aligned}
\end{equation}
where $\epsilon_1,\epsilon_2>0$ and the bound is uniform in $N,t$.
The first bound implies \eqref{e:cycle} for the core by Plancherel's
theorem. In \cite{CH}, the analogue of \eqref{e:core} is also
imposed at every level. For $\pi\ne\id$, \cite[(1.18)]{CH}
requires only $L^2$ in $\bfq$, whereas the norm $X_\pi$ on
p.~47 of \cite{CH} calls for $H^{1/2+}$ in $\bfq$. We use the
former bound. We need estimates only at fixed levels and can always
decrease $s$ by convolution with integrable Bessel kernels.
We return to the symmetry conditions \cite[(1.19)--(1.20)]{CH} below.

\subsection{Statement of main results}

For $k=2$, abbreviating $(\bfp,\bfq)=(\bfp^{(12)},\bfq^{(12)})$,
$F=F_{2,\id}$, and $G=G_{2,(12)}$, we write
\begin{equation}\label{charts}
 \begin{aligned}
  R_2(\bfx,\bfu)
  &=\int e^{\ii\bfu\cdot\bfv}F(\bfx,\bfv)\dd\bfv
                                      +G(\bfp,\bfq),\\
  M_s&=\|D_{\bfx}^sF\|_{L^2_{\bfx}L^1_{\bfv}}+\|G\|_{\cH_2^s}.
 \end{aligned}
\end{equation}
Here, $A\lesssim B$ means that $A\le CB$ for some $C$ independent
of $N$ and $t$. We indicate dependence on other parameters by
subscripts when useful.
We write $A\asymp B$ if $A\lesssim B$ and $B\lesssim A$.

\begin{theorem}[Free transport]\label{tcyc}
Suppose that, for some $s>1$, \eqref{charts} holds for all $N\ge2$
and $t\in[0,T]$, with $M_s$ bounded uniformly in $N$ and $t$.
If $f_1(0)\rightharpoonup f_0$ weakly in $L^2$, then for every
$a\in\cS(\R^6)$,
\begin{equation}\label{weakfree}
 \lim_{N\to\infty}\sup_{0\le t\le T}
 \left|\int a(x,v)\big(f_1(t,x,v)-f_0(x-tv,v)\big)\dd x\dd v\right|=0 .
\end{equation}
With a uniform $L^2$ bound on $f_1$, one can take any $a\in L^2$.
At each fixed time, assuming only \eqref{charts} with
$1\le s<5/4$ and $M_s<\infty$, we have
\begin{equation}\label{mainbound}
 \big\|\br u^{-3}(\pa_t-\ii\nabla_x\cdot\nabla_u)R_1\big\|_{L^2_{x,u}}
 \lesssim_{s,\phi} h^{2s-2}M_s.
\end{equation}
\end{theorem}

Theorem~\ref{tcyc} requires neither nonnegativity of the Wigner
functions nor $\wh\phi(0)=0$. The power of $h$ in \eqref{mainbound}
is optimal, even for tensor product initial data at $t=0$
(see Remark~\ref{sharp}). If the limit in \eqref{weakfree}
also solves \eqref{boltz}, as in \cite[Theorem~1.1]{CH}, then necessarily
\begin{equation}
 Q(f(t),f(t))=0,\qquad f(t,x,v)=f_0(x-tv,v).\label{necessary}
\end{equation}
Even at $t=0$, this condition defines a closed nowhere dense subset
of the probability densities with the regularity in \eqref{chaos}
(see Corollary~\ref{generic} below).

The Maxwellian \eqref{gaussian} satisfies \eqref{necessary} for
every $t\ge0$. We next show that, for tensor product initial data
satisfying the one-particle bounds \eqref{initial}, the cycle
regularity condition fails even in this case.

For a two-particle kernel $R$ in the variables of \eqref{e:W},
we define, with the convention $\inf\emptyset=+\infty$,
\begin{equation}\label{e:sum}
 \mathfrak C_s(R)=\inf\left\{
 \norm{G}_{\cH_2^s}+\norm{H}_{\cH_2^s}:
 R=G(\bfx,\bfu)+H(\bfp^{(12)},\bfq^{(12)})\right\}.
\end{equation}
\begin{theorem}[Product initial data]\label{t:heavy}
Let $\Gamma_N(0)=\rho_h^{\otimes N}$, where $\rho_h$ is a positive
operator of trace one with Wigner function $g_h$. Suppose that
$g_h\rightharpoonup g\ne0$ weakly in $L^2$ and that, for some
$s_0>1$ and $\epsilon>0$,
\begin{equation}\label{initial}
 \sup_h\left(\|\br{\nabla_x}^{s_0}g_h\|_{L^2_xL^1_v}
 +\|\br v^{2+\epsilon}\br{\nabla_x}^{s_0}g_h\|_{L^2_xL^\infty_v}\right)
 <\infty .
\end{equation}
Then for every $s>1$ and every $0<a<b<\infty$ there exist
$c,h_0>0$ such that
\begin{equation}\label{e:blow}
 \inf_{a\leq\tau\leq b}\mathfrak C_s(R_2(h\tau))
 \geq c h^{-2(s-1)}\qquad (0<h<h_0).
\end{equation}
\end{theorem}

That a cycle term may have large derivatives in the original spatial
variables was observed in \cite[Example~1, (3.43)]{CH}. The point of
\eqref{e:blow} is that for the evolved marginal the sum of the norms
in the \emph{respective} variables diverges for every choice of
decomposition. For the formation of correlations starting from product
initial data in the Gross--Pitaevskii scaling, see \cite[Theorem~1.1]{EMS}.

The bounds \eqref{initial} are precisely \cite[(1.15)--(1.16)]{CH} at
$k=1$ and $t=0$. We make no assumption on the sign of $g_h$ or on its
velocity moments and require no a priori estimate at positive times.
Although $h\tau\to0$, \eqref{e:blow} rules out uniform bounds on every
fixed $[0,T]$.

To see that this result applies to \eqref{gaussian}, take $g_h=f(0)$
for every $h\le1$. The normalized wave function
\begin{equation}\label{coherent}
 (\pi h)^{-3/4}e^{-|y-x_0|^2/(2h)+\ii v_0\cdot y/h}
\end{equation}
has Wigner function $(\pi h)^{-3}\exp(-(|x-x_0|^2+|v-v_0|^2)/h)$
by Gaussian integration in \eqref{e:W}. Denoting the function in
\eqref{coherent} by $\psi_{x_0,v_0}$ and taking $(x_0,v_0)$ to be
a centered Gaussian vector of covariance $(1-h)I/2$, we have
\begin{equation}\label{gaussmix}
 \rho_h\coloneqq\mathbb E\,|\psi_{x_0,v_0}\rangle\langle\psi_{x_0,v_0}|,
 \qquad g_h(x,v)=\pi^{-3}e^{-|x|^2-|v|^2},
\end{equation}
by addition of the covariances. In particular, all the initial
estimates hold with only the core term in \eqref{decomp}.
In connection with the heuristic discussion in \cite[pp.~86--87]{CH},
we note that a tensor product of Maxwellians can thus occur
\emph{exactly} at time zero for a mixed state. By Theorem~\ref{t:heavy},
it is the evolution of this state that violates the cycle bounds.

Chen and Holmer relate their regularity assumptions to generalized
quasi-free states in \cite[pp.~9, 47--49]{CH}. Suppose that
\eqref{chaos} holds with $f_0\ne0$ and that $f_N(0)\ge0$. If, at
each fixed level $k$, the same $L^2$ functions $G_{k,\pi}$ give
\eqref{decomp} at time zero for all sufficiently large $N$, then
Corollary~\ref{t:quasi} below gives $f_k(0)=f_0^{\otimes k}$
for all sufficiently large $N$ depending on $k$. In particular, under
\eqref{initial}, the lower bound \eqref{e:blow} holds for
\emph{every} $s>1$.

For bosonic states, such as those of \cite[(7.1)]{CH}, the obstruction is
already present at time zero. Nonnegativity of $f_3(0)$ and
\eqref{chaos} at
$k=3$ alone imply $f_0=0$ (see Proposition~\ref{p:exchange} below).
For general states invariant under simultaneous permutations, we
have the following result.

\begin{theorem}[Correlated initial data]\label{t:oneinstant}
Suppose the full Wigner function is nonnegative
throughout $[0,T]$, and $f_1(0)\rightharpoonup f_0$ weakly in $L^2$.
Assume \eqref{e:cycle} at every fixed level and \eqref{e:core} at
level two for a common $s>1$.
\begin{enumerate}
\renewcommand{\theenumi}{\roman{enumi}}
\item If $s=1+\delta$, $0<\delta<1/2$, and $f_0\ne0$, then
\begin{equation}\label{e:forced}
 \lim_{N\to\infty}\inf_{0\leq t\leq T}
 \int \br{v}^m f_1(t,x,v)\dd x\dd v=+\infty
 \qquad\text{if}\qquad
 m>\frac{1-2\delta}{2\delta}.
\end{equation}
\item If $s>5/4$, then $f_0=0$.
\end{enumerate}
\end{theorem}

In particular, a uniform bound on the kinetic energy at a single
time, possibly depending on $N$, forces $f_0=0$ if $s>7/6$. For
each $s>1$, a bound on a sufficiently high moment suffices.
Finiteness of the corresponding moment of $f_0$ does not imply
such a uniform bound on the moments of $f_1$. Even with the
weighted bounds \eqref{weighted} at time zero, all positive
moments may diverge as $N\to\infty$ (see Remark~\ref{moments}).

As in Theorems~\ref{tcyc} and~\ref{t:heavy}, we make no assumption
on the mean of $\phi$. We use neither molecular chaos at higher
levels nor the conclusion of \cite[Theorem~1.1]{CH}. If $f_0$ is a probability
density, part (ii) rules out every sequence in the indicated range.
Testing against compactly supported cutoffs increasing to one, we
deduce from weak convergence only that $0\le\int f_0\le1$. In
Proposition~\ref{p:zero}, we construct exact solutions with zero
weak limit. We emphasize that our results concern the compatibility
of the hypotheses of \cite[Theorem~1.1]{CH} and do not give a
counterexample to the implication in that theorem.

\subsection{Comments on the proofs}
We discuss first the proof of Theorem~\ref{tcyc}. Since $\phi$ is
even, $V$ is odd in its first argument. Making the change of
variables $z\mapsto-z$ in \eqref{intro:first} and averaging the
resulting identity with the original one, we obtain
\begin{align}
 (\partial_t-\ii\nabla_x\cdot\nabla_u)R_1
 &=\B_h(\gamma_2)=-\ii(1-1/N)\int V(z,u)L_h(x,z,u)\dd z,\label{firsteq}\\
 L_h(x,z,u)&=
 \frac{R_2(x,x-hz,u,0)-R_2(x,x+hz,u,0)}{2\sqrt h}.\label{odd}
\end{align}
For the core term, we again have a difference of two spatial
translates. For the cycle term, however, changing the sign of $z$
interchanges $q_1$ and $q_2$, and \eqref{e:cycle} gives us no
regularity in the $q$ variables.

Since $\gamma_2$ is invariant under simultaneous permutation of
its unprimed and primed arguments, averaging \eqref{charts} with
the equality obtained by interchanging the labels $1,2$ yields
another decomposition of the \emph{same} $R_2$ with no larger
$M_s$. Thus, we may assume without loss of generality that
\begin{equation}\label{swap}
 G(p_1,p_2,q_1,q_2)=G(p_2,p_1,q_2,q_1).
\end{equation}
Putting $q_1=u/2-z$ and $q_2=u/2+z$, we see that the contribution
of the transposition to the numerator in \eqref{odd} is
\begin{equation}\label{introex}
 G(x-hq_2/2,x+hq_1/2,q_1,q_2)
 -G(x+hq_2/2,x-hq_1/2,q_1,q_2).
\end{equation}
Thus, we are reduced to estimating the same type of difference
as for the core term. To understand the exponent in
\eqref{mainbound}, suppose for simplicity that $1<s<5/4$.
The restriction to the spatial diagonal costs $3/2$ derivatives. Of the $2s$ derivatives available
when the frequencies are comparable, this leaves $2s-3/2$ to
estimate the difference, and the division by $\sqrt h$ in
\eqref{odd} accounts for the exponent $2s-2$ in \eqref{mainbound}.
We refer to Section~\ref{cyc} for the summation over all pairs
of frequencies, including the case of disparate frequencies.

Chen and Holmer use the cancellation due to exchange symmetry in the
proof of \cite[Corollary~3.13, p.~54]{CH}.\footnote{In applying the
cancellation, one should first sum the two low-frequency terms in
\cite[(3.56)]{CH}, since interchanging the labels interchanges the
two projections.} In \cite[Remark~3.15]{CH}, they explain why an
improvement on the power $1/2$ in \cite[(3.54)]{CH} would lead to
the vanishing of the collision contribution. In \cite[(1.19)--(1.20)]{CH},
the $O(h^{1/2})$ bound holds on $[0,T]$ and an $O(h^\mu)$ bound,
with $\mu>1/2$, is imposed on a set meeting every open subinterval
of length at least $h^{1/2}$. In \cite[(3.46)]{CH}, exact symmetry
is imposed on an $h^{1/2+}$-dense set of times. In estimating
\eqref{firsteq}, we are free to symmetrize the decomposition at
\emph{every} time, making the symmetry error identically zero.
We make no assertion about the symmetry of an individual summand
evolved according to a prescribed rule.

For $\wh\phi(0)=0$, this observation and the arguments of
\cite[Lemma~3.2 and Corollary~3.13]{CH} already yield the free
transport equation in the limit. In the proof of their Lemma~3.2
one keeps $u$ fixed and uses \eqref{e:core} in the form
\begin{equation}
 \sup_u\left\|\int e^{\ii u\cdot v_1}D_{\bfx}^sF(\cdot,\bfv)\dd\bfv
 \right\|_{L^2_{\bfx}}
 \le\|D_{\bfx}^s F\|_{L^2_{\bfx}L^1_{\bfv}}.
\end{equation}
One can then take the $L^2$ norm in $u$ after multiplication by
$\br u^{-3}$. The unweighted $L^2$ norm in $u$ on the right-hand
side of the lemma as stated is not controlled by \eqref{e:core}
alone. Indeed, replacing $F(\bfx,\bfv)$ by $r^{-6}F(\bfx,\bfv/r)$
preserves \eqref{e:core} and multiplies this norm by $r^{-3/2}$. We prove the fixed-time
estimate \eqref{mainbound}, including the endpoint $s=1$, without
any assumption on the mean of $\phi$.

For Theorems~\ref{t:heavy} and~\ref{t:oneinstant}, we use the
second equation of the hierarchy. Setting
\begin{equation}
 K_h(t,X,z,u,v)\coloneqq R_2(t,X+hz/2,X-hz/2,u+v,u-v),
\end{equation}
we see that the interaction of the first two particles contributes
a multiple of $(\phi(z+v)-\phi(z-v))K_h$ to the equation for $K_h$
(see \eqref{e:micro}). To leading order in $h$, the core term is
independent of $z$ and the cycle term of $v$. It is therefore natural
to test the equation against functions having mean zero separately
in $z$ and $v$.

For tensor product initial data, the first correction to the free
evolution of $K_h$ at time $h\tau$ is of order $\sqrt h$ and depends
nontrivially on both $z$ and $v$. We choose a test function whose
Fourier transform has compact support disjoint from
$\{\zeta=0\}\cup\{\nu=0\}$, where $(\zeta,\nu)$ are dual to $(z,v)$.
Thus, in \emph{each} summand, only frequencies of order $h^{-1}$
in \emph{both} spatial variables contribute to the pairing. Taking into
account the Jacobian in the change of relative position, we obtain
the lower bound
\begin{equation}
 h^{3/2}h^{-2s}\sqrt h=h^{-2(s-1)}
\end{equation}
of Theorem~\ref{t:heavy}. The main difficulty with justifying this
computation is to show that the interaction of the first two
particles with a third particle does not contribute to the first
correction. The observable in question is localized to a set of
volume of order $h^6$ in the two relative positions. In particular,
an $o(1)$ error in an estimate for the three-particle marginal
would be of little use here.

For correlated initial data, we argue in the opposite direction.
Assuming the cycle bounds, we show that the interaction with the
third particle must cancel that between the first two. Let
$s=1+\delta$, where $0<\delta<1/2$, and let $R=h^{-\beta}$ with
$0<\beta<2\delta$. Using both the positivity of the density matrix
and the nonnegativity of its Wigner function, we prove that the
contribution of the third particle tends to zero upon insertion of a
smooth cutoff $\chi(v_3/R)$, with $\chi=1$ on the unit ball.
To estimate the remainder, we count the particles of bounded
velocity within distance $O(h)$ of a particle of speed greater
than $R$.

Let us explain the two thresholds in Theorem~\ref{t:oneinstant}. By
Lemma~\ref{l:count}, up to an arbitrarily small loss in the
exponent, there are at most $h^{-1/2+\delta}$ such particles outside
an event of small probability. Since we have to count ordered
pairs of such particles, we square this bound. Neglecting this
loss and errors tending to zero, we arrive in parts (i) and (ii),
respectively, at the bounds
\begin{equation}
 \begin{aligned}
 h^{-1+2\delta} R^{-m}&=h^{m\beta-1+2\delta},\\
 h^{-1+2\delta}(R^{-1}+\sqrt h)&=h^{\beta-1+2\delta}+h^{2\delta-1/2}.
 \end{aligned}
\end{equation}
In the first line, we use a bound on the $m$-th moment at one time
to control a truncated moment on an interval of length $h$. In the
second, we estimate the time spent by fast particles in a bounded
region over the entire interval $[0,T]$. This is possible because
the cancellation is necessary on \emph{every} interval of length $h$.
The first line tends to zero if $2m\delta>1-2\delta$ and $\beta$
is sufficiently close to $2\delta$ from below. In the second,
if $\delta>1/4$, we may take $\beta=1/2$, giving $2h^{2\delta-1/2}$.

Sections~\ref{cyc}, \ref{s:product}, and~\ref{s:cycles} contain
the proofs of Theorems~\ref{tcyc}, \ref{t:heavy}, and~\ref{t:oneinstant},
respectively. In Section~\ref{s:contact}, we give the estimates
common to the last two proofs.

In work in preparation~\cite{comp}, we study lower spatial
regularity and, under additional bounds on the core terms,
the removal of the sign assumption on the Wigner functions.
For general mixed states invariant under simultaneous
permutations, it remains open whether the hypotheses of
\cite[Theorem~1.1]{CH} force $f_0=0$ for every $s>1$.

\subsection*{Statement on AI use}
The author used OpenAI's Astra-6.3 in ChatGPT and Codex to develop
and check mathematical arguments, to search the literature, and to
write and revise this paper. Claude Opus~5.6 and Gemini~4~Carbon
were used to study the problem for $s$ close to $1$ and subsequently
to review the manuscript independently. Gemini~4~Neon was used
for an independent literature search and citation audit.

\section{The first marginal equation}\label{cyc}

In this section, we prove Theorem~\ref{tcyc} and give an application
to the question of which initial data for the Boltzmann equation
can arise in \cite[Theorem~1.1]{CH}.

\subsection{The BBGKY hierarchy}
We begin by recording a few facts concerning the Wigner transform
which will be used throughout the article. For $a\in\cS(\R^{6k})$,
we denote by $\Op_h(a)$ its Weyl quantization, i.e., the operator
with integral kernel
\begin{equation}\label{weyl}
 \Op_h(a)(\bfy,\bfy')=(2\pi h)^{-3k}
 \int e^{\ii(\bfy-\bfy')\cdot\bfv/h}a((\bfy+\bfy')/2,\bfv)\dd\bfv .
\end{equation}
Changing variables $\bfy=\bfx+h\bfu/2$, $\bfy'=\bfx-h\bfu/2$, we
obtain from \eqref{e:W} and Fourier inversion that
\begin{equation}\label{duality}
 \begin{aligned}
 \Tr(\gamma_k\Op_h(a))
 &=\int\gamma_k(\bfy,\bfy')\Op_h(a)(\bfy',\bfy)\dd\bfy\dd\bfy'\\
 &=\frac1{(2\pi)^{3k}}\int R_k(\bfx,\bfu)
 e^{-\ii\bfu\cdot\bfv}a(\bfx,\bfv)\dd\bfx\dd\bfu\dd\bfv
 =\int a f_k.
 \end{aligned}
\end{equation}
All distributional pairings in the article are bilinear. Since
\begin{equation}\label{unitary}
 \Op_h(e^{\ii(\alpha\cdot\bfx+\beta\cdot\bfv)})\psi(\bfy)
 =e^{\ii\alpha\cdot(\bfy+h\beta/2)}\psi(\bfy+h\beta),
\end{equation}
we see from Fourier inversion and unitarity that
$\|\Op_h(a)\|_{\rm op}\le (2\pi)^{-6k}\|\wh a\|_1$.
The same reasoning applies to a symbol which is a function of
fewer linear coordinates, with integrable Fourier transform in
those coordinates.

Suppose now that $f_N\ge0$. Let us check that $f_N$ is a probability
density and that the $f_k$ are its marginals. In each dimension, let
$\chi$ be a nonnegative radial function in $C_c^\infty$ such that
$\chi(\cdot/R)\uparrow1$ as $R\to\infty$. By \eqref{unitary} and
Fourier inversion, $\Op_h(\chi(\cdot/R))$ is uniformly bounded and
converges strongly to the identity. With $Z_j=(x_j,v_j)$, it follows
from the monotone convergence theorem and \eqref{duality} that
\begin{equation}
 \int f_N
 =\lim_{R\to\infty}\int\chi((Z_1,\ldots,Z_N)/R)f_N
 =\lim_{R\to\infty}\Tr\big(\Gamma_N\Op_h(\chi(\cdot/R))\big)
 =\Tr\Gamma_N=1.
\end{equation}
Similarly, for $k<N$ and $a\in\cS(\R^{6k})$, we obtain by dominated
convergence
\begin{equation}
\begin{aligned}
 &\int a(Z_1,\ldots,Z_k)f_N
 =\lim_{R\to\infty}\int a(Z_1,\ldots,Z_k)\chi((Z_{k+1},\ldots,Z_N)/R)f_N\\
 &\qquad=\lim_{R\to\infty}\Tr\big(\Gamma_N(\Op_h(a)\otimes\Op_h(\chi(\cdot/R)))\big)
 =\Tr(\gamma_k\Op_h(a))=\int a f_k .
\end{aligned}
\end{equation}

To obtain the equation for $\gamma_k$, we divide the sum in
\eqref{e:hn} according to whether zero, one, or both of the indices
exceed $k$. If both exceed $k$, the commutator vanishes upon
taking the partial trace. If only $j>k$, then by symmetry
\begin{equation}
 \Tr_{k+1,\ldots,N}[\phi((y_i-y_j)/h),\Gamma_N]
 =\Tr_{k+1}[\phi((y_i-y_{k+1})/h),\gamma_{k+1}].
\end{equation}
For $1\le k<N$, summing over $i,j$ yields the equation
\begin{equation}\label{hier}
 \ii h\pa_t\gamma_k
 =[H_k,\gamma_k]+\sqrt h(N-k)\sum_{i=1}^k
 \Tr_{k+1}[\phi((y_i-y_{k+1})/h),\gamma_{k+1}],
\end{equation}
where $H_k$ is the Hamiltonian in \eqref{e:hn} restricted to the
first $k$ labels, with the same $h$. Recalling that
$\Delta_{y_j}-\Delta_{y'_j}=2h^{-1}\nabla_{x_j}\cdot\nabla_{u_j}$,
we take $k=1$ and set $y_2=y'_2=x-hz$ in the partial trace to obtain
the formula
\begin{equation}\label{source}
 \B_h(\gamma_2)(x,u)=-\frac{\ii(1-1/N)}{\sqrt h}
 \int V(z,u)R_2(x,x-hz,u,0)\dd z .
\end{equation}
Here, $h^3(N-1)=1-1/N$. Averaging under $z\mapsto-z$ proves
\eqref{firsteq}. To justify the preceding computations, we first
take a finite sum of Schwartz kernels as initial datum and then
approximate $\Gamma_N(0)$ in trace norm. The evolution preserves the
trace norm of the error, the potentials are bounded for fixed $N,h$,
and it follows from \eqref{weyl} that
\begin{equation}
 \frac{\ii}{h}\left[-\frac{h^2}2\sum_{j=1}^k\Delta_{y_j},\Op_h(a)\right]
 =\Op_h(\bfv\cdot\nabla_{\bfx}a)
\end{equation}
is bounded for every $a\in\cS$.
We justify the restrictions on the individual summands below.

Multiplying the first equation of the forward hierarchy
\cite[(1.6)--(1.8)]{CH} by $e^{\ii u\cdot v}$ and integrating in $v$,
we see that the shift by $\sigma q/2$ gives the factor
$e^{\ii\sigma u\cdot q/2}$. By Fourier inversion,
\begin{equation}
 \frac{1}{(2\pi)^3}\int e^{\ii z\cdot q}\wh\phi(q)
 \sum_{\sigma=\pm1}\sigma e^{\ii\sigma u\cdot q/2}\dd q
 =V(z,u).
\end{equation}
We recover \eqref{source} with $1-1/N$ replaced by one. Exchanging
the two kernel arguments to change Fourier sign sends the
transposition coordinates to $(p_2,p_1,-q_2,-q_1)$ and preserves
both bounds. In the rest of the paper we always use \eqref{hier}.

\subsection{Proof of Theorem~\ref{tcyc}}
Let us first justify the symmetrization used in the introduction.
Since it costs us little to do so, we give the argument for
arbitrary $k$.

\begin{lemma}[Symmetrization]\label{l:sym}
One can preserve the bounds in \eqref{e:cycle} and \eqref{e:core}
while arranging that $G_{k,\pi}$ is invariant under simultaneous
relabeling of its $p,q$ arguments by every permutation commuting
with $\pi$. In particular, the differences in \cite[(1.19)--(1.20)]{CH}
can be made zero.
\end{lemma}

\begin{proof}
For a list $\bfp$, write $\bfp_\sigma=(p_{\sigma(j)})_{j=1}^k$.
Replacing $(\bfy,\bfy')$ by $(\bfy_\sigma,\bfy'_\sigma)$
in the summand indexed by $\pi$ in \eqref{decomp}, we see that
\begin{equation}
 \frac{y_{\sigma(\pi(j))}+y'_{\sigma(j)}}2
 =p^{\sigma\pi\sigma^{-1}}_{\sigma(j)},\qquad
 \frac{y_{\sigma(\pi(j))}-y'_{\sigma(j)}}h
 =q^{\sigma\pi\sigma^{-1}}_{\sigma(j)}.
\end{equation}
Averaging over $\sigma$, using the symmetry of $\gamma_k$, and
changing the summation index, we obtain
\begin{equation}
 \begin{aligned}
 R_k(\bfx,\bfu)
 &=\frac1{k!}\sum_{\sigma\in S_k}R_k(\bfx_\sigma,\bfu_\sigma)
 =\sum_{\pi\in S_k}\widetilde G_{k,\pi}(\bfp^\pi,\bfq^\pi),\\
 \widetilde G_{k,\pi}(\bfp,\bfq)
 &\coloneqq\frac1{k!}\sum_{\sigma\in S_k}
 G_{k,\sigma^{-1}\pi\sigma}(\bfp_\sigma,\bfq_\sigma).
 \end{aligned}
\end{equation}
Since $\sigma^{-1}\id\sigma=\id$, the estimates \eqref{e:cycle} and
\eqref{e:core} for the new decomposition follow from the triangle
inequality. The same argument preserves \eqref{weighted} and the
bounds in \cite[(1.14)--(1.18) and Section~3.8]{CH} with the same
constant $C$, since simultaneous relabeling merely permutes the
factors in the weights. Replacing $\sigma$ by $\tau^{-1}\sigma$ in
the last line, we have
\begin{equation}
 \widetilde G_{k,\pi}(\bfp_\tau,\bfq_\tau)
 =\widetilde G_{k,\tau\pi\tau^{-1}}(\bfp,\bfq).
\end{equation}
It remains to observe that any two-cycle in the disjoint cycle
decomposition of $\pi$ commutes with $\pi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tcyc}]
The main part of the proof consists in showing that, for
$1\le s<5/4$,
\begin{equation}\label{cycbnd}
 \begin{aligned}
  \|\br u^{-3}\B_h(\gamma_2)\|_{L^2_{x,u}}
  &\lesssim_\phi
  \|w L_h\|_{L^2_{x,z,u}}
  \lesssim_s h^{2s-2}M_s,\\
  w(z,u)&=\br u^{-3}
   \big(\br{z-u/2}^{-3}+\br{z+u/2}^{-3}\big).
 \end{aligned}
\end{equation}
The first inequality follows by Cauchy--Schwarz in $z$ since
$\sup_u\|\br u^{-3}V(\cdot,u)/w(\cdot,u)\|_2<\infty$.

To prove the second inequality, we localize in the spatial Fourier
variables of each of the two summands in \eqref{charts}. Let
$\chi\in C_c^\infty(\R^3)$ be equal to one on the unit ball
and supported in the ball of radius two. Denote by $P_1$ the
Fourier multiplier with symbol $\chi$ and, for $D\in 2^{\mathbb N}$
with $D\ge2$, by $P_D$ the multiplier with symbol
$\chi(\cdot/D)-\chi(2\cdot/D)$. Given $D_1,D_2$, let
\begin{equation}
 P\coloneqq P_{D_1}^{(1)}P_{D_2}^{(2)},\qquad
 D\coloneqq\max(D_1,D_2),\qquad d\coloneqq\min(D_1,D_2),
\end{equation}
where the superscript indicates the particle variable in which
the multiplier acts.

For $H=PH_0$ and $b=(b_1,b_2)\in\R^6$, the Fourier transform
in $x$ of $H(x+hb_1,x+hb_2)-H(x-hb_1,x-hb_2)$ is
\begin{equation}
 \frac{2\ii}{(2\pi)^3}\int_{\R^3}
 \sin\big(h(b_1\cdot\xi+b_2\cdot(\eta-\xi))\big)
 \wh H(\xi,\eta-\xi)\dd\xi .
\end{equation}
Since the integrand is supported in $B(0,2D_1)\cap B(\eta,2D_2)$,
a set of volume $\lesssim d^3$, it follows from Plancherel's
theorem and the Cauchy--Schwarz inequality that
\begin{equation}\label{bandtrace}
 \begin{aligned}
 &\|H(x+hb_1,x+hb_2)-H(x-hb_1,x-hb_2)\|_{L^2_x}^2\\
 &\quad\lesssim d^3\min(1,hD|b|)^2
 \iint|\wh H(\xi,\eta-\xi)|^2\dd\xi\dd\eta
 \lesssim d^3\min(1,hD|b|)^2\|H\|_2^2.
 \end{aligned}
\end{equation}
Evidently, the estimate for a single translate holds with the
minimum replaced by one.

By Lemma~\ref{l:sym}, we may assume that \eqref{swap} holds.
Using \eqref{charts} and \eqref{introex}, we write
\begin{equation}\label{splitodd}
 \begin{aligned}
 2\sqrt h L_h(x,z,u)
 &=\int e^{\ii u\cdot v_1}
 \big(F(x,x-hz,\bfv)-F(x,x+hz,\bfv)\big)\dd\bfv\\
 &\quad+G(x-hq_2/2,x+hq_1/2,\bfq)
       -G(x+hq_2/2,x-hq_1/2,\bfq)\\
 &\eqqcolon \mathrm{Term}_1+\mathrm{Term}_2,
 \end{aligned}
\end{equation}
where $q_1=u/2-z$ and $q_2=u/2+z$. Let $\mathrm{Term}_{1,P},\mathrm{Term}_{2,P}$ denote the corresponding
terms in \eqref{splitodd} with $F,G$ replaced by $PF,PG$. Note
that we have used \eqref{swap} \emph{before} applying $P$, as the
two operations need not commute.

For $\mathrm{Term}_{1,P}$, we use \eqref{bandtrace} with $b=(0,-z)$
to obtain
\begin{equation}
 \begin{aligned}
 \|w\mathrm{Term}_{1,P}\|_2
 &\lesssim d^{3/2}\|w\min(1,hD|z|)\|_{L^2_{z,u}}
 \sup_u\left\|\int e^{\ii u\cdot v_1}PF(\cdot,\bfv)\dd\bfv\right\|_2\\
 &\lesssim d^{3/2}\min(1,hD)\|PF\|_{L^2_{\bfx}L^1_{\bfv}},
 \end{aligned}
\end{equation}
where the ultimate inequality follows from $\br z w\in L^2_{z,u}$,
as is readily seen by translating $z$ by $\pm u/2$ in the definition
of $w$. For $\mathrm{Term}_{2,P}$, we instead apply
\eqref{bandtrace} with $b=(-q_2/2,q_1/2)$ for fixed $\bfq$.
Since $\dd u\dd z=\dd q_1\dd q_2$, it follows that
\begin{equation}
 \begin{aligned}
 \|w\mathrm{Term}_{2,P}\|_2^2
 &\lesssim d^3\int w^2\min(1,hD|\bfq|)^2
 \|PG(\cdot,\bfq)\|_{L^2_{\bfp}}^2\dd\bfq\\
 &\lesssim d^3\min(1,hD)^2\|PG\|_2^2,
 \end{aligned}
\end{equation}
where we have used that $\br{\bfq}w$ is bounded.

Putting together the preceding two estimates, defining
\begin{equation}\label{md}
 m_{D_1,D_2}=D_1D_2\left(\|PF\|_{L^2_{\bfx}L^1_{\bfv}}
                                 +\|PG\|_2\right),
\end{equation}
and using the identity
\begin{equation}
 \frac{d^{3/2}}{\sqrt h\,Dd}\min(1,hD)
 =\left(\frac dD\right)^{1/2}\min\big((hD)^{1/2},(hD)^{-1/2}\big),
\end{equation}
we arrive at
\begin{equation}\label{weight}
 \|wL_h\|_2\lesssim
 \sum_{D_1,D_2}
   \min\big((hD)^{1/2},(hD)^{-1/2}\big)
          (d/D)^{1/2}m_{D_1,D_2}.
\end{equation}
For the original decomposition, we have the same bound, since
averaging interchanges $D_1$ and $D_2$ in one of the two sums and
the weight in \eqref{weight} is symmetric in these indices.

By rescaling and integration by parts, the convolution kernel of
$P_D\br{\nabla}^{-s}$ has $L^1$ norm $\lesssim_s D^{-s}$. It follows
from Young's inequality that
$m_{D_1,D_2}\lesssim_s (Dd)^{1-s}M_s$. Substituting this estimate
into \eqref{weight} and writing $\delta=s-1$, we find that
\begin{equation}\label{dyads}
 \begin{aligned}
 \|wL_h\|_2
 &\lesssim_s M_s\sum_D D^{-2\delta}
 \min\big((hD)^{1/2},(hD)^{-1/2}\big)
 \sum_{d\le D}(d/D)^{1/2-\delta}\\
 &\lesssim_s M_s\bigg(
 h^{1/2}\sum_{D\le h^{-1}}D^{1/2-2\delta}
 +h^{-1/2}\sum_{D>h^{-1}}D^{-1/2-2\delta}\bigg)
 \lesssim_s M_s h^{2\delta},
 \end{aligned}
\end{equation}
where all sums are over dyadic numbers $\ge1$. In the ultimate
inequality, we have used that $\delta<1/4$. This proves
\eqref{cycbnd}.

We have tacitly restricted the two summands of \eqref{charts} to
$u_2=0$. Let us justify this step by first integrating in $u_2$
against an approximate identity. For the core term, the map
\begin{equation}
 a\mapsto\int e^{\ii(u\cdot v_1+a\cdot v_2)}
 PF(\cdot,\bfv)\dd\bfv\label{offset}
\end{equation}
is continuous with values in $L^2_{\bfx}$ by dominated convergence.
For the cycle term, the choice $u_2=a$ and $x_2=x-hz$ leads to the
identities
\begin{equation}
 q_{1,2}=(u+a)/2\mp z,\qquad
 p_1=x-hq_2/2+ha/2,\qquad p_2=x+hq_1/2-ha/2.
\end{equation}
Since $\dd u\dd z=\dd q_1\dd q_2$ for every $a$, the estimate for
a single translate following \eqref{bandtrace} is uniform in $a$.
Approximating $G$ in $L^2$ by Schwartz functions before applying
$P$, we obtain continuity in $a$ with values in $L^2_{x,z,u}$
for the projected cycle term. The other evaluation follows by
reflection. For both terms we may sum the projected restrictions
in $L^2_{\rm loc}$ since $\sup_{D_1,D_2}m_{D_1,D_2}\lesssim M_1$
and
\begin{equation}\label{summabletraces}
 \sum_{D_1,D_2}\frac{d^{3/2}}{Dd}
 \lesssim\sum_D D^{-1}\sum_{d\le D}d^{1/2}
 \lesssim\sum_D D^{-1/2}<\infty .
\end{equation}
It remains to identify the sum of the restrictions with the
partial trace in \eqref{source}. For $J\in C_c^\infty(\R^9)$ and $a\in\R^3$, let
\begin{equation}
 A_a(\bfx,\bfv)\coloneqq
 h^{-3}e^{\ii a\cdot v_2}\int e^{\ii u\cdot v_1}J(x_1,(x_1-x_2)/h,u)\dd u .
\end{equation}
Let $\rho_\varepsilon$ be a smooth, compactly supported approximate
identity. Changing variables $x_2=x-hz$ and applying
\eqref{duality}, we have
\begin{equation}
\begin{aligned}
 &\int\rho_\varepsilon(a)\!\int J(x,z,u)R_2(x,x-hz,u,a)
             \dd x\dd z\dd u\dd a\\
 &\qquad=\Tr\left(\gamma_2\Op_h\left(\int\rho_\varepsilon(a)A_a\dd a\right)\right)
 \xrightarrow[\varepsilon\to0]{}\Tr(\gamma_2\Op_h(A_0)).
\end{aligned}
\end{equation}
To justify the limit, note that $A_0$ is Schwartz in $(x_1,x_2,v_1)$
for fixed $h$. By \eqref{unitary} and Fourier inversion,
$\Op_h(A_a)$ is uniformly bounded and strongly continuous in $a$, so
that it suffices to approximate $\gamma_2$ in trace norm by
finite-rank operators. For $\gamma_2$ with Schwartz kernel, we
obtain from \eqref{weyl} that
\begin{equation}
\begin{aligned}
 \Tr(\gamma_2\Op_h(A_0))
 &=h^{-3}\!\int J(x,(x-x_2)/h,u)\\[-2pt]
 &\qquad\qquad\times\gamma_2\big((x+hu/2,x_2),(x-hu/2,x_2)\big)
 \dd x\dd x_2\dd u .
\end{aligned}
\end{equation}
By continuity, the left-hand side is the pairing with the partial
trace in \eqref{source} for arbitrary trace-class $\gamma_2$. On the
other hand, by the summability and continuity in $a$ proved above,
the regularized integral converges to the pairing with the sum of
the two restricted terms, as desired.

Decreasing $s>1$ if necessary, we may assume that $s<5/4$.
Given $a\in\cS(\R^6)$ and $0\le r\le t\le T$, let
$a_{t-r}(x,v)=a(x+(t-r)v,v)$. Since
$(\pa_r+v\cdot\nabla_x)a_{t-r}=0$, it follows from \eqref{firsteq}
and Fourier inversion in velocity that
\begin{equation}
 \begin{aligned}
 &\int af_1(t)-\int a_t f_1(0)
 =\int_0^t\int a_{t-r}(\pa_r+v\cdot\nabla_x)f_1(r)\dd x\dd v\dd r\\
 &\qquad=\frac1{(2\pi)^3}\int_0^t\int
 \wh{a_{t-r}}(x,u)\B_h(\gamma_2(r))(x,u)\dd x\dd u\dd r,
 \end{aligned}
\end{equation}
where the hat in the last line denotes the Fourier transform in
$v$ alone. Let $M$ be any integrable majorant of $M_s$ on $[0,T]$.
Since \eqref{cycbnd} holds pointwise in time, Cauchy--Schwarz gives
\begin{equation}\label{free}
 \begin{aligned}
 \sup_{0\le t\le T}\left|\int af_1(t)-\int a_t f_1(0)\right|
 &\lesssim\sup_{0\le r\le T}\|\br u^3\wh{a_r}\|_2
 \int_0^T\|\br u^{-3}\B_h(\gamma_2(r))\|_2\dd r\\
 &\lesssim_{a,T,s,\phi}h^{2s-2}\int_0^T M(r)\dd r.
 \end{aligned}
\end{equation}
In particular, we may take $M$ constant, without making a measurable
choice of decomposition. Finally,
$\{a_t:0\le t\le T\}$ is compact in $L^2$. For a finite
$\varepsilon$-net $\{a_{t_j}\}_{j=1}^m$ in this set, the triangle
inequality implies that
\begin{equation}
 \sup_{0\le t\le T}\left|\int a_t(f_1(0)-f_0)\right|
 \le\max_{1\le j\le m}\left|\int a_{t_j}(f_1(0)-f_0)\right|
 +\varepsilon\big(\|f_1(0)\|_2+\|f_0\|_2\big).
\end{equation}
Letting $N\to\infty$ and then $\varepsilon\to0$, we conclude
\eqref{weakfree} by \eqref{free} and the preceding estimate.
The assertion for $a\in L^2$ follows by density under the additional
hypothesis of the theorem.
\end{proof}

\begin{remark}\label{sharp}
The power of $h$ in \eqref{mainbound} is best possible for each
$1\le s<5/4$. Let $a(x)=\pi^{-3/2}e^{-|x|^2}$ and take
$\Gamma_N(0)=\rho_h^{\otimes N}$, with one-particle Wigner function
\begin{equation}
 g_h(x,v)=A_h(x)a(v),\qquad
 A_h(x)=(1-h^{s+3/2})a(x)+h^{s-3/2}a(x/h).
\end{equation}
Here, $\rho_h$ is a convex combination of \eqref{gaussmix} and
the projector onto $(\pi h^2)^{-3/4}e^{-|y|^2/(2h^2)}$, whose
Wigner function is $h^{-3}a(x/h)a(v)$. Taking $F=g_h^{\otimes2}$
and $G=0$ in \eqref{charts}, we have
\begin{equation}
 M_s=\|A_h\|_{H^s}^2
 \lesssim_s(1+h^{s-3/2}h^{3/2-s})^2\lesssim_s1,\qquad
 \|g_h-a\otimes a\|_2\lesssim h^s .
\end{equation}
Since $h^{3/2-s}A_h(h\,\cdot)\to a$ uniformly and
$\sup_u\|V(\cdot,u)\|_1\le2\|\phi\|_1$, \eqref{intro:first} gives at $t=0$
\begin{equation}
 \begin{aligned}
 &h^{7/2-2s}\B_h(\gamma_2)(hX,u)\\
 &\quad=-\ii(1-1/N)e^{-|u|^2/4}h^{3-2s}A_h(hX)
       \int V(z,u)A_h(h(X-z))\dd z\\
 &\quad\longrightarrow-\ii e^{-|u|^2/4}a(X)
 \big((\phi*a)(X+u/2)-(\phi*a)(X-u/2)\big)
 \end{aligned}
\end{equation}
locally uniformly in $(X,u)$. As $\wh a>0$ and $\phi\ne0$,
$\phi*a$ is nonconstant. Integrating over a ball where the limit
is nonzero and using $\dd x=h^3\dd X$, we obtain
\begin{equation}
 \|\br u^{-3}\B_h(\gamma_2(0))\|_{L^2_{x,u}}
 \gtrsim_\phi h^{2s-7/2}h^{3/2}=h^{2s-2}.
\end{equation}
\end{remark}

\begin{remark}\label{inv}
Let $I\subset(0,T)$ be an open interval. Suppose that for some
$J\in C^\infty_c(I\times\R^6)$,
\begin{equation}\label{detect}
 \liminf_{N\to\infty}
 \left|\int_I\int J(t,x,u)\B_h(\gamma_2)(t,x,u)\dd x\dd u\dd t\right|>0.
\end{equation}
Then \eqref{cycbnd} implies
$\int_I M_s\dd t\gtrsim h^{-2(s-1)}$ for every measurable
decomposition with $1<s<5/4$. At the endpoint $s=1$, we can say more
about the frequencies which contribute to the source.
Suppose in addition that $\sup_{N,D_1,D_2}\int_I m_{D_1,D_2}\dd t\le
K$. Then there exist constants $C>1$ and $c>0$, independent of the
choice of decomposition satisfying this bound, such that
\begin{equation}\label{band}
 \sum_{\substack{C^{-1}\le hD_1\le C\\ C^{-1}\le hD_2\le C}}
      \int_I m_{D_1,D_2}\dd t\ge c
\end{equation}
for all sufficiently large $N$. To see this, first note that the
individual trace bounds are summable in $L^1(I)$ by
\eqref{summabletraces}, so that the restriction to $u_2=0$ is still
justified. Writing $w_D=\min((hD)^{1/2},(hD)^{-1/2})$ and summing the
geometric series, we obtain for $L>1$ the bound
\begin{equation}
\begin{aligned}
 &\sum_{hD\notin[L^{-1},L]}w_D\sum_{d\le D}(d/D)^{1/2}
       +\sum_Dw_D\sum_{d<D/L}(d/D)^{1/2}\\
 &\qquad\lesssim h^{1/2}\!\!\sum_{D<(hL)^{-1}}D^{1/2}
   +h^{-1/2}\!\!\sum_{D>L/h}D^{-1/2}+L^{-1/2}\sum_Dw_D
 \lesssim L^{-1/2}.
\end{aligned}
\end{equation}
Thus, the contribution of these pairs to the time integral of
the right-hand side of \eqref{weight} is $O(KL^{-1/2})$.
For the remaining pairs, $L^{-2}\le hD_j\le L$ for $j=1,2$.
Choosing $L$ sufficiently large in terms of $K$, $J$, and the lower
bound in \eqref{detect}, we obtain \eqref{band} with $C=L^2$. In particular,
even a uniform bound on
$(1+\log D)^\varepsilon\int_I m_{D_1,D_2}\dd t$ for any
$\varepsilon>0$ suffices to rule out a nonzero limiting source.
\end{remark}

\subsection{An obstruction for an open dense set of initial data}
Let $s>1$ and $\beta>1/2$. We endow the space of probability
densities in $H^s_x L^{2,\beta}_v$ with the relative topology
induced by the norm $\|\br{\nabla_x}^s\br v^\beta f\|_2$.
The assertion below also holds if one adds the $L^1$ norm to
the metric. Here, $Q$ is as in \eqref{collision}.

\begin{corollary}\label{generic}
For every nonzero real even Schwartz interaction, the set
\begin{equation}\label{collisionzero}
                   \{f_0:Q(f_0,f_0)=0\}
\end{equation}
is closed and nowhere dense in the space of probability densities
specified above. If such a density $f_0$ arises as a weak $L^2$
limit at time zero under the hypotheses of Theorem~\ref{tcyc}
and the limiting first marginal also solves the Boltzmann equation,
then $f_0$ belongs to \eqref{collisionzero}.

More precisely, for every integer $m\ge1$, there exist $m$ smooth
probability densities $g_j$ with pairwise disjoint spatial supports
such that, for every $f_0$ in the above space, there are at most
$2^m$ vectors $\lambda\in[0,\infty)^m$ for which
\begin{equation}\label{param}
        \frac{f_0+\sum_{j=1}^m\lambda_jg_j}{1+\sum_{j=1}^m\lambda_j}
\end{equation}
belongs to \eqref{collisionzero}.
\end{corollary}
\begin{proof}
To evaluate the collision operator at $t=0$, we first show that
$Q\colon L^2_xL^{2,\beta}_v\times L^2_xL^{2,\beta}_v\to\mathcal D'(\R^6)$
is continuous. For fixed $\omega$, the collision map
$(v,w)\mapsto(v-q,w+q)$ is a volume-preserving involution
sending $q$ to $-q$. Thus, for
$\psi\in C_c^\infty(\R^6)$,
\begin{equation}
 \langle Q(a,b),\psi\rangle
 =\int a(x,v)b(x,w) K(q)
   [\psi(x,v-q)-\psi(x,v)]\dd x\dd v\dd w\dd\omega .
\end{equation}
Since $\psi$ is smooth and compactly supported, for every $M>0$
we have $|\psi(x,v-q)-\psi(x,v)|\le C_{\psi,M}\br v^{-M}\br q^M$.
With $R=|v-w|>0$, polar integration gives
\begin{equation}
 \int_{\mathbb S^2}K(q)\br q^M\dd\omega
 \le \frac{C_M}{R}\int_0^R y\br y^{-4}\dd y
 \le C_M\br{v-w}^{-1}
 \le C'_M\br v\br w^{-1}.
\end{equation}
In the first inequality, we have used the rapid decay of $\wh\phi$
uniformly in the angular variable and made the change of variables
$y=R|\cos\theta|$, where $\theta$ is the angle between $v-w$ and
$\omega$. By Cauchy--Schwarz first in $v,w$ and then in $x$,
\begin{equation}
 \begin{aligned}
 |\langle Q(a,b),\psi\rangle|
 &\lesssim_{\psi,M,\phi}\int|a(x,v)||b(x,w)|
 \br v^{1-M}\br w^{-1}\dd x\dd v\dd w\\
 &\lesssim_{\psi,M,\phi}\|\br v^{1-M-\beta}\|_2\|\br w^{-1-\beta}\|_2
 \|\br v^\beta a\|_2\|\br v^\beta b\|_2,
 \end{aligned}
\end{equation}
and the first two factors in the ultimate line are finite for
$M$ sufficiently large and $\beta>1/2$.
This proves closedness. By density and isometry,
$t\mapsto f_0(x-tv,v)$ is continuous in $L^2_xL^{2,\beta}_v$.
Hence, the vanishing of $Q(f,f)$ in spacetime for the free
evolution implies $Q(f_0,f_0)=0$.

To construct the perturbations, let $G(v)=c\exp(-v\cdot A v)$ have
unit mass, with $A=\operatorname{diag}(1,2,3)$. To see that
$Q(G,G)\ne0$, we argue as in the proof of Boltzmann's $H$ theorem
(see \cite[pp.~6, 9]{GSR} for hard spheres). Writing $P=G(v)G(w)$
and $P'=G(v-q)G(w+q)$, we exchange $v,w$ and then make the collision
change of variables. Since $K(-q)=K(q)$, we obtain
\begin{equation}
 -4\int Q(G,G)\log G\dd v
 =\int K(q)(P'-P)\log(P'/P)\dd v\dd w\dd\omega .
\end{equation}
All integrals converge since both products decay exponentially
in $|v|^2+|w|^2$. Since $\{K>0\}$ is nonempty and open, we may
choose $q_0$ there outside the union of the eigenspaces of $A$.
Let $b$ be the projection of $Aq_0$ on $q_0^\perp$. At $v-w=q_0+b$ and
$\omega=q_0/|q_0|$, one has
\begin{equation}
             \log(P'/P)=2q_0\cdot A b=2|b|^2>0 .
\end{equation}
Since the integrand is strictly positive in a neighborhood of this
point and nonnegative everywhere, $Q(G,G)\ne0$. We may therefore
choose a test function $\psi\in C_c^\infty(\R^3)$ such that
$\langle Q(G,G),\psi\rangle\ne0$.

Let $g_j(x,v)=r_j(x)G(v)$, where the $r_j$ are smooth probability
densities compactly supported in disjoint open balls.
Set $\psi_j(x,v)=r_j(x)\psi(v)$, so that
$\langle Q(g_j,g_j),\psi_j\rangle
=\langle Q(G,G),\psi\rangle\int r_j^3\dd x\ne0$. By locality of $Q$ in $x$, a necessary
condition for the density in \eqref{param} to belong to
\eqref{collisionzero} is
\begin{equation}
 0=\langle Q(f_0,f_0),\psi_j\rangle
 +\lambda_j\langle Q(f_0,g_j)+Q(g_j,f_0),\psi_j\rangle
 +\lambda_j^2\langle Q(g_j,g_j),\psi_j\rangle.
\end{equation}
Since the coefficient of $\lambda_j^2$ is nonzero, each $\lambda_j$
has at most two possible values. Taking $m=1$ and
$\lambda_1>0$ arbitrarily small, we conclude that the set in
\eqref{collisionzero} has empty interior.
\end{proof}

\section{The two-particle equation at microscopic separation}\label{s:contact}

For both Theorems~\ref{t:heavy} and~\ref{t:oneinstant}, we need
to estimate $R_2$ near the spatial diagonal and its Fourier
transform at spatial frequencies of order $h^{-1}$.

\subsection{The second equation of the hierarchy}
As in the introduction, we set
\begin{equation}
 x_1=X+hz/2,\quad x_2=X-hz/2,\qquad
 u_1=u+v,\quad u_2=u-v.
\end{equation}
In this change of variables, $v=(u_1-u_2)/2$ is distinct from
the physical velocities $v_j$. We denote $R_2$ in these variables by $K_h$.
Since for the transposition $(12)$ we have
\begin{equation}
 p_1^{(12)}=X-hv/2,\quad p_2^{(12)}=X+hv/2,\quad
 q_1^{(12)}=u-z,\quad q_2^{(12)}=u+z,
\end{equation}
the decomposition \eqref{decomp} takes the form
\begin{equation}\label{e:charts-two}
 \begin{aligned}
  K_h
  &=G_{2,\id}(X+hz/2,X-hz/2,u+v,u-v)\\
  &\quad+G_{2,(12)}(X-hv/2,X+hv/2,u-z,u+z).
 \end{aligned}
\end{equation}
The Jacobian from $(X,z,u,v)$ to either set of coordinates has
absolute value $8h^3$. We write $D(z,v)=\phi(z+v)-\phi(z-v)$.
Let $a_1=z/2$, $a_2=-z/2$, and $a_3=w$. Then for $1\le j\le3$, we
have
\begin{equation}
 y_j=X+h(a_j+u_j/2),\qquad y'_j=X+h(a_j-u_j/2).
\end{equation}
Taking the trace in the third particle amounts to setting $u_3=0$.
In particular, with
\begin{equation}\label{e:Psi}
 \Psi=\sum_{j=1}^2\left[
 \phi(a_j+u_j/2-w)-\phi(a_j-u_j/2-w)\right],
\end{equation}
we can express the interaction with the third particle as
\begin{equation}
 \mathcal E_h=\int \Psi\,R_3\big((X+ha_j)_{j=1}^3,u_1,u_2,0\big)
 \dd w .
\end{equation}
The last expression denotes the partial trace in the sense of
\eqref{hier}. Taking $k=2$ in \eqref{hier}, dividing by $\sqrt h$,
and using the identities
\begin{equation}
 \begin{aligned}
  \sum_{j=1}^2\nabla_{x_j}\cdot\nabla_{u_j}
  &=\tfrac12\nabla_X\cdot\nabla_u+h^{-1}\nabla_z\cdot\nabla_v,\\
  (y_1-y_2)/h&=z+v,\qquad (y'_1-y'_2)/h=z-v,
 \end{aligned}
\end{equation}
together with $(N-2)h^3=1-2/N$, we obtain
\begin{equation}\label{e:micro}
 \begin{aligned}
  \ii\sqrt h\,\pa_t K_h
  &=-\frac{\sqrt h}{2}\nabla_X\cdot\nabla_u K_h
  -\frac1{\sqrt h}\nabla_z\cdot\nabla_v K_h \\
  &\quad+[\phi(z+v)-\phi(z-v)]K_h+
  (1-2/N)\mathcal E_h .
 \end{aligned}
\end{equation}
If $0\ne A\in L^2_{X,u,v}$, then
\begin{equation}\label{nonperiod}
 0<\|D(z,v)A(X,u,v)\|_{L^2_{X,z,u,v}}\le2\|\phi\|_2\|A\|_2.
\end{equation}
Indeed, if $v\ne0$, equality of the two translates would imply
that $2v$ is a period of $\phi$. The same observation applies
with an additional time variable in $A$.

\subsection{Restriction to the spatial diagonal}
In view of \eqref{e:charts-two}, we need to estimate the difference
between the traces of a function on the spatial diagonal and on a
translate of the diagonal.

\begin{lemma}[A trace estimate]\label{l:trace}
Let $1<s<3/2$. For $k=2,3$ write $D_kG(X,\bfq)=G(X,\ldots,X,\bfq)$ in the sense
of Sobolev traces. If $0<\lambda\leq1$ and
$\lambda<\min(s,ks-3(k-1)/2)$, then
\begin{equation}\label{e:trace}
 \begin{aligned}
  \norm{D_kG}_{L^2_{X,\bfq}}&\lesssim\norm{G}_{\cH_k^s}, \\
  \norm{G((X+h b_j(\bfq))_{j=1}^k,\bfq)-D_kG(X,\bfq)}_{L^2_{X,\bfq}}
  &\lesssim (hB)^\lambda\norm{G}_{\cH_k^s}
 \end{aligned}
\end{equation}
for measurable shifts bounded by $B$. For almost every $\bfq$ the estimates also hold with $L^2$ only
in $X$ on the left and the spatial Sobolev norm of the slice on
the right.
\end{lemma}

\begin{proof}
By density and Fubini's theorem, it suffices to consider a Schwartz
function $G$ of the $k$ spatial variables, with the $b_j$ fixed.
In the following computation, we use the convention
$\eta_k=\eta-\sum_{j=1}^{k-1}\eta_j$. By Fourier inversion, the
Fourier transform in $X$ of the difference in \eqref{e:trace} equals
\begin{equation}
 \frac1{(2\pi)^{3(k-1)}}\int_{\R^{3(k-1)}}
 \bigg(e^{\ii h\sum_{j=1}^k b_j\cdot\eta_j}-1\bigg)
 \wh G(\eta_1,\ldots,\eta_k)\dd\eta_1\cdots\dd\eta_{k-1}.
\end{equation}
Using $|e^{\ii t}-1|\lesssim |t|^\lambda$ and applying the
Cauchy--Schwarz inequality, we find that the modulus squared of
the preceding expression is
\begin{equation}\label{tracecalc}
 \begin{aligned}
 &\lesssim_k (hB)^{2\lambda}
 \sum_{i=1}^k\bigg(\int \br{\eta_i}^{2\lambda}
 \prod_{j=1}^k\br{\eta_j}^{-2s}\dd\eta_1\cdots\dd\eta_{k-1}\bigg)\\
 &\hspace{35mm}\times\int|\wh G(\eta_1,\ldots,\eta_k)|^2
 \prod_{j=1}^k\br{\eta_j}^{2s}\dd\eta_1\cdots\dd\eta_{k-1}.
 \end{aligned}
\end{equation}
By symmetry, it suffices to bound the first integral for $i=1$.
Since $2(s-\lambda)+(k-1)2s>3(k-1)$ and $0<s-\lambda\le s<3/2$,
we may choose $p,q\in(1,\infty)$ such that
\begin{equation}
 \frac1p<\frac{2(s-\lambda)}3,\qquad
 \frac1q<\frac{2s}3,\qquad \frac1p+\frac{k-1}q=k-1.
\end{equation}
For this choice of exponents, it follows from Young's convolution
inequality that
\begin{equation}
 \sup_\eta\int \br{\eta_1}^{-2(s-\lambda)}
 \prod_{j=2}^k\br{\eta_j}^{-2s}\dd\eta_1\cdots\dd\eta_{k-1}
 \le\|\br{\cdot}^{-2(s-\lambda)}\|_p
 \|\br{\cdot}^{-2s}\|_q^{k-1}<\infty .
\end{equation}
Integrating \eqref{tracecalc} in $\eta$ and applying Plancherel's
theorem, we obtain the second estimate. For the first, it suffices
to replace the difference of exponentials by one and take $\lambda=0$.
\end{proof}

Suppose now that \eqref{e:cycle} holds for $k=2$. Decreasing $s$
if necessary, we may assume $1<s<3/2$. Let
$1/2<\alpha<\min(1,2s-3/2)$. It follows from \eqref{e:charts-two}
and Lemma~\ref{l:trace} that, uniformly in time,
\begin{equation}\label{e:split}
 K_h=A_h(t,X,u,v)+D_h(t,X,u,z)+O(h^\alpha),
\end{equation}
where the error is estimated in $L^2_{X,z,u,v}$ with $(z,v)$
restricted to an arbitrary fixed compact set, and
\begin{equation}
 A_h(t,X,u,v)=G_{2,\id}(t,X,X,u+v,u-v),\quad
 D_h(t,X,u,z)=G_{2,(12)}(t,X,X,u-z,u+z).
\end{equation}
For each $z$, the error in replacing the core term by $A_h$ has
$L^2_{X,u,v}$ norm $O((h|z|)^\alpha)$. For the cycle term, the
corresponding error has $L^2_{X,u,z}$ norm $O((h|v|)^\alpha)$
at each $v$. In particular, both leading terms in \eqref{e:split}
are annihilated by $\nabla_z\cdot\nabla_v$.

\subsection{An estimate at high spatial frequencies}
Let $J$ be a Schwartz function whose Fourier transform is supported where
\begin{equation}\label{support}
 |\eta|\le C,\qquad c\le|\zeta|\le C,\qquad c\le|\nu|\le C,
\end{equation}
with $(\eta,\zeta,\nu)$ dual to $(X,z,v)$ and $0<c<C<\infty$.
For each $s>0$ and all sufficiently small $h$,
\begin{equation}\label{e:detect}
 |\langle J,K_h\rangle|
 \leq C_J h^{2s-3/2}\mathfrak C_s(R_2).
\end{equation}

Indeed, the spatial frequencies of the core term and the cycle
term are, respectively,
\begin{equation}
 (\eta/2+\zeta/h,\eta/2-\zeta/h),\qquad
 (\eta/2-\nu/h,\eta/2+\nu/h).
\end{equation}
On the support in \eqref{support}, all four frequencies have
modulus comparable to $h^{-1}$. Denote by $P_h$ the Fourier
projection in the spatial variables onto
$c/(2h)\le|\eta_j|\le2C/h$ for $j=1,2$. Inserting $P_h$ in each
summand of \eqref{e:charts-two} and using the change of variables in
that identity, we find by Cauchy--Schwarz that
\begin{equation}\label{project}
 \begin{aligned}
 |\langle J,K_h\rangle|
 &\le (8h^3)^{-1/2}\|J\|_2
 \big(\|P_hG_{2,\id}\|_2+\|P_hG_{2,(12)}\|_2\big)\\
 &\lesssim_{c,s}h^{2s-3/2}\|J\|_2
 \big(\|G_{2,\id}\|_{\cH_2^s}+\|G_{2,(12)}\|_{\cH_2^s}\big).
 \end{aligned}
\end{equation}
Taking the infimum over decompositions proves \eqref{e:detect}.

\section{Product initial data}\label{s:product}

In this section, we prove Theorem~\ref{t:heavy}. We work throughout
in the rescaled time variable $\tau=t/h$ and, by an abuse of
notation, write $K_h(\tau),\mathcal E_h(\tau)$ for the quantities
in \eqref{e:micro} evaluated at time $h\tau$. We use a superscript
$0$ to denote the corresponding quantities for the free evolution
of the same initial datum. In particular, in the definition of
$\mathcal E_h^0$ we retain the factor $\Psi$.

\subsection{Reduction to a comparison with the free evolution}
We first show how to deduce the theorem from the following
proposition, the proof of which occupies the remainder of this
section.
\begin{proposition}\label{prop:compare}
Under the assumptions of Theorem~\ref{t:heavy}, let $T_*>0$.
Then, uniformly over measurable families $(J_\tau)_{0\le\tau\le T_*}$
taking values in a fixed bounded subset of $\cS(\R^{12})$, we have
\begin{align}
 &\sup_{\tau\le T_*}|\langle K_h(\tau)-K_h^0(\tau),J_\tau\rangle|
 +\int_0^{T_*}|\langle \mathcal E_h(\tau)-\mathcal E_h^0(\tau),
 J_\tau\rangle|\dd\tau=o(1),\label{e:compare2}\\
 &\int_0^{T_*}|\langle\mathcal E_h^0(\tau),J_\tau\rangle|\dd\tau=o(1)
 .\label{e:cancel}
\end{align}
\end{proposition}
For the third marginal, an $L^1$ estimate in time suffices, since
the corresponding term in \eqref{e:profile} is integrated in time.

\begin{proof}[Proof of Theorem~\ref{t:heavy} assuming Proposition~\ref{prop:compare}]
Let $T_*\ge b$. The Wigner function of the freely evolved
one-particle state at time $h\tau$ is $g_{h,\tau}(x,v)
=g_h(x-h\tau v,v)$. For any sequence $\tau_h\in[0,T_*]$ and $a\in
L^2$, it follows from Cauchy--Schwarz, weak convergence of $g_h$,
and strong continuity of free transport that
\begin{equation}
 \left|\int(g_{h,\tau_h}-g)a\right|
 \le\|g_h\|_2\|a(x+h\tau_h v,v)-a(x,v)\|_2
 +\left|\int(g_h-g)a\right|\longrightarrow0 .
\end{equation}
The density of simple tensors in $L^2$ and the uniform $L^2$
bound on $g_h$ then imply that $g_{h,\tau_h}^{\otimes2}\rightharpoonup g^{\otimes2}$
in $L^2$. Moreover, by \eqref{initial} and the interpolation
estimate \eqref{e:joint} below,
\begin{equation}\label{freeprod}
 \|D_{\bfx}^{s_0}g_{h,\tau_h}^{\otimes2}\|_2
 =\|\br{\nabla_x}^{s_0}g_h\|_2^2\lesssim 1.
\end{equation}
Decreasing $s_0$ if necessary, we may assume that $1<s_0<3/2$. Taking
the Fourier transform in the velocity variables, we thus obtain
weak convergence in $\cH_2^{s_0}$.
Writing $\check g(X,u)=\int e^{\ii u\cdot w}g(X,w)\dd w$ and
similarly for $g_{h,r}$, we deduce from Lemma~\ref{l:trace} that
\begin{equation}
 \check g_{h,\tau_h}(X,u+v)\check g_{h,\tau_h}(X,u-v)
 \rightharpoonup\check g(X,u+v)\check g(X,u-v)
 \quad\text{in }L^2_{X,u,v}.
\end{equation}
On the other hand, for $0<\alpha<\min(1,2s_0-3/2)$ and $J\in\cS$,
it follows from \eqref{e:trace} and \eqref{freeprod} that
\begin{equation}
\begin{aligned}
 &\sup_{0\le r\le T_*}
 \left|\left\langle K_h^0(r)-
 \check g_{h,r}(X,u+v)\check g_{h,r}(X,u-v),J\right\rangle\right|\\
 &\qquad\lesssim h^\alpha\int |z|^\alpha
       \|J(\cdot,z,\cdot,\cdot)\|_{L^2_{X,u,v}}\dd z .
\end{aligned}
\end{equation}
Consequently, for every compact subset $\mathcal K$ of $\cS(\R^{12})$,
\begin{equation}\label{e:freepair}
 \sup_{\substack{0\le r\le T_*\\J\in\mathcal K}}
 |\langle K_h^0(r)-A,J\rangle|\longrightarrow0,\qquad
 A(X,u,v)\coloneqq\check g(X,u+v)\check g(X,u-v).
\end{equation}
Indeed, given $r_h,J_h$ in the indicated sets, we may pass to a
subsequence along which $J_h\to J$ in $\cS$. The error in replacing
the two spatial arguments by $X$ is then $O(h^\alpha)$, and
$\int J_h\dd z\to\int J\dd z$ strongly in $L^2_{X,u,v}$. The
assertion now follows from the preceding weak convergence.

Note that $A\ne0$, since by a change of variables, Plancherel's
theorem, and Sobolev embedding,
\begin{equation}
 0<\|A\|_2^2
 =\frac{(2\pi)^6}{8}\int_{\R^3}
 \left(\int_{\R^3}|g(X,w)|^2\dd w\right)^2\dd X
 \lesssim\|\br{\nabla_X}^{s_0}g\|_2^4<\infty.
\end{equation}

Recall that $D(z,v)=\phi(z+v)-\phi(z-v)$ and set
\begin{equation}\label{propagators}
 S_\tau\coloneqq e^{\ii\tau\nabla_z\cdot\nabla_v},\qquad
 S_{\tau,h}\coloneqq S_\tau e^{\ii h\tau\nabla_X\cdot\nabla_u/2}.
\end{equation}
Applying Duhamel's formula to \eqref{e:micro}, we obtain
\begin{equation}\label{e:profile}
 \begin{aligned}
 \frac{K_h(\tau)-K_h^0(\tau)}{\sqrt h}
 &=-\ii\int_0^\tau S_{\tau-r,h}\big(DK_h(r)+(1-2/N)\mathcal E_h(r)\big)\dd r\\
 &\longrightarrow -\ii\int_0^\tau S_{\tau-r}(DA)\dd r
 \eqqcolon B_\tau
 \end{aligned}
\end{equation}
in $\cS'$, uniformly for $0\le\tau\le T_*$. To see the convergence,
note that the multipliers in \eqref{propagators} are even, so that
the corresponding operators are equal to their transposes with
respect to the bilinear pairing. Testing against $J\in\cS$ and using
the triangle inequality, we obtain the bound
\begin{equation}
\begin{aligned}
 &\sup_{0\le\tau\le T_*}
 \left|\left\langle\frac{K_h(\tau)-K_h^0(\tau)}{\sqrt h}-B_\tau,J\right\rangle\right|\\
 &\quad\le T_*\!\sup_{r,\lambda\in[0,T_*]}
 |\langle K_h(r)-K_h^0(r),D S_{\lambda,h}J\rangle|\\
 &\qquad+\sup_{0\le\tau\le T_*}\int_0^\tau
 |\langle\mathcal E_h(r), S_{\tau-r,h}J\rangle|\dd r\\
 &\qquad+T_*\!\sup_{r,\lambda\in[0,T_*]}
 |\langle K_h^0(r)-A,D S_{\lambda,h}J\rangle|\\
 &\qquad+T_*\|DA\|_2\sup_{\lambda\in[0,T_*]}
 \|(S_{\lambda,h}-S_\lambda)J\|_2=o(1).
\end{aligned}
\end{equation}
By \eqref{propagators}, $S_{\lambda,h}J$ and $D S_{\lambda,h}J$
range over compact subsets of $\cS$ as $(\lambda,h)$ ranges over
$[0,T_*]\times[0,1]$. The first term tends to zero by
\eqref{e:compare2}. For the second, we extend
$S_{\tau-r,h}J$ by zero for $r>\tau$ and apply \eqref{e:compare2} to
$\mathcal E_h-\mathcal E_h^0$ and \eqref{e:cancel} to $\mathcal
E_h^0$. The third term tends to zero by \eqref{e:freepair} and the
last by \eqref{nonperiod} and the uniform convergence of
$S_{\lambda,h}J$ to $S_\lambda J$.

We claim that $B_\tau\ne0$ for \emph{every} $\tau>0$. Indeed, taking
the Fourier transform in $(z,v)$, we have
\begin{equation}
 \wh B_\tau=-\ii\left(\int_0^\tau e^{-\ii r\zeta\cdot\nu}\dd r\right)
 \wh{DA},\qquad
 \left|\int_0^\tau e^{-\ii r\zeta\cdot\nu}\dd r\right|
 =\frac{2|\sin(\tau\zeta\cdot\nu/2)|}{|\zeta\cdot\nu|},
\end{equation}
with the quotient understood by continuity at $\zeta\cdot\nu=0$.
The multiplier vanishes only on a countable union of hypersurfaces,
while $DA$ is a nonzero $L^2$ function by \eqref{nonperiod}.

Suppose now that \eqref{e:blow} fails. Passing to a subsequence,
we may find $\tau_h\in[a,b]$ converging to some $\tau\in[a,b]$ such that
$h^{2(s-1)}\mathfrak C_s(R_2(h\tau_h))\to0$. For $J$ as in
\eqref{support}, it follows from \eqref{e:profile} and
\eqref{e:detect}, applied at orders $s$ and $s_0$ to the interacting
and free evolutions, respectively, that
\begin{equation}
 \begin{aligned}
 |\langle J,B_\tau\rangle|
 &=\lim_{h\to0}\frac1{\sqrt h}
 |\langle J,K_h(\tau_h)-K_h^0(\tau_h)\rangle|\\
 &\lesssim_J\limsup_{h\to0}
 \big(h^{2s-2}\mathfrak C_s(R_2(h\tau_h))+h^{2s_0-2}\big)=0,
 \end{aligned}
\end{equation}
where we have used the continuity of $\tau\mapsto B_\tau$ in
$L^2$. Since the union of these test functions over $c,C$ is
dense in $L^2$, this contradicts the preceding claim.
\end{proof}

\begin{remark}
For fixed $\tau>0$, choose $J$ as in \eqref{support} such that
$\langle J,B_\tau\rangle\ne0$. It follows from the first inequality
in \eqref{project} and \eqref{e:profile} that
\begin{equation}
 \|P_hG_{2,\id}(h\tau)\|_2+\|P_hG_{2,(12)}(h\tau)\|_2
 \gtrsim_{\tau,J} h^{3/2}\sqrt h=h^2
\end{equation}
for every decomposition and all sufficiently small $h$.
Thus, even at $s=1$, the contribution of arbitrarily high spatial
frequencies to the sum of the two Sobolev norms cannot be made
uniformly small.
\end{remark}

\subsection{Two space-time estimates for free evolution}
Before proving Proposition~\ref{prop:compare}, we need two estimates
for the spatial density under the free evolution. The first controls
the number of particles close to a given particle, and the second
will be used to estimate the contribution of the third particle in
\eqref{e:micro}. Observe that although the map
$G(x,v)\mapsto G(x-ha v,v)$ is an isometry of
$H_x^{s_0}L^2_v$, the analogous assertion for the mixed norms in
\eqref{initial} fails in general.
For the remainder of this section, we write $G=g_h$,
$F=\br{\nabla_x}^{s_0}G$ and denote by $n_a$ the spatial probability
density of the freely evolved one-particle state at time $ha$.
Decreasing $s_0$ and $\epsilon$ if necessary, we may assume that
$1<s_0<3/2$, $0<\epsilon<1$, and $2s_0-2<\epsilon$. With this choice
of exponents, \eqref{initial} implies that
\begin{equation}\label{e:joint}
 \|F\|_{L^2_xL^1_v}+
 \|\br v^{2+\epsilon} F\|_{L^2_xL^\infty_v}\leq C,
 \qquad \|\br v^{1+\epsilon/2}F\|_2\leq C.
\end{equation}
The last estimate follows by integrating
\begin{equation}
 \int\br v^{2+\epsilon}|F(x,v)|^2\dd v
 \le\|\br v^{2+\epsilon}F(x,\cdot)\|_\infty\|F(x,\cdot)\|_1
\end{equation}
in $x$ and applying Cauchy--Schwarz.

\begin{lemma}\label{free:est}
Suppose that $\|F\|_{L^2_xL^1_v}$ and
$\|\br v^{1+\epsilon/2}F\|_2$ are uniformly bounded, where
$1<s_0<3/2$ and $2s_0-2<\epsilon$. Then for every fixed $T_*>0$,
we have
\begin{align}
 \int_0^{T_*}\|n_a\|_\infty\dd a
 &\lesssim h^{s_0-3/2},\label{e:tt}\\
 \int_0^{T_*}\int n_a(x)|b(x)|^2\dd x\dd a
 &\lesssim_{s'} \|b\|_{H^{s'}}^2,\qquad 1<s'<s_0 .
 \label{e:flight}
\end{align}
\end{lemma}

\begin{proof}
We first prove \eqref{e:tt}. Let $J_\sigma$ denote the positive Bessel kernel of order $\sigma$,
\begin{equation}
 J_\sigma(x)=\frac1{\Gamma(\sigma/2)}\int_0^\infty
 (4\pi r)^{-3/2}e^{-|x|^2/(4r)}e^{-r}r^{\sigma/2-1}\dd r.
\end{equation}
For $0<\sigma<3$, the change of variables $r=|x|^2t$ in this
formula and its derivative gives $J_\sigma(x)\lesssim |x|^{\sigma-3}$
and $|\nabla J_\sigma(x)|\lesssim |x|^{\sigma-4}$. Both decay rapidly
at infinity since $r+|x|^2/(4r)\ge |x|$.

Since $G=J_{s_0}*_{x}F$, we may majorize $|G|$ by
$J_{s_0}*_{x}|F|$. For any measurable $X:[0,T_*]\to\R^3$,
Tonelli's theorem and Cauchy--Schwarz give
\begin{equation}
 \begin{aligned}
  &\left(\int_0^{T_*}\int
  (J_{s_0}*_{x}|F|)(X(a)-ha v,v)\dd v\dd a\right)^2\\
  &\quad=\left(\iint |F(y,v)|\int_0^{T_*}
  J_{s_0}(X(a)-ha v-y)\dd a\dd y\dd v\right)^2\\
  &\quad\le\|\br v^{1+\epsilon/2}F\|_2^2
  \iint\br v^{-2-\epsilon}
  \left|\int_0^{T_*}J_{s_0}(X(a)-ha v-y)\dd a\right|^2\dd y\dd v.
 \end{aligned}
\end{equation}
Expanding the square and using the identity
$J_{s_0}*J_{s_0}=J_{2s_0}$, we obtain
\begin{equation}
 \begin{aligned}
  &\int_0^{T_*}\int_0^{T_*}\int\br v^{-2-\epsilon}
  J_{2s_0}(X(a)-X(b)-h(a-b)v)\dd v\dd a\dd b\\
  &\quad\lesssim h^{2s_0-3}
  \int_0^{T_*}\int_0^{T_*}|a-b|^{2s_0-3}\dd a\dd b
  \int_0^\infty\br r^{-2-\epsilon}r^{2s_0-1}\dd r
  \lesssim_{T_*,s_0,\epsilon} h^{2s_0-3}.
 \end{aligned}
\end{equation}
To see why the first inequality is uniform in $X$, let $a\ne b$ and
set $y=(X(a)-X(b))/(h(a-b))$. We use the bound
$J_{2s_0}(x)\lesssim|x|^{2s_0-3}$. Writing the two factors below as
integrals of the indicators of their superlevel sets, we see from
$|B(0,r)\cap B(y,r')|\le |B(0,\min(r,r'))|$ that
\begin{equation}
 \int\br v^{-2-\epsilon}|v-y|^{2s_0-3}\dd v
 \le\int\br v^{-2-\epsilon}|v|^{2s_0-3}\dd v
 =4\pi\int_0^\infty\br r^{-2-\epsilon}r^{2s_0-1}\dd r .
\end{equation}
The time integral is finite since $s_0>1$, and the radial integral
is finite since $2s_0-2<\epsilon$.

By the heat kernel formula and Fatou's lemma, the function
$x\mapsto\int(J_{s_0}*_{x}|F|)(x-ha v,v)\dd v$ is lower
semicontinuous, possibly taking the value $+\infty$. Its supremum
may thus be taken over a countable dense set. Choosing $X(a)$ to
be the first maximizer among the first $j$ points of this set
and using monotone convergence as $j\to\infty$, we conclude that
\begin{equation}\label{absolutefree}
 \int_0^{T_*}\left\|\int |G(\cdot-ha v,v)|\dd v\right\|_\infty\dd a
 \lesssim h^{s_0-3/2}.
\end{equation}
Let $\rho_h(a)$ denote the freely evolved density matrix at time
$ha$ and let $\psi,\chi\in C_c^\infty(\R^3)$ with $\chi=1$ near
zero. For a.e.\ $a$, we can write
\begin{equation}
\begin{aligned}
 \int\psi(x)n_a(x)\dd x
 &=\Tr(\rho_h(a)\psi)
 =\lim_{R\to\infty}\Tr\big(\rho_h(a)\Op_h(\psi(x)\chi(v/R))\big)\\
 &=\lim_{R\to\infty}\int \psi(x)\chi(v/R)G(x-ha v,v)\dd x\dd v\\
 &=\int\psi(x)\left(\int G(x-ha v,v)\dd v\right)\dd x .
\end{aligned}
\end{equation}
In the first line, we have used \eqref{unitary} and the strong
continuity of translations. The second line follows from
\eqref{duality} and the ultimate line from dominated convergence by
\eqref{absolutefree}. In particular, \eqref{absolutefree} implies
\eqref{e:tt}.

In proving \eqref{e:flight}, we shall also use the positivity of
the density matrix, since we do not have a uniform $L^1$ bound on
its Wigner function. Let $P=-\ii h\nabla$ and $0\le\chi\le1$ be
a smooth, compactly supported cutoff identically one on the unit
ball. Since
\begin{equation}
 \begin{aligned}
 \langle\psi,\rho_h\psi\rangle
 &=\|\rho_h^{1/2}\chi(hP)\psi+
       \rho_h^{1/2}(1-\chi(hP))\psi\|_2^2\\
 &\le2\|\rho_h^{1/2}\chi(hP)\psi\|_2^2+
 2\|\rho_h^{1/2}(1-\chi(hP))\psi\|_2^2,
 \end{aligned}
\end{equation}
it suffices to prove the estimate for each of the two density
matrices in the right-hand side. We may first assume that $b\in\cS$
and then argue by approximation and Fatou's lemma.

For the low-frequency part $\chi(hP)\rho_h\chi(hP)$, the Wigner
transform in spatial Fourier variables $(\eta,v)$ is
\begin{equation}
 \chi(hv+h^2\eta/2)\chi(hv-h^2\eta/2)\wh G(\eta,v).
\end{equation}
This follows by Fourier transforming the two kernel arguments in
\eqref{e:W}. In particular, the symbol is supported on $|v|\leq C/h$
and is obtained by spatial convolution of $G(\cdot,v)$ against
kernels dominated uniformly by $C_A h^{-6}\br{x/h^2}^{-A}$.
Let $M_h$ denote this majorant and $n_a^{\rm low}$ the density of
the low-frequency part. Using the bound $|G|\leq J_{s_0}*_{x}|F|$,
we obtain, for $0\le a\le T_*$,
\begin{equation}
 \begin{aligned}
 \int n_a^{\rm low}(x)|b(x)|^2\dd x
 &\le\int_{|v|\le C/h}\int |F(y,v)|
 (M_h*J_{s_0}*|b|^2)(y+ha v)\dd y\dd v\\
 &\le\|F\|_{L^2_xL^1_v}\|M_h\|_1
 \left\|\sup_{|z|\le CT_*}(J_{s_0}*|b|^2)(\cdot+z)\right\|_2\\
 &\lesssim\|b\|_{H^{s'}}^2.
 \end{aligned}
\end{equation}
Here, the second inequality follows from the bound $ha|v|\le CT_*$
on the domain of integration, the Cauchy--Schwarz inequality, and
Young's inequality.
To see the last inequality, let $Q_j=j+[0,1)^3$, $j\in\mathbb Z^3$,
and let $Q_j^*$ be a concentric enlargement by a sufficiently large
factor depending on $T_*$. Splitting the convolution integral over
$Q_j^*$ and its complement, we find that
\begin{equation}
 \sup_{y\in Q_j,\,|z|\le CT_*}(J_{s_0}*|b|^2)(y+z)
 \lesssim \|b\|_{H^1(Q_j^*)}^2+
 \sum_{i\in\mathbb Z^3}\br{i-j}^{-4}\|b\|_{L^2(Q_i)}^2 .
\end{equation}
The contribution of $Q_j^*$ is bounded by
$\|J_{s_0}\|_{3/2}\|b\|_{L^6(Q_j^*)}^2\lesssim\|b\|_{H^1(Q_j^*)}^2$,
since $s_0>1$. For $x\in Q_i\setminus Q_j^*$, we have
$J_{s_0}(y+z-x)\lesssim\br{i-j}^{-4}$ by rapid decay. Bounding the
$\ell^2$ norm in $j$ by the $\ell^1$ norm and using bounded overlap,
we obtain
\begin{equation}
\begin{aligned}
 \left\|\sup_{|z|\le CT_*}(J_{s_0}*|b|^2)(\cdot+z)\right\|_2
 &\lesssim \sum_j\|b\|_{H^1(Q_j^*)}^2+
 \sum_i\|b\|_{L^2(Q_i)}^2\sum_j\br{i-j}^{-4}\\
 &\lesssim \|b\|_{H^1}^2\le\|b\|_{H^{s'}}^2 ,
\end{aligned}
\end{equation}
as desired.

To treat the high-frequency part, we show that if $\wh\psi$ is
supported on $|\xi|\geq h^{-2}$ in ordinary spatial frequencies, then
\begin{equation}\label{e:highflight}
 \int_\R\int_{\R^3}|b(x)|^2
 \big|e^{\ii h^2 a\Delta/2}\psi(x)\big|^2\dd x\dd a
 \leq C_{s'}\|b\|_{H^{s'}}^2\|\psi\|_2^2 .
\end{equation}
To prove \eqref{e:highflight}, we use the standard reduction of
a smoothing estimate for the Schr\"odinger equation to a family of
Fourier restriction estimates on spheres (see \cite{RV},
\cite[proof of Theorem~1.1]{BBCRV}, and \cite[Section~2.1]{Seo}). We include the details for our particular
weight. Let $S\subset\R^3$ be
an arbitrary sphere equipped with surface measure. As
$|S\cap B(p,r)|\lesssim r^2$ uniformly in $S,p,r$, it follows by
summing over dyadic annuli that
\begin{equation}
 \sup_{S,p}\int_S\br{p-q}^{-2s'}\dd S(q)
 \lesssim 1+\sum_{j\ge0}2^{(2-2s')j}\lesssim_{s'}1.
\end{equation}
Setting $B(p)=\br p^{s'}|\wh b(p)|$, we use Cauchy--Schwarz in
$(p,q)$ to obtain
\begin{equation}\label{sphere}
 \begin{aligned}
 \int_S|\wh{|b|^2}(q)|\dd S(q)
 &\lesssim\int_S\int B(p)\br{p-q}^{-s'}B(p-q)\br p^{-s'}\dd p\dd S(q)\\
 &\le\left(\int B(p)^2\int_S\br{p-q}^{-2s'}\dd S(q)\dd p\right)^{1/2}\\
 &\quad\times\left(\int B(p)^2\int_S\br{p+q}^{-2s'}\dd S(q)\dd p\right)^{1/2}
 \lesssim_{s'}\|b\|_{H^{s'}}^2 .
 \end{aligned}
\end{equation}
Passing to polar coordinates and then changing variables
$\lambda=h^2r^2/2$, we have
\begin{equation}
 \begin{aligned}
 e^{\ii h^2a\Delta/2}\psi(x)
 &=\frac1{(2\pi)^3}\int_{h^{-2}}^\infty e^{-\ii ah^2r^2/2}
 \int_{|\xi|=r} e^{\ii x\cdot\xi}\wh\psi(\xi)\dd S(\xi)\dd r\\
 &=\frac1{(2\pi)^3}\int_{1/(2h^2)}^\infty
 e^{-\ii a\lambda}\frac1{h^2r}
 \int_{|\xi|=r}e^{\ii x\cdot\xi}\wh\psi(\xi)\dd S(\xi)\dd\lambda,
 \qquad r=\sqrt{2\lambda}/h .
 \end{aligned}
\end{equation}
Applying Plancherel's theorem in $a$, expanding the square,
integrating in $x$, and returning to the $r$ variable, we see
that the left-hand side of \eqref{e:highflight} is bounded by
\begin{equation}
 C\int_{h^{-2}}^\infty\frac{\dd r}{h^2 r}
 \iint_{|\xi|=|\xi'|=r}
 |\wh\psi(\xi)\wh\psi(\xi')|
 |\wh{|b|^2}(\xi-\xi')|\dd S(\xi)\dd S(\xi').
\end{equation}
For fixed $\xi$, the variable $\xi-\xi'$ ranges over a sphere
with the same surface measure. By \eqref{sphere} and Schur's
test, the preceding expression is
\begin{equation}
 \lesssim_{s'}\|b\|_{H^{s'}}^2\int_{h^{-2}}^\infty
 \frac1{h^2r}\int_{|\xi|=r}|\wh\psi(\xi)|^2\dd S(\xi)\dd r
 \lesssim\|b\|_{H^{s'}}^2\|\psi\|_2^2,
\end{equation}
as desired.
By approximation, \eqref{e:highflight} holds for arbitrary $L^2$
data with the indicated Fourier support. Applying this estimate to
$(1-\chi(hP))\psi$ for each $\psi$ in an orthonormal eigenbasis of
$\rho_h$ and summing with the corresponding eigenvalues, we conclude
the proof of \eqref{e:flight}, since $\|(1-\chi(hP))\psi\|_2\le1$
and $\Tr\rho_h=1$.
\end{proof}

\subsection{Truncation of the interaction and propagation of weights}

To understand the need for a truncation, observe that the
interaction of a given particle with the remaining $N-1$ particles
is bounded in operator norm by $(N-1)\sqrt h\,\|\phi\|_\infty$.
For the free product state, however, the expectation of the
\emph{absolute value} of this interaction is at most
\begin{equation}
 \begin{aligned}
 &(N-1)\sqrt h\iint|\phi((x-y)/h)|n_a(x)n_a(y)\dd x\dd y\\
 &\qquad\le (N-1)h^3\sqrt h\,\|\phi\|_1\|n_a\|_\infty
 \le\sqrt h\,\|\phi\|_1\|n_a\|_\infty .
 \end{aligned}
\end{equation}
By \eqref{e:tt}, this last expression is small in $L^1_a$.
We shall truncate the interaction so that its first derivatives
in microscopic coordinates are bounded by a constant times
$\sqrt h K(a)$, where $K(a)=h^{-\eta}(1+\|n_a\|_\infty)$
(see \eqref{cutlevel}--\eqref{e:force} below). We then use
the free evolution to estimate the probability that the truncated
potential differs from the original one.

In the microscopic coordinates
$r_i=y_i/h$, $\tau=t/h$, we write $P_i=-\ii\nabla_{r_i}$. The
unitarily dilated Hamiltonian generating the $\tau$ evolution is
\begin{equation}
 H_{\rm free}+V,\qquad H_{\rm free}=\tfrac12\sum_i|P_i|^2,
 \qquad V=\sqrt h\sum_{i<j}\phi(r_i-r_j).
\end{equation}
Throughout this subsection, we suppress the dilation of the states
and observables and denote the full and free propagators by $U$ and
$U_0$, respectively. At microscopic time $a$, we truncate the
interaction according to the number of particles near each member of
a pair. Let
\begin{equation}\label{cutlevel}
 K(a)=h^{-\eta}(1+\|n_a\|_\infty),\qquad 0<\eta<s_0-1 .
\end{equation}
We choose a measurable version of $K$, setting $K(a)=N$ on
the exceptional null set where $\|n_a\|_\infty=\infty$. When
$K(a)\ge N$, we use the full potential. By \eqref{e:tt},
the quantity which will control the errors satisfies
\begin{equation}\label{e:epsint}
 E_h=\sqrt h\int_0^{T_*}K(a)\dd a
 \lesssim h^{s_0-1-\eta}=o(1).
\end{equation}
With $K=K(a)$, we set
\begin{equation}
 m(r)=\br r^{-2L},\qquad
 D_i=\sum_{j=1}^N m(r_i-r_j),\qquad
 V_c=\sqrt h\sum_{i<j}\phi(r_i-r_j)\chi(D_i/K)\chi(D_j/K),
\end{equation}
where $L$ is a sufficiently large even integer and $\chi$ is
smooth, equal to one on $[0,1]$, and zero on $[2,\infty)$.
For fixed $N,h$, the potential $V_c$ is bounded and measurable in
time, with uniformly bounded spatial derivatives of every fixed
order. In the interaction picture, the time-ordered series applied
to any $L^2$ function therefore converges in norm. This gives
the propagator $U_c$ for $H_{\rm free}+V_c$ with initial time zero
and justifies the use of Duhamel's formula below.

Setting $\epsilon_h(a)=\sqrt h K(a)$, we shall show that
\begin{equation}\label{e:force}
 \sup_{|\alpha|=j}\norm{\pa^\alpha V_c}_\infty
 \leq C_j\epsilon_h(a),\qquad j\geq1,
\end{equation}
where the constants are independent of the labels and of $N$.
To see this, recall that every derivative of $\phi$ or $m$ is
bounded by $C_j m$. We first observe that, uniformly in $y$,
\begin{equation}\label{cubes}
 \sum_{i:D_i\leq2K}m(r_i-y)\leq C K.
\end{equation}
If a unit cube $Q$ contains a particle $r_i$ with $D_i\le2K$, then
$|r_j-r_i|\le\sqrt3$ for every $r_j\in Q$, so that
\begin{equation}
 4^{-L}\#\{j:r_j\in Q\}\le\sum_{j:r_j\in Q}m(r_i-r_j)\le D_i\le2K.
\end{equation}
Summing over the unit cubes of the integer lattice and using the
summability of $\sup_{r\in Q}m(r-y)$, uniformly in $y$, gives
\eqref{cubes}.

Write $m_{ij}=m(r_i-r_j)$. Since every derivative of $D_i$ is
bounded by a constant times $D_i$, the derivatives of $\chi(D_i/K)$
are uniformly bounded on their support $D_i\le2K$. If $l\ne i$,
we have the more precise bound
\begin{equation}
 \nabla_{r_l}\chi(D_i/K)=-K^{-1}\chi'(D_i/K)\nabla m(r_i-r_l),
 \qquad
 |\pa^\nu\nabla_{r_l}\chi(D_i/K)|
 \lesssim_\nu \frac{m_{il}}K\mathbf1_{\{D_i\le2K\}}.
\end{equation}
Each further derivative of $\nabla m(r_i-r_l)$ is again bounded by a
constant times $m_{il}$. Now, given $|\alpha|=j_0\ge1$, let $l$ be a
label differentiated in $\pa^\alpha$. Splitting the sum defining
$V_c$ according to whether or not $l\in\{i,j\}$, we find by symmetry
that
\begin{equation}
 \begin{aligned}
 h^{-1/2}|\pa^\alpha V_c|
 &\lesssim_{j_0}\mathbf1_{\{D_l\le2K\}}\sum_{i=1}^Nm_{li}
 +\sum_{i:D_i\le2K}\frac{m_{il}}K\sum_{j=1}^Nm_{ij}\\
 &\le 2K+2\sum_{i:D_i\le2K}m_{il}\lesssim K,
 \end{aligned}
\end{equation}
which proves \eqref{e:force}.

We shall use the following weighted estimate for $U_c$ twice. To
remove the truncation, it suffices to take a weight in the relative
positions. To compare observables in Lemma~\ref{local:lemma} below,
we shall also need a weight in the first two momenta.

\begin{lemma}\label{weightedflow}
For fixed $k\ge2$ and a nonnegative even integer $D$, put
\begin{equation}\label{weights}
 W=W_xW_p,\quad W_x=\prod_{j=2}^k\br{r_j-r_1}^{L},\quad
 W_p=\br{P_1}^{D}\br{P_2}^{D},\quad W_\lambda=U_0(\lambda)^* WU_0(\lambda).
\end{equation}
Then, for every $\psi\in L^2$,
\begin{align}
 \|W_\lambda^{-1}[V_c(a),W_\lambda]\|_{\rm op}
&\le C\epsilon_h(a),&&0\le a,\lambda\le T_*,\label{e:commweight}\\
 \|W_{\tau-a}^{-1}U_c(a)\psi\|_2
&\le e^{C E_h}\|W_\tau^{-1}\psi\|_2,&&0\le a\le\tau\le T_*,\label{e:prop}
\end{align}
where $C$ may depend on $k,L,D,T_*$.
\end{lemma}
\begin{proof}
We first work on Schwartz functions. Conjugating $W$ by $U_0(\lambda)$, we obtain
$W_\lambda=(\prod_{j=2}^k\br{Q_j}^L) W_p$, where
$Q_j=r_j-r_1+\lambda(P_j-P_1)$. Let $Z_1\cdots Z_n$ be a monomial
in this polynomial, with the components of the $Q_j$ preceding
those of $P_1,P_2$. For $b$ a multiplication operator,
we use the commutator identities
\begin{equation}
 \begin{aligned}
  {[V_c,Z_1\cdots Z_n]}
  &=\sum_{\ell=1}^n Z_1\cdots Z_{\ell-1}[V_c,Z_\ell]Z_{\ell+1}\cdots Z_n,\\
  {[b,Q_j]}&=\ii\lambda(\nabla_{r_j}-\nabla_{r_1})b,\qquad
  [b,P_j]=\ii\nabla_{r_j}b .
 \end{aligned}
\end{equation}
Moving each derivative of $V_c$ to the right by the last two
identities, we obtain a sum of terms of the form
\begin{equation}
 \bigg(\prod_{j=2}^k Q_j^{\alpha_j}\bigg)
 P_1^{\beta_1}P_2^{\beta_2}\pa^\gamma V_c,\qquad
 |\alpha_j|\le L,\quad |\beta_i|\le D,\quad |\gamma|\ge1 .
\end{equation}
The number of terms and their coefficients are bounded in terms
of $k,L,D,T_*$ only. By \eqref{e:force}, it remains to bound the
operator preceding $\pa^\gamma V_c$ after multiplication on the
left by $W_\lambda^{-1}$. Conjugating this operator by $U_0(\lambda)$
gives
\begin{equation}
 U_0(\lambda)W_\lambda^{-1}\bigg(\prod_{j=2}^kQ_j^{\alpha_j}\bigg)
 P_1^{\beta_1}P_2^{\beta_2}U_0(\lambda)^*
 =W_p^{-1}\underbrace{\prod_{j=2}^k
 \frac{(r_j-r_1)^{\alpha_j}}{\br{r_j-r_1}^L}}_{\eqqcolon b_\alpha}
 P_1^{\beta_1}P_2^{\beta_2}.
\end{equation}
By duality, the Leibniz rule, and Plancherel's theorem,
\begin{equation}
 \begin{aligned}
 \|W_p^{-1}b_\alpha P_1^{\beta_1}P_2^{\beta_2}\|_{\rm op}
 &\lesssim_D\sum_{\nu_i\le\beta_i}
 \|\pa_{r_1}^{\beta_1-\nu_1}\pa_{r_2}^{\beta_2-\nu_2}b_\alpha\|_\infty
 \|P_1^{\nu_1}P_2^{\nu_2}W_p^{-1}\|_{\rm op}\lesssim_{k,L,D}1,
 \end{aligned}
\end{equation}
since all derivatives of $b_\alpha$ are bounded. Thus,
$W_\lambda^{-1}[V_c(a),W_\lambda]$ extends to a bounded operator
on $L^2$ satisfying \eqref{e:commweight}.

The reason for evaluating the weight in \eqref{e:prop} at $\tau-a$
is that $W_{\tau-a}^{-1}U_0(a)=U_0(a)W_\tau^{-1}$, so that for the
free evolution the norm in the left-hand side is constant in $a$.
Differentiating on Schwartz functions, we obtain
\begin{equation}
 \ii\pa_a W_{\tau-a}^{-1}
 =H_{\rm free}W_{\tau-a}^{-1}-W_{\tau-a}^{-1}H_{\rm free}.
\end{equation}
Setting $\xi(a)=W_{\tau-a}^{-1}U_c(a)\psi$ and $\lambda=\tau-a$, we
see from the product rule that for a.e.\ $a$,
\begin{equation}
 \begin{aligned}
  \ii\pa_a\xi
  &=H_{\rm free}\xi+W_\lambda^{-1}V_c(a)U_c(a)\psi\\
  &=(H_{\rm free}+V_c(a))\xi+W_\lambda^{-1}[V_c(a),W_\lambda]\xi .
 \end{aligned}
\end{equation}
By the self-adjointness of $H_{\rm free}+V_c(a)$ and
\eqref{e:commweight},
\begin{equation}
 \left|\frac{\dd}{\dd a}\|\xi(a)\|_2^2\right|
 \le 2\|W_\lambda^{-1}[V_c(a),W_\lambda]\|_{\rm op}\|\xi(a)\|_2^2
 \lesssim\epsilon_h(a)\|\xi(a)\|_2^2 .
\end{equation}
Gronwall's lemma and \eqref{e:epsint} give \eqref{e:prop}.

For fixed $N,h$, conjugating the position and momentum operators
by the free evolution, we see that the free group is bounded on
compact time intervals with respect to each of the norms
$\sum_{|\alpha|+|\beta|\le m}\|\mathbf r^\alpha\pa^\beta\psi\|_2$.
Multiplication by $V_c(a)$ is bounded in these norms uniformly in
$a$ by the Leibniz rule. The iterated
Duhamel series therefore preserves Schwartz space and gives the
differential identity almost everywhere. Since $W_\lambda^{-1}$
is bounded, \eqref{e:prop} follows for general $\psi$ by density.
\end{proof}

Let us now estimate the error due to the truncation. For $D=0$,
independence under the free evolution implies that
\begin{equation}\label{e:cost}
 \begin{aligned}
  \Tr(\Gamma_N(0)W_a^{-2})
  &=\int n_a(y)\left[\int n_a(y')\br{(y-y')/h}^{-2L}\dd y'
  \right]^{k-1}\dd y\\
  &\lesssim_k(h^3\|n_a\|_\infty)^{k-1}.
 \end{aligned}
\end{equation}
Let $\mathbb P_{c,a}$ denote the position law of the state
$U_c(a)\Gamma_N(0)U_c(a)^*$ and $\mathrm{HS}$ the Hilbert--Schmidt
norm. To pass to the truncated evolution, we apply \eqref{e:prop}
with $\tau=a$ to each column of $\Gamma_N(0)^{1/2}$, obtaining
\begin{equation}
\begin{aligned}
 \mathbb E_{c,a}\prod_{l=2}^k m(r_l-r_1)
 &=\Tr\big(U_c(a)\Gamma_N(0)U_c(a)^*W^{-2}\big)\\
 &=\|W^{-1}U_c(a)\Gamma_N(0)^{1/2}\|_{\rm HS}^2\\
 &\le e^{2CE_h}\|W_a^{-1}\Gamma_N(0)^{1/2}\|_{\rm HS}^2
 \lesssim_k(h^3\|n_a\|_\infty)^{k-1}.
\end{aligned}
\end{equation}
Here, the ultimate inequality follows from \eqref{e:epsint} and
\eqref{e:cost}. Expanding $D_i^j$, we group the terms according to
the number $\ell$ of distinct labels other than $i$. Since $0<m\le1$
and $Nh^3=1$,
it follows by symmetry and the preceding bound with $k=\ell+1$
for $\ell\ge1$ that
\begin{equation}
 \begin{aligned}
  \mathbb E_{c,a}D_i^j&\le C_j\sum_{\ell=0}^j
  N^\ell(h^3\|n_a\|_\infty)^\ell\lesssim_j(1+\|n_a\|_\infty)^j,\\
  \mathbb P_{c,a}\big(\max_i D_i>K(a)\big)&\le C_j h^{j\eta-3}.
 \end{aligned}
\end{equation}
Since the difference of the potentials vanishes off this event and
is bounded by $C\sqrt h N^2$, it follows from Duhamel's formula
that, for any $A>0$ and $j$ sufficiently large depending on $A$,
\begin{equation}\label{e:remove}
 \begin{aligned}
  &\sup_{\tau\le T_*}\|(U(\tau)-U_c(\tau))\Gamma_N(0)^{1/2}\|_{\rm HS}
  \\
  &\quad\le\int_0^{T_*}\|(V-V_c(a))U_c(a)\Gamma_N(0)^{1/2}\|_{\rm HS}\dd a
  \lesssim_j h^{-11/2+(j\eta-3)/2}\lesssim_A h^A.
 \end{aligned}
\end{equation}
In the penultimate inequality, we used
\begin{equation}
 \|(V-V_c(a))U_c(a)\Gamma_N(0)^{1/2}\|_{\rm HS}^2
 \le C hN^4\,\mathbb P_{c,a}\big(\max_iD_i>K(a)\big).
\end{equation}

\subsection{Proof of Proposition~\ref{prop:compare}}
To express the pairings in \eqref{e:compare2} as expectations of
Weyl observables, for $J\in\cS(\R^{12})$ we set
\begin{equation}
 \begin{aligned}
  a_2&=\int J(X,z,u,v)
  e^{\ii[(u+v)\cdot v_1+(u-v)\cdot v_2]}\dd u\dd v,\\
  a_3&=\int (J\Psi)(X,z,u,v,w)
  e^{\ii[(u+v)\cdot v_1+(u-v)\cdot v_2]}\dd u\dd v .
 \end{aligned}
\end{equation}
Here, $X=h(r_1+r_2)/2$, $z=r_1-r_2$, and $w=r_3-(r_1+r_2)/2$.
Both symbols are Schwartz in the indicated variables of
\eqref{localvariables}, since $J\Psi$ is Schwartz also in $w$.
The second symbol is independent of $v_3$. Changing variables
in \eqref{e:W} and \eqref{weyl} gives, in the dilated variables,
\begin{equation}\label{pairtr}
 \begin{aligned}
  \langle K_h(\tau),J\rangle
  &=h^{-3}\Tr(\Gamma_N(0)U(\tau)^*\Op_1(a_2)U(\tau)),\\
  \langle\mathcal E_h(\tau),J\rangle
  &=h^{-6}\Tr(\Gamma_N(0)U(\tau)^*\Op_1(a_3)U(\tau)),
 \end{aligned}
\end{equation}
where we have used that $\dd x_1\dd x_2=h^3\dd X\dd z$ and
$\dd x_1\dd x_2\dd x_3=h^6\dd X\dd z\dd w$. The same formulas
hold for the free evolution.

The factors $h^{-3}$ and $h^{-6}$ in these two identities explain
the choice of weights in the preceding subsection.
\begin{lemma}\label{local:lemma}
Let $k\in\{2,3\}$ and let $O$ be a
Weyl observable with Planck constant one in the microscopic
variables, whose symbol is Schwartz in
\begin{equation}\label{localvariables}
 h(r_1+r_2)/2,\qquad (r_j-r_1)_{j=2}^k,\qquad
 (v_1,v_2),
\end{equation}
and independent of all other momenta and all remaining labels.
We allow the symbols to vary in bounded subsets of this Schwartz space.
For $W$ as in \eqref{weights} put
$\mathcal W_k(\tau)=\|W_\tau^{-1}\Gamma_N(0)^{1/2}\|_{\rm HS}^2$.
Then for any $A>0$, uniformly for $0\le\tau\le T_*$,
\begin{equation}\label{e:compare}
 \left|\Tr\big(\Gamma_N(0)
 [U(\tau)^*O U(\tau)-U_0(\tau)^*O U_0(\tau)]\big)\right|
 \lesssim E_h\mathcal W_k(\tau)+C_A h^A .
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{e:remove}, the error incurred in replacing $U$ by $U_c$ is
bounded by
\begin{equation}\label{replacefull}
 2\|O\|_{\rm op}\|(U(\tau)-U_c(\tau))\Gamma_N(0)^{1/2}\|_{\rm HS}
 \|\Gamma_N(0)^{1/2}\|_{\rm HS}\lesssim_A h^A,
\end{equation}
where we have used \eqref{unitary} in the coordinates
\eqref{localvariables} and the fact that $\Tr(\Gamma_N(0))=1$.
Writing $O_\lambda=U_0(\lambda)^*O U_0(\lambda)$ and differentiating
$U_c(a)^*O_{\tau-a}U_c(a)$ with respect to $a$, we obtain the
identity
\begin{equation}\label{intobs}
 U_c(\tau)^*O U_c(\tau)-O_\tau
 =\ii\int_0^\tau U_c(a)^*[V_c(a),O_{\tau-a}]U_c(a)\dd a .
\end{equation}
We next establish the weighted commutator estimate
\begin{equation}\label{e:keybound}
 \|W_\lambda^*[V_c(a),O_\lambda]W_\lambda\|_{\rm op}
 \lesssim \epsilon_h(a).
\end{equation}
As in the proof of Lemma~\ref{weightedflow}, we work first on
Schwartz functions. To compute the symbol of $W^*OW=W_pW_xOW_xW_p$,
observe that for any scalar coordinate $r_j$ and corresponding
momentum $P_j$, differentiation and integration by parts in
\eqref{weyl} give
\begin{equation}
\begin{aligned}
 r_j\Op_1(b)&=\Op_1(r_jb+\tfrac{\ii}2\pa_{v_j}b),&
 \Op_1(b)r_j&=\Op_1(r_jb-\tfrac{\ii}2\pa_{v_j}b),\\
 P_j\Op_1(b)&=\Op_1(v_jb-\tfrac{\ii}2\pa_{r_j}b),&
 \Op_1(b)P_j&=\Op_1(v_jb+\tfrac{\ii}2\pa_{r_j}b).
\end{aligned}
\end{equation}
Since $W_x$ depends only on the differences $r_j-r_1$ and $W_p$
involves only the first two momenta, the symbol $c$ of $W^*OW$ is
still independent of $v_3$ when $k=3$. Moreover, the coefficients of
the linear forms in \eqref{localvariables} are uniformly bounded, so
that $c$ ranges over a bounded subset of the Schwartz space in those
variables.

Denoting by $d$ the number of scalar variables in
\eqref{localvariables} and by $T_1(\alpha,b)$ the Weyl unitary in
\eqref{unitary} at $h=1$, we use Fourier inversion to write
\begin{equation}
 W^*OW=(2\pi)^{-d}\int\wh c(\xi)T_1(\alpha(\xi),b(\xi))\dd\xi,
 \qquad |\alpha(\xi)|+|b(\xi)|\lesssim_k|\xi|.
\end{equation}
Here, $\xi$ is dual to the variables in \eqref{localvariables} and
$\alpha,b$ are supported on the first $k$ labels. Since
\begin{equation}
 \begin{aligned}
  U_0(\lambda)^*T_1(\alpha,b)U_0(\lambda)
  &=T_1(\alpha,b+\lambda\alpha),\\
  {[V_c,T_1(\alpha,b)]}\psi(\mathbf r)
  &=\big(V_c(\mathbf r)-V_c(\mathbf r+b)\big)
  e^{\ii\alpha\cdot(\mathbf r+b/2)}\psi(\mathbf r+b),
 \end{aligned}
\end{equation}
we find by \eqref{e:force} that
\begin{equation}
\begin{aligned}
 \|[V_c(a),W_\lambda^*O_\lambda W_\lambda]\|_{\rm op}
 &\lesssim_k\epsilon_h(a)\int
       |b(\xi)+\lambda\alpha(\xi)|\,|\wh c(\xi)|\dd\xi\\
 &\lesssim_{k,T_*}\epsilon_h(a)\int|\xi|\,|\wh c(\xi)|\dd\xi
 \lesssim\epsilon_h(a).
\end{aligned}
\end{equation}
Setting $B=W_\lambda^{-1}[V_c(a),W_\lambda]$, we can now write
\begin{equation}
 \begin{aligned}
  W_\lambda^*[V_c(a),O_\lambda]W_\lambda
  &=[V_c(a),W_\lambda^*O_\lambda W_\lambda]\\
  &\quad+B^* W_\lambda^*O_\lambda W_\lambda
  -W_\lambda^*O_\lambda W_\lambda B.
 \end{aligned}
\end{equation}
Since $\|W_\lambda^*O_\lambda W_\lambda\|_{\rm op}=\|W^*OW\|_{\rm op}$
is uniformly bounded, \eqref{e:keybound} follows from \eqref{e:commweight}.
Taking the trace of \eqref{intobs} against $\Gamma_N(0)$ and
inserting $W_{\tau-a}W_{\tau-a}^{-1}$ on the right of the commutator
and its adjoint on the left, we find that
\begin{equation}
 \begin{aligned}
 &\left|\Tr\big(\Gamma_N(0)(U_c(\tau)^*O U_c(\tau)-O_\tau)\big)\right|\\
 &\quad\le\int_0^\tau\|W_{\tau-a}^*[V_c(a),O_{\tau-a}]W_{\tau-a}\|_{\rm op}
 \|W_{\tau-a}^{-1}U_c(a)\Gamma_N(0)^{1/2}\|_{\rm HS}^2\dd a\\
 &\quad\lesssim e^{2CE_h}\int_0^\tau\epsilon_h(a)\dd a
 \|W_\tau^{-1}\Gamma_N(0)^{1/2}\|_{\rm HS}^2
 \lesssim E_h\mathcal W_k(\tau),
 \end{aligned}
\end{equation}
where in the ultimate line we have used \eqref{e:keybound},
\eqref{e:prop}, and \eqref{e:epsint}. Together with
\eqref{replacefull}, this gives \eqref{e:compare}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:compare}]
By \eqref{pairtr} and Lemma~\ref{local:lemma}, the proof of
\eqref{e:compare2} reduces to showing that
\begin{equation}\label{needweights}
 \sup_{0\le a\le T_*}\mathcal W_2(a)\lesssim h^3,\qquad
 \int_0^{T_*}\mathcal W_3(a)\dd a\lesssim h^6.
\end{equation}
We first establish a spatial averaging estimate which will also
allow us to exploit the cancellation in $\mathcal E_h^0$.

Recall that $G=g_h$, $F=\br{\nabla_x}^{s_0}G$. For
$1<s'<s_0$ and $\lambda=s_0-s'$, put
\begin{equation}
 b(y)=\int |F(y,v)|\dd v,\qquad
 \rho=(J_{s'}+\br{\cdot}^{-10})*b .
\end{equation}
Here, $J_{s'}$ is the Bessel kernel of Lemma~\ref{free:est}.
By Plancherel's theorem,
$\|\rho\|_{H^{s'}}\lesssim\|b\|_2\lesssim1$, since
$\br{\cdot}^{-10}$ has integrable derivatives of every order.
Restricting the heat kernel integral to $|x|^2\le r\le 2|x|^2$
gives $J_{s'}(x)\gtrsim |x|^{s'-3}$ for $0<|x|\le1$.
Consequently, $J_{s_0}\lesssim J_{s'}+\br{\cdot}^{-10}$.

We first show that for $M$ sufficiently large, uniformly in
$0\le a\le T_*$,
\begin{equation}\label{e:smoothlow}
 \begin{aligned}
  \int |G(y,v)|\dd v&\lesssim\rho(y),\\
  \iint\frac{|G(y+he-ha v,v)-G(y,v)|}{\br e^M\br v^M}\dd e\dd v
  &\lesssim h^\lambda\rho(y).
 \end{aligned}
\end{equation}
The first bound follows immediately from $G=J_{s_0}*_{x}F$.
For the second, changing variables $e\mapsto e+av$ and using
$\br e\lesssim_{T_*}\br{e+av}\br v$, we bound the left-hand
side by
\begin{equation}
 C\int b(y-x)\int\frac{|J_{s_0}(x+he)-J_{s_0}(x)|}{\br e^M}\dd e\dd x .
\end{equation}
To estimate the inner integral, observe that for $B>3$,
\begin{equation}
 \int\br e^{-B}J_{s_0}(x+he)\dd e
 \lesssim h^{-3}\int_{|z|\le h}|z|^{s_0-3}\dd z
       +h^{s_0-3}\int\br e^{-B}\dd e
 \lesssim_B h^{s_0-3}.
\end{equation}
If $0<|x|\le h$, the inner integral is bounded by
$C|x|^{s_0-3}\le Ch^\lambda |x|^{s'-3}$.
For $|x|>h$, we use the derivative bound for $J_{s_0}$ on the set
$2h|e|\le |x|$ and the preceding estimate with $B=M-12>3$ on its
complement to obtain, respectively,
\begin{equation}
 \begin{aligned}
  \int_{2h|e|\le|x|}\frac{|J_{s_0}(x+he)-J_{s_0}(x)|}{\br e^M}\dd e
  &\lesssim h|x|^{s_0-4}\br x^{-10},\\
  \int_{2h|e|>|x|}\frac{|J_{s_0}(x+he)-J_{s_0}(x)|}{\br e^M}\dd e
  &\lesssim (h/|x|)^{12}h^{s_0-3}.
 \end{aligned}
\end{equation}
For $h<|x|\le1$, dividing by $h^\lambda |x|^{s'-3}$ gives
upper bounds proportional to $(h/|x|)^{1-\lambda}$ and
$(h/|x|)^{9+s'}$, respectively. For $|x|>1$, both integrals are
$O(h^\lambda |x|^{-10})$. Convolving the resulting bound
$Ch^\lambda(J_{s'}+\br{\cdot}^{-10})$ with $b$ gives the second
inequality in \eqref{e:smoothlow}.

Let us now prove \eqref{needweights}. Recalling the order of the
factors in $W$, we have
\begin{equation}
 \begin{aligned}
 \mathcal W_k(a)
 &=\Tr\big(U_0(a)\Gamma_N(0)U_0(a)^*(W^{-1})^*W^{-1}\big)\\
 &=\Tr\big(U_0(a)\Gamma_N(0)U_0(a)^* W_x^{-1}W_p^{-2}W_x^{-1}\big).
 \end{aligned}
\end{equation}
Let $c$ denote the Weyl symbol of $O=W_x^{-1}W_p^{-2}W_x^{-1}$ at
Planck constant one and let $M$ be a sufficiently large even
integer. We shall show that
\begin{equation}\label{vmajorant}
 |c(\mathbf r,v_1,v_2)|\lesssim W_x^{-2}(\mathbf r)\br{v_1}^{-M}\br{v_2}^{-M}
\end{equation}
for $2D>M+4$. Writing $\mathbf d=(d_1,d_2,0,\ldots,0)$, we see from
the convolution kernel of $W_p^{-2}$ that
\begin{equation}\label{wsymbol}
 \begin{aligned}
 c(\mathbf r,v_1,v_2)
 &=\int e^{-\ii(d_1\cdot v_1+d_2\cdot v_2)}
 \mathcal K(\mathbf r,d_1,d_2)\dd d_1\dd d_2,\\
 \mathcal K(\mathbf r,d_1,d_2)&\coloneqq J_{2D}(d_1)J_{2D}(d_2)
 W_x^{-1}(\mathbf r+\mathbf d/2)W_x^{-1}(\mathbf r-\mathbf d/2).
 \end{aligned}
\end{equation}
By the heat kernel formula, the derivatives of $J_{2D}$ through
order $M$ are bounded and rapidly decreasing. Moreover, for any
multi-index $\alpha$,
\begin{equation}\label{wdiff}
 \left|\pa_{\mathbf d}^\alpha\big(
 W_x^{-1}(\mathbf r+\mathbf d/2)W_x^{-1}(\mathbf r-\mathbf d/2)\big)\right|
 \lesssim_{\alpha,k,L} W_x^{-2}(\mathbf r)\br{\mathbf d}^{2(k-1)L}
\end{equation}
by the Leibniz rule and $\br x\lesssim\br{x-y}\br y$.
Integrating by parts in \eqref{wsymbol}, we find that
\begin{equation}
\begin{aligned}
 &\br{v_1}^M\br{v_2}^M|c(\mathbf r,v_1,v_2)|
 \\ &\qquad\le\iint\left|(1-\Delta_{d_1})^{M/2}
 (1-\Delta_{d_2})^{M/2}\mathcal K(\mathbf r,d_1,d_2)\right|
 \dd d_1\dd d_2\\
 &\qquad\lesssim W_x^{-2}(\mathbf r)
 \iint \br{d_1}^{-4}\br{d_2}^{-4}\dd d_1\dd d_2
 \lesssim W_x^{-2}(\mathbf r),
\end{aligned}
\end{equation}
where we used the rapid decay of the derivatives of the two Bessel
kernels to absorb $\br{\mathbf d}^{2(k-1)L}$ in \eqref{wdiff}.

By the product structure of the freely evolved state, we can
integrate in the position of the third particle against $n_a$,
since the preceding operator acts diagonally in that variable.
For the first two particles, we take absolute values of the Wigner
functions \emph{after} using \eqref{duality}. More explicitly, set
\begin{equation}
 H_a(x)=\int\br e^{-M}\br v^{-M}|G(x+he-ha v,v)|\dd e\dd v
 \lesssim\rho(x),
\end{equation}
where the inequality follows from \eqref{e:smoothlow} and the
triangle inequality. For $k=3$, it follows from
$\br{r_2-r_3}\lesssim\br{r_2-r_1}\br{r_1-r_3}$ and $L\ge M$ that
\begin{equation}
 W_x^{-2}\lesssim\br{r_1-r_3}^{-M}\br{r_2-r_3}^{-M}.
\end{equation}
Returning to the original spatial variables $y_j=hr_j$ and making
the change of variables $x=y_3$, $y_i=x+he_i$, $i=1,2$, we arrive at
the bound
\begin{equation}\label{wthreespatial}
 \begin{aligned}
 \mathcal W_3(a)
 &\lesssim\int n_a(x)
 \left(\int\br{(y-x)/h}^{-M}\br v^{-M}|G(y-ha v,v)|\dd y\dd v\right)^2\dd x\\
 &=h^6\int n_a(x)H_a(x)^2\dd x
 \lesssim h^6\int n_a(x)\rho(x)^2\dd x.
 \end{aligned}
\end{equation}
For $k=2$, we use the inequality
\begin{equation}
 \br{r_1-r_2}^{-2L}\lesssim\int_{\R^3}
\br{r_1-y}^{-M}\br{r_2-y}^{-M}\dd y,
\end{equation}
which follows by restricting the integral to $B(r_1,1)$. Setting
$x=hy$, we similarly find that
\begin{equation}\label{wtwospatial}
 \mathcal W_2(a)\lesssim h^{-3}\int(h^3H_a(x))^2\dd x
 \lesssim h^3\|\rho\|_2^2.
\end{equation}
To justify the use of \eqref{duality}, write
$\Gamma^0=U_0(a)\Gamma_N(0)U_0(a)^*$ and let
$C_n=\chi(r_1/n)\chi(r_2/n)$, where $\chi$ is real, smooth,
compactly supported, and equal to one near zero. By Cauchy--Schwarz,
\begin{equation}
\begin{aligned}
 &|\Tr(\Gamma^0 C_n O C_n)-\Tr(\Gamma^0 O)|\\
 &\qquad\le (1+\|C_n\|_{\rm op})\|O\|_{\rm op}
 \|(C_n-I)(\Gamma^0)^{1/2}\|_{\rm HS}\|(\Gamma^0)^{1/2}\|_{\rm HS}
 \xrightarrow[n\to\infty]{}0,
\end{aligned}
\end{equation}
since $C_n\to I$ strongly and $\Tr\Gamma^0=1$. For the symbol $c_n$
of $C_n O C_n$, the integrand in \eqref{wsymbol} has the additional
factor $C_n(\mathbf r+\mathbf d/2)C_n(\mathbf r-\mathbf d/2)$.
For fixed $r_3$, $c_n$ is square integrable in the first two pairs
of variables. For $k=3$, it follows from \eqref{duality} and
Plancherel's theorem that
\begin{equation}
\begin{aligned}
 \Tr(\Gamma^0 C_n O C_n)
 &=\int n_a(y_3)c_n(\bfy/h,v_1,v_2)\\
 &\qquad\times\prod_{i=1}^2 G(y_i-ha v_i,v_i)
 \dd\bfy\dd v_1\dd v_2 .
\end{aligned}
\end{equation}
For $k=2$, we omit $n_a(y_3)\dd y_3$. Since the additional factor
converges pointwise to one and has uniformly bounded derivatives,
$c_n\to c$ pointwise and \eqref{vmajorant} holds uniformly in $n$.
The bounds in \eqref{wthreespatial} and \eqref{wtwospatial} allow us
to apply dominated convergence. For $k=3$, we use here that $\int
n_a\rho^2<\infty$ for a.e.\ $a$ by \eqref{e:flight} with $b=\rho$.
This completes the proof of \eqref{needweights}. Applying
\eqref{e:compare}, we conclude that the left-hand side of
\eqref{e:compare2} is
\begin{equation}
 \lesssim E_h\left(h^{-3}\sup_{a\le T_*}\mathcal W_2(a)
 +h^{-6}\int_0^{T_*}\mathcal W_3(a)\dd a\right)+C_A h^{A-6}
 =o(1),
\end{equation}
where we take $A>6$.

It remains to prove \eqref{e:cancel}. In order to use the
cancellation in $w$, we take the position $y=X+hw$ of the third
particle as a variable of integration. Setting $a=\tau$,
$e_1=z/2-w$, and $e_2=-z/2-w$, we can rewrite the pairing as
\begin{equation}\label{free-third}
 \begin{aligned}
 \langle\mathcal E_h^0(a),J\rangle
 &=\int n_a(y)a_3(y-hw,z,w,v_1,v_2)\\
 &\qquad\times\prod_{i=1}^2G(y+he_i-ha v_i,v_i)
 \dd y\dd z\dd w\dd v_1\dd v_2 .
 \end{aligned}
\end{equation}
For fixed $(y,z,v_1,v_2)$, it follows from \eqref{e:Psi} that
\begin{equation}\label{zerow}
 \int a_3(y,z,w,v_1,v_2)\dd w
 =\int J(y,z,u,v)e^{\ii[(u+v)\cdot v_1+(u-v)\cdot v_2]}
 \left(\int\Psi\dd w\right)\dd u\dd v=0.
\end{equation}
To justify using this cancellation under the integral sign, we first
note that by the rapid decay of $a_3$ in $(z,w)$,
\eqref{e:smoothlow}, and \eqref{e:flight},
\begin{equation}
 \begin{aligned}
 &\int_0^{T_*}\!\int n_a(y)
 |a_3(y,z,w,v_1,v_2)G(y,v_1)G(y,v_2)|\dd y\dd z\dd w\dd v_1\dd v_2\dd a\\
 &\quad\lesssim_J\int_0^{T_*}\!\int n_a(y)
 \left(\int|G(y,v)|\dd v\right)^2\dd y\dd a
 \lesssim_J\int_0^{T_*}\!\int n_a(y)\rho(y)^2\dd y\dd a
 \lesssim_J\|\rho\|_{H^{s'}}^2 .
 \end{aligned}
\end{equation}
In particular, for a.e.\ $a$, the function
\begin{equation}
 (y,z,w,v_1,v_2)\longmapsto n_a(y)a_3(y,z,w,v_1,v_2)G(y,v_1)G(y,v_2)
\end{equation}
is integrable. Integrating first in $w$, we see from \eqref{zerow}
that its integral vanishes. We can therefore subtract this function
from the integrand in \eqref{free-third}.

For brevity, let $G_i=G(y+he_i-ha v_i,v_i)$. We use the identity
\begin{equation}
 G_1G_2-G(y,v_1)G(y,v_2)
 =\big(G_1-G(y,v_1)\big)G_2+G(y,v_1)\big(G_2-G(y,v_2)\big).
\end{equation}
By the mean-value theorem, replacing $y-hw$ by $y$ in the first
argument of $a_3$ introduces an error bounded by
$C_Jh\prod_{i=1}^2\br{e_i}^{-M}\br{v_i}^{-M}$.
Since $\dd z\dd w=\dd e_1\dd e_2$, applying \eqref{e:smoothlow}
in each pair $(e_i,v_i)$ gives
\begin{equation}
 \begin{aligned}
  |\langle\mathcal E_h^0(a),J\rangle|
  &\lesssim_J\int n_a(y)\big(hH_a(y)^2+
  h^\lambda\rho(y)H_a(y)+h^\lambda\rho(y)^2\big)\dd y\\
  &\lesssim_J h^\lambda\int n_a(y)\rho(y)^2\dd y.
 \end{aligned}
\end{equation}
The constants are uniform for $J$ in a bounded subset of $\cS$.
Integrating in $a$ proves \eqref{e:cancel}.
\end{proof}

\begin{remark}\label{p:finite}
The conclusion of Theorem~\ref{t:heavy} still holds if, for some
sufficiently large fixed $k_0$, the initial marginal $\gamma_{k_0}(0)$
is exactly $\rho_h^{\otimes k_0}$ for all large $N$. Indeed, in
\eqref{e:remove} we only need an error of $o(h^6)$. It suffices
to choose $j$ such that
\begin{equation}
 -\frac{11}2+\frac{j\eta-3}2=\frac{j\eta}2-7>6,
 \qquad\text{i.e.,}\qquad j\eta>26 .
\end{equation}
The estimate of $\mathbb E_{c,a}D_i^j$ then uses \eqref{e:cost}
for at most $k_0=j+1$ labels. In all other expectations with respect
to the freely evolved state, the observables depend on at most three particles.
\end{remark}

\section{Correlated states and the velocities of the particles}\label{s:cycles}

For correlated initial data, the difficulty in identifying the
weak limit of $K_h$ is to determine the contribution of the cycle
term in \eqref{e:charts-two} for $|x_1-x_2|=O(h)$. To this end,
we shall use both the positivity of the density matrix and the
nonnegativity of its Wigner function. We then
return to \eqref{e:micro} to see how large velocities enter the
proof of Theorem~\ref{t:oneinstant}.

\subsection{Weak limits in permutation coordinates}
The following proposition concerns the state at a single time.
In particular, we may apply it along any sequence of times for
which the bounds are uniform. Let $\Pi$ be the
matrix mapping $\bfx$ to $(x_{\pi(j)})_j$ and write
$U_\pi\psi(\bfx)=\psi(\Pi^\top\bfx)$. For a kernel $K$, let $W[K]$
denote its Wigner transform as in \eqref{e:W}. We set
\begin{equation}
 f_{k,\pi}=W[U_\pi\gamma_k].
\end{equation}
Note that $f_{k,\pi}$ need not be real and should not be confused
with the coefficient $G_{k,\pi}$ in \eqref{decomp}.
\begin{proposition}\label{t:cycles}
Suppose the full Wigner function is nonnegative and \eqref{e:cycle}
holds at every fixed level. Then for every fixed $k$ and every
$\pi\ne\id$,
\begin{equation}\label{e:vanish}
 f_{k,\pi}\rightharpoonup0 \quad\text{in }L^2,\qquad
 G_{k,\pi}\rightharpoonup0\quad\text{in }\cH_k^s .
\end{equation}
For the identity, $R_k-G_{k,\id}\rightharpoonup0$ in $L^2$.
If instead each family of coefficients is relatively compact in
$L^2$ at every fixed level, the conclusions hold with weak $L^2$
convergence throughout.
\end{proposition}

We refer to \cite[Theorem~1]{BRG} and \cite[Sections~4 and~6]{Paul}
for the effect on the Wigner transform of exchanging two arguments
of a density matrix. Compare also \cite[Lemma~4.3, (4.5)]{CH}, where
a projection of a cycle term in the original variables is estimated.
Here, we need the weak limit of each term in its \emph{own}
variables. In applying the Cauchy--Schwarz inequality to an average
of transpositions with a common label, we encounter products of two
such transpositions. If the two are distinct, their product is a
three-cycle. We therefore consider three-cycles first.

Let $\pi$ be a three-cycle and set $P=\Pi$. To study the weak limit
of $f_{k,\pi}$, we make the change of variables
\begin{equation}\label{cycchange}
 \bfx+h\bfu/2=\bfX+h r/2,\qquad
 \bfx-h\bfu/2=P(\bfX-h r/2).
\end{equation}
By simultaneous permutation symmetry, we have
\begin{equation}\label{permkernel}
 \begin{aligned}
  R_k(\bfx,\bfu)
  &=\gamma_k(\bfX+hr/2,P(\bfX-hr/2))\\
  &=\gamma_k(P^\top(\bfX+hr/2),\bfX-hr/2)
  =(U_\pi\gamma_k)(\bfX+hr/2,\bfX-hr/2).
 \end{aligned}
\end{equation}
Setting $A=(I+P)/2$ and $B=(I-P)/2$, we obtain, for any matrix $C$,
\begin{equation}
 \begin{aligned}
  \bfx&=A\bfX+hBr/2,\qquad \bfu=2B\bfX/h+Ar,\\
  \bfu-2C\bfx/h&=2(B-CA)\bfX/h+(A-CB)r .
 \end{aligned}
\end{equation}
Since $P^3=I$ and $P^\top=P^2$, $A$ is invertible and the
coefficient of $\bfX/h$ vanishes precisely for
\begin{equation}
 C=C_P\coloneqq BA^{-1}=P^\top-P,\qquad
 A-C_PB=(A^2-B^2)A^{-1}=PA^{-1}=A^{-\top}.
\end{equation}
We are thus led to test $f_k$ against $e^{-2\ii\bfx\cdot
C_P\bfv/h}b(\bfx,\bfv)$. More generally,
for a real skew-symmetric matrix $C$ on $\R^{3k}$ and $b\in\cS$,
we consider
\begin{equation}\label{cyctest}
 \begin{aligned}
  I_k(C,b)&\coloneqq\int e^{-2\ii\bfx\cdot C\bfv/h} b(\bfx,\bfv)
  f_k(\bfx,\bfv)\dd\bfx\dd\bfv\\
  &=\frac1{(2\pi)^{3k}}\int R_k(\bfx,\bfu)
  \wh b(\bfx,\bfu-2C\bfx/h)\dd\bfx\dd\bfu,
 \end{aligned}
\end{equation}
where the last equality follows by Fourier inversion in velocity.
We first determine which $C$ can give a nonzero limit.

\begin{lemma}\label{l:nonres}
Under \eqref{e:cycle}, $I_k(C,b)=o(1)$ unless
\begin{equation}\label{e:cayley}
 (I-C)\Pi^\top=I+C
\end{equation}
for some permutation $\pi$. The estimate is uniform over families
satisfying a common bound in \eqref{e:cycle}.
\end{lemma}
\begin{proof}
In the coordinates \eqref{e:chart} of the $\pi$-th summand,
the arguments of $\wh b$ in \eqref{cyctest} are
\begin{equation}
 \begin{aligned}
  \bfx&=(I+\Pi^\top)\bfp/2+h(\Pi^\top-I)\bfq/4,\\
  \bfu-2C\bfx/h&=M\bfp/h+L\bfq,\qquad
  M=(I-C)\Pi^\top-(I+C),
 \end{aligned}
\end{equation}
where $L=((I-C)\Pi^\top+I+C)/2$. The map from $(\bfp,\bfq)$ to
this pair of arguments has absolute Jacobian one. In particular,
the $L^2_{\bfp,\bfq}$ norm of $\wh b$ evaluated at these arguments equals
$\|\wh b\|_2$, and its $L^2$ norm on $\{|M\bfp/h+L\bfq|>R\}$
equals $\|\mathbf1_{|\bfu|>R}\wh b\|_2$.

Suppose $M\ne0$. Writing $\bfp=(p',p'')$, where $p'$ is a
scalar coordinate corresponding to a nonzero column of $M$, we
see that, for fixed $p'',\bfq$, the set
$\{|M\bfp/h+L\bfq|\le R\}$ is contained in an interval in $p'$
of length $\lesssim_M hR$. By one-dimensional Sobolev
embedding,
\begin{equation}\label{slab}
 \begin{aligned}
 \int_{|M\bfp/h+L\bfq|\le R}|G_{k,\pi}(\bfp,\bfq)|^2\dd\bfp\dd\bfq
 &\lesssim_M hR\int\sup_{p'}|G_{k,\pi}(p',p'',\bfq)|^2\dd p''\dd\bfq\\
 &\lesssim hR\|\br{\pa_{p'}}^sG_{k,\pi}\|_2^2
 \le hR\|G_{k,\pi}\|_{\cH_k^s}^2.
 \end{aligned}
\end{equation}
If \eqref{e:cayley} fails for every $\pi$, we can apply the
Cauchy--Schwarz inequality separately on this set and its complement
and sum over $\pi$ to obtain
\begin{equation}
 |I_k(C,b)|\lesssim_{k,C}
 \big((hR)^{1/2}\|b\|_2+\|\mathbf1_{|\bfu|>R}\wh b\|_2\big)
 \max_{\pi\in S_k}\|G_{k,\pi}\|_{\cH_k^s}.
\end{equation}
Letting $h\to0$ and then $R\to\infty$ completes the proof.
\end{proof}

Applying the same argument with $C=0$ to $U_\tau\gamma_k$ in
place of $\gamma_k$, we obtain, for every $\tau\in S_k$,
\begin{equation}\label{e:select}
 \int e^{\ii\bfq\cdot\bfv} f_{k,\tau}(\bfp,\bfv)\dd\bfv
 -G_{k,\tau}(\bfp,\bfq)\rightharpoonup0
 \quad\text{in }L^2_{\bfp,\bfq}.
\end{equation}
Indeed, in computing the Wigner transform of $U_\tau\gamma_k$, we
set $\bfy=\Pi_\tau^\top(\bfp+h\bfq/2)$ and $\bfy'=\bfp-h\bfq/2$.
The first list of arguments in the $\pi$ summand of
\eqref{decomp} is then
\begin{equation}
 \Pi_\pi\bfy=\Pi_\pi\Pi_\tau^\top(\bfp+h\bfq/2),
 \qquad \Pi_\pi\Pi_\tau^\top=I\quad\Longleftrightarrow\quad\pi=\tau .
\end{equation}
Thus, the $\tau$ summand is $G_{k,\tau}(\bfp,\bfq)$ and the
preceding proof with $C=0$ applies to each of the other summands.
Uniform $L^2$ boundedness follows from the unit Jacobians and
\eqref{e:cycle}.

Returning to the three-cycle $\Pi=P$, we set
$\cL(\bfx,\bfv)=(A\bfx,A\bfv)$. We next relate $I_k(C_P,b)$ to
$f_{k,\pi}$ through the asymptotic formula
\begin{equation}\label{e:cycle-test}
 I_k(C_P,b)=|\det A|\int (b\circ\cL) f_{k,\pi}+o(1).
\end{equation}
Since \eqref{cycchange} has absolute Jacobian one, we can use this
change of variables together with \eqref{permkernel} to rewrite
\eqref{cyctest} as
\begin{equation}\label{cyclepairing}
 \begin{aligned}
  I_k(C_P,b)
  &=\frac1{(2\pi)^{3k}}\int (U_\pi\gamma_k)(\bfX+hr/2,\bfX-hr/2)
  \wh b(A\bfX+hBr/2,A^{-\top}r)\dd\bfX\dd r\\
  &=|\det A|\int b_h f_{k,\pi},
 \end{aligned}
\end{equation}
where, by the change of variables $\bfv=AV$ in the velocity integral,
\begin{equation}
 \wh b_h(\bfX,r)=|\det A|^{-1}\wh b(A\bfX+hBr/2,A^{-\top}r)
 =\wh{(b\circ\cL)}(\bfX+h A^{-1}Br/2,r).
\end{equation}
Since $b_h\to b\circ\cL$ in $\cS$ and $f_{k,\pi}$ is bounded in
$L^2$, \eqref{e:cycle-test} follows.

\begin{proof}[Proof of Proposition~\ref{t:cycles}]
We use the nonnegativity of the Wigner function for three-cycles and
the positivity of $\Gamma_N$ to reduce the general case to that of
three-cycles. Let us first explain why both arguments apply under
the compactness hypothesis. The only use of the Sobolev bound in
Lemma~\ref{l:nonres} and \eqref{e:select} was in \eqref{slab}. Given
a relatively compact family $\mathcal K$ in $L^2$, let
$\{G_j\}_{j=1}^m$ be a finite $\varepsilon$-net consisting of
Schwartz functions. For $M\ne0$, it follows from \eqref{slab} that
\begin{equation}
 \sup_{G\in\mathcal K}
 \|\mathbf1_{\{|M\bfp/h+L\bfq|\le R\}}G\|_2
 \le\varepsilon+C_M(hR)^{1/2}\max_{1\le j\le m}\|G_j\|_{\cH_k^s}.
\end{equation}
For fixed $R$, the left-hand side tends to zero upon letting $h\to0$
and then $\varepsilon\to0$.

\smallskip
\noindent\emph{Three-cycles.}
Let $z_j=(x_j,v_j)$. For $3\le j\le N$, we set
$Z_j=b(z_1,z_2,z_j)\exp(-2\ii\bfx\cdot C_{12j}\bfv/h)$,
where $C_{12j}=C_P$ for the oriented cycle $(12j)$.
Denoting expectation with respect to the full Wigner probability
measure by $\mathbb E$, we find by symmetry and Cauchy--Schwarz that
\begin{equation}\label{e:classical-cs}
 |\mathbb E Z_3|^2\leq
 \mathbb E\left|\frac1{N-2}\sum_{j=3}^N Z_j\right|^2
 \leq\frac{\norm b_\infty^2}{N-2}
       +|\mathbb E Z_3\overline{Z_4}|.
\end{equation}
The diagonal terms in the square contribute at most
$\|b\|_\infty^2/(N-2)$, while all the off-diagonal terms are equal
by symmetry. To estimate the latter, we write
\begin{equation}
 \mathbb E Z_3\overline{Z_4}
 = I_4\big(C_{123}-C_{124},
 b(z_1,z_2,z_3)\overline{b(z_1,z_2,z_4)}\big).
\end{equation}
The amplitude is Schwartz in all four variables and, with each
entry denoting a scalar multiple of the $3\times3$ identity,
\begin{equation}
 C_{123}-C_{124}=
 \begin{pmatrix}
 0&0&1&-1\\0&0&-1&1\\-1&1&0&0\\1&-1&0&0
 \end{pmatrix}.
\end{equation}
If \eqref{e:cayley} held for $C=C_{123}-C_{124}$, then the
columns of $I+C$ would be a permutation of the columns of $I-C$.
But the first column of $I+C$ is $(1,0,-1,1)^\top$, whereas
\begin{equation}
 I-C=\begin{pmatrix}
 1&0&-1&1\\0&1&1&-1\\1&-1&1&0\\-1&1&0&1
 \end{pmatrix}
\end{equation}
has no such column. By Lemma~\ref{l:nonres}, the last term in
\eqref{e:classical-cs} tends to zero. Since $\cL$ is invertible, we
deduce from \eqref{e:cycle-test} that $f_{3,\pi}\rightharpoonup0$
for $\pi=(123)$. Reversing the orientation gives the same conclusion
for the inverse cycle.
Since the changes of variables have absolute Jacobian one, the
$L^2$ bounds are uniform in $h$, and we may pass from Schwartz
test functions to arbitrary $L^2$ functions by density.

For a three-cycle in $S_k$ with $k>3$, we repeat
\eqref{e:classical-cs}, fixing the $k-3$ other labels, allowing
$b$ to depend on these labels as well, and averaging over the
$N-k+1$ available choices of $j$. The product amplitude is Schwartz
on the union of the two sets of labels. Since the matrix in the phase
is now $C\oplus0$, the same argument applies to the first column
of $(I+C)\oplus I$.

\smallskip
\noindent\emph{General permutations.}
To reduce the case of an arbitrary nonidentity permutation $\pi$
to that of a three-cycle, we shall average over one of the labels
moved by $\pi$ and apply the Cauchy--Schwarz inequality.

More precisely, let $A$ denote the set of the remaining $k-1$
labels and $\pi_j$ the permutation obtained by replacing the
distinguished label by $j\notin A$. We write
$\omega(B)=\Tr(\Gamma_N B)$ and $D_j=U_{\pi_j}B_j$, where $B_j$
is obtained by the same substitution in a fixed tensor product
of $k$ one-particle Weyl operators with Schwartz symbols.
The point is that, for $j\ne l$, the permutation occurring in
the product
\begin{equation}
 D_j^*D_l=B_j^* U_{\pi_j}^{*}U_{\pi_l} B_l
\end{equation}
is a three-cycle. Indeed, if $g_j$ denotes the permutation of the
tensor factors induced by $U_{\pi_j}$, then $g_l=(j\,l)g_j(j\,l)$,
so that
\begin{equation}
 g_j^{-1}g_l=g_j^{-1}(j\,l)g_j(j\,l)
 =(g_j^{-1}(j)\,l)(j\,l),\qquad g_j^{-1}(j)\in A .
\end{equation}
For $j\ne l$, setting $U_\rho=U_{\pi_j}^*U_{\pi_l}$, we can rewrite
this product as
\begin{equation}
 D_j^*D_l=B_j^*(U_\rho B_lU_\rho^*)U_\rho .
\end{equation}
Of the $k+1$ labels in $A\cup\{j,l\}$, the only one omitted by
$B_j^*$ is $l$, while the only one omitted by $U_\rho B_lU_\rho^*$
is $g_j^{-1}g_l(j)\in A$. In particular, the product $c$ of their
two symbols is Schwartz in all $k+1$ pairs of variables.

To estimate the error in replacing the product of the two Weyl
operators by $\Op_h(c)$, we use the identity
\begin{equation}
 T_h(\alpha,\beta)T_h(\alpha',\beta')
 =e^{\ii h(\alpha'\cdot\beta-\alpha\cdot\beta')/2}
T_h(\alpha+\alpha',\beta+\beta'),
\end{equation}
where $T_h(\alpha,\beta)$ is the operator in \eqref{unitary}.
Let $\xi=(\alpha,\beta)$ and $\xi'=(\alpha',\beta')$. For
$a,b\in\cS(\R^6)$, we obtain by Fourier inversion in both position
and velocity
\begin{equation}
\begin{aligned}
 &\|\Op_h(a)\Op_h(b)-\Op_h(ab)\|_{\rm op}\\
 &\quad\le (2\pi)^{-12}\iint|\wh a(\xi)\wh b(\xi')|
 \big|e^{\ii h(\alpha'\cdot\beta-\alpha\cdot\beta')/2}-1\big|\dd\xi\dd\xi'\\
 &\quad\lesssim h\,\||\xi|\wh a\|_1\||\xi|\wh b\|_1 .
\end{aligned}
\end{equation}
Applying the preceding estimate successively in the tensor factors
on which both operators act gives, after relabeling,
\begin{equation}
\begin{aligned}
 \|D_j^*D_l-\Op_h(c)U_\rho\|_{\rm op}&\lesssim h,\\
 \omega(D_j^*D_l)
 &=\Tr\big(\gamma_{k+1}\Op_h(c)U_\rho\big)+O(h)\\
 &=\int c f_{k+1,\rho}+O(h)=o(1).
\end{aligned}
\end{equation}
The second line follows from the first by the definition of
$\gamma_{k+1}$ and the fact that $\Tr\Gamma_N=1$. In the last line,
we have used cyclicity of the trace, \eqref{duality}, and the
three-cycle case proved above. The bound
is uniform in $j\ne l$ by symmetry.
Writing $n=N-k+1$ and applying the Cauchy--Schwarz inequality
for the state $\omega$, we obtain
\begin{equation}
 |\omega(D_j)|^2
 =\left|\omega\left(n^{-1}\sum_{l\notin A}D_l\right)\right|^2
 \le n^{-2}\sum_{l,m\notin A}\omega(D_l^*D_m)
 \le C/n+o(1).
\end{equation}
Since conjugation by $U_{\pi_j}$ merely permutes the factors of
$B_j$, we have proved that $\int f_{k,\pi}b\to0$ for every tensor
product $b$ of $k$ Schwartz functions. The asserted weak convergence
in $L^2$ follows by density and \eqref{e:select}. Under the Sobolev hypothesis, we
deduce weak convergence in $\cH_k^s$ by boundedness and uniqueness
of the weak limit.
\end{proof}

If $\gamma_3$ is invariant under a three-cycle acting on the
\emph{first} set of arguments alone, we can dispense with both
cycle regularity and the use of higher marginals.

\begin{proposition}\label{p:exchange}
Suppose that $U_{(123)}\gamma_3=\gamma_3$, $f_3\ge0$, and
$f_3\rightharpoonup F$ weakly in $L^2$. Then $F=0$.
\end{proposition}
\begin{proof}
With the notation of \eqref{e:cycle-test}, take $k=3$ and
$\pi=(123)$. Since $f_{3,\pi}=f_3$ is bounded in $L^2$,
\eqref{e:cycle-test} applies. Hence, for every $0\le b\in\cS$,
\begin{equation}\label{positivethree}
 \int b f_3\ge |I_3(C_P,b)|
 =|\det A|\int (b\circ\cL) f_3+o(1).
\end{equation}
Letting $N\to\infty$ in \eqref{positivethree} and changing variables
in the right-hand side, we see from $|\det\cL|=|\det A|^2$ that
\begin{equation}
 F\ge |\det A|^{-1}F\circ\cL^{-1}\ge0\quad\text{a.e.}
\end{equation}
Let $D_r$ be the $r$-neighborhood of the diagonal
$D=\{z_1=z_2=z_3\}$ in $\R^{18}$, where $z_j=(x_j,v_j)$. Since $4A^\top A=2I+P+P^\top$
and $P+P^\top=-I$ on $\{x_1+x_2+x_3=0\}$, $\cL$ divides the
distance to $D$ by two. Consequently,
\begin{equation}
 \int_{D_r}F^2\ge |\det A|^{-2}\int_{D_r}(F\circ\cL^{-1})^2
 =\int_{D_{2r}}F^2 .
\end{equation}
Since $D_r\subset D_{2r}$, equality holds. Iterating and applying
the dominated convergence theorem, we obtain, for every $r>0$,
\begin{equation}
 \int_{D_r}F^2=\lim_{j\to\infty}\int_{D_{2^{-j}r}}F^2
 =\int_D F^2=0,
\end{equation}
which proves the proposition.
\end{proof}

For a state supported on the symmetric or antisymmetric subspace,
$U_{(123)}\Gamma_N=\Gamma_N$ since a three-cycle is even. Taking
the partial trace gives $U_{(123)}\gamma_3=\gamma_3$. This applies
also to any rank-one projector commuting with permutations, since
all transpositions are conjugate and hence act by the same sign on
its range.

Consider, in particular, the wave functions in \cite[(7.1)]{CH},
which Chen and Holmer introduce in Section~7 as motivation for
their Theorem~1.1. Permuting the particles merely reindexes the sum.
Thus, for these states and any mixture of the corresponding normalized
projectors, assumptions (i) and (ii) of that theorem at $k=3$ and
$t=0$ already imply $f_0^{\otimes3}=0$, whence $f_0=0$.

\begin{corollary}[Generalized quasi-free initial data]\label{t:quasi}
Suppose that the full Wigner function is nonnegative at time zero
and that \eqref{chaos} holds with $f_0\ne0$. Suppose also that
at each fixed level the same $L^2$ functions $G_{k,\pi}$ give the
decomposition \eqref{decomp} at time zero for all sufficiently
large $N$, as in \cite[Definition~3.11, (3.42)]{CH}. Then at
each fixed level $f_k(0)=f_0^{\otimes k}$ exactly for all
sufficiently large $N$. If \eqref{initial} holds for the initial
one-particle functions, then \eqref{e:blow} holds for every
$s>1$ and every $0<a<b<\infty$.
\end{corollary}
\begin{proof}
Since the coefficients are independent of $N$ for all sufficiently
large $N$, it follows from \eqref{e:vanish}, \eqref{e:select}, and
\eqref{chaos} that
\begin{equation}
 G_{k,\pi}=0\quad(\pi\ne\id),\qquad
 R_k(0,\bfx,\bfu)=G_{k,\id}(\bfx,\bfu)
 =\prod_{j=1}^k\check f_0(x_j,u_j).
\end{equation}
Taking the Fourier transform in $\bfu$ gives $f_k(0)=f_0^{\otimes k}$.
In particular, $f_0$ is the Wigner function of $\gamma_1(0)$ for
each sufficiently small $h$ in the sequence.
Applying Remark~\ref{p:finite} at level $k_0$, with
$\rho_h=\gamma_1(0)$, we obtain \eqref{e:blow}.
\end{proof}
In passing from weak convergence of the coefficients to an identity
at finite $N$, we have used that the coefficients are independent of
$N$. A uniform bound on their norms alone would not suffice.

\subsection{A necessary contribution of the third particle}
For the remainder of the proof of Theorem~\ref{t:oneinstant},
suppose $f_0\ne0$ and decrease $s$ if necessary so that
$s=1+\delta$ with $0<\delta<1/2$. In order to take weak limits in
\eqref{e:split} on a time interval, we first explain how to choose
the coefficients in \eqref{decomp} measurably in time.

For fixed $h,k$, let $S$ denote the summation operator in
\eqref{decomp}, bounded from the direct sum of the $\cH_k^s$ into
$L^2$. The nonempty closed affine space $S^{-1}(R_k(t))$ has a
unique element $G(t)$ of minimum norm. Since $G(t)\perp\ker S$,
the spectral theorem gives
\begin{equation}
 (S^*S+\epsilon I)^{-1}S^*R_k(t)
 =(S^*S+\epsilon I)^{-1}S^*S G(t)
 \longrightarrow\mathbf1_{(0,\infty)}(S^*S)G(t)=G(t)
\end{equation}
as $\epsilon\downarrow0$. Thus, $G$ is measurable, since $R_k$
is continuous in $L^2$ by continuity of the evolution in trace norm.
This choice preserves \eqref{e:cycle} up to a factor $\sqrt{k!}$.
We need not preserve \eqref{e:core}, since we only use this bound
at a fixed time, when we may return to the original decomposition.

For $M>0$, we set
\begin{equation}
 B_{M,h}(\bfx,\bfv)=
 \br{x_1}^{-M}\br{(x_1-x_2)/h}^{-M}\br{(x_1-x_3)/h}^{-M}
 \br{v_1}^{-M}\br{v_2}^{-M}.
\end{equation}
Only the third velocity is unrestricted in this weight.

\begin{lemma}\label{l:short}
Let $0<\beta<2\delta$ and $M>0$. For any $t_h\in[0,T]$ and
$\sigma_h\in\{-1,1\}$ such that $t=t_h+\sigma_h h\tau$ lies in
$[0,T]$ for $0\le\tau\le1$, we have
\begin{equation}\label{e:tail}
 \liminf_{h\to0} h^{-6}\int_0^1\int_{|v_3|>h^{-\beta}}
 B_{M,h}(\bfx,\bfv)f_3(t,\bfx,\bfv)\dd\bfx\dd\bfv\dd\tau>0.
\end{equation}
\end{lemma}
\begin{proof}
Suppose that the expression in \eqref{e:tail} tends to zero along a
subsequence, with $t_h\to t_*$. We shall choose a test function
such that the pairing with the interaction term for the first two
particles has a nonzero limit. By the second equation of the
hierarchy, the contribution of the third particle must cancel this
limit. We shall show, however, that for the same test function,
the contribution of the third particle tends to zero after insertion
of the cutoff $\chi(h^\beta v_3)$. The contribution of
$1-\chi(h^\beta v_3)$ tends to zero by our assumption on
\eqref{e:tail}.

\smallskip
\noindent\emph{The interaction of the first two particles.}
Let $I=(0,1)$ and write $t=t_h+\sigma_h h\tau$ for $\tau\in I$. In
what follows, we regard functions of $t$ as functions of $\tau$.
Since Proposition~\ref{t:cycles} applies along arbitrary sequences
of times, it follows that for $\pi\ne\id$, $b\in\cS$, and $\psi\in
L^2(I)$,
\begin{equation}
 \left|\int_I\psi(\tau)\langle G_{k,\pi}(\tau),b\rangle\dd\tau\right|
 \le\|\psi\|_1\sup_{\tau\in I}|\langle G_{k,\pi}(\tau),b\rangle|
 \longrightarrow0 .
\end{equation}
By density and \eqref{e:cycle}, $G_{k,\pi}\rightharpoonup0$
in $L^2(I;\cH_k^s)$ for $\pi\ne\id$. Arguing similarly with
\eqref{e:select} for the identity, we obtain, after passing to a
subsequence,
\begin{equation}
 \begin{aligned}
 f_2&\rightharpoonup F_2
 &&\text{in } L^2(I\times\R^{12}),\\
 G_{2,\id}&\rightharpoonup\int e^{\ii\bfu\cdot\bfv}F_2\dd\bfv
 &&\text{in } L^2(I;\cH_2^s).
 \end{aligned}
\end{equation}
In particular, the spatial trace
$F_2(\tau,X,X,v_1,v_2)$ is well-defined in $L^2$ by
Lemma~\ref{l:trace}. We claim that
\begin{equation}\label{e:nonzero}
 F_2(\tau,X,X,v_1,v_2)\not\equiv0\quad\text{on }I .
\end{equation}

Let $0\le b\in C_c^\infty(\R^3)$ and let
$\rho_\varepsilon\in C_c^\infty(\R^3)$ be a nonnegative approximate
identity of mass one in position. Setting
$Y_j=\rho_\varepsilon(X-x_j)b(v_j)$,
we find by symmetry and Jensen's inequality that
\begin{equation}
 (\mathbb E_tY_1)^2
 \le\mathbb E_t\left(\frac1N\sum_{j=1}^N Y_j\right)^2
 =\frac1N\mathbb E_tY_1^2+\frac{N-1}{N}\mathbb E_t(Y_1Y_2),
\end{equation}
where $\mathbb E_t$ denotes expectation with respect to the full Wigner
function at time $t$.
Consequently, for fixed $\varepsilon$,
\begin{equation}\label{mollsquared}
 \begin{aligned}
  &\int \rho_\varepsilon(X-x_1)\rho_\varepsilon(X-x_2)b(v_1)b(v_2)
  f_2(t,\bfx,\bfv)\dd\bfx\dd\bfv\\
  &\hspace{10mm}\geq
  \left(\int \rho_\varepsilon(X-x)b(v) f_1(t,x,v)\dd x\dd v\right)^2
  -O_{\varepsilon,b}(N^{-1}).
 \end{aligned}
\end{equation}
For brevity, write
\begin{equation}
 F_{2,\varepsilon}=(\rho_\varepsilon\otimes\rho_\varepsilon)*_{\bfx} F_2,
 \qquad g_b(X)=\int b(v)f_0(X-t_*v,v)\dd v .
\end{equation}
Integrating \eqref{mollsquared} against $0\le\psi\in
C_c^\infty(I\times\R^3)$ and letting $h\to0$ with $\varepsilon$
fixed, we obtain
\begin{equation}
\begin{aligned}
 &\int\psi(\tau,X)b(v_1)b(v_2)F_{2,\varepsilon}(\tau,X,X,v_1,v_2)
             \dd\tau\dd X\dd v_1\dd v_2\\
 &\qquad\ge\int\psi(\tau,X)(\rho_\varepsilon*g_b)(X)^2\dd\tau\dd X .
\end{aligned}
\end{equation}
On the left-hand side, it suffices to use the weak convergence of
$f_2$ in $L^2$ against a fixed test function. On the right-hand side, we use
the uniform convergence
\begin{equation}
 \sup_{(\tau,X)\in\supp\psi}
 \left|\int\rho_\varepsilon(X-x)b(v)f_1(t,x,v)\dd x\dd v
      -(\rho_\varepsilon*g_b)(X)\right|\longrightarrow0 .
\end{equation}
To justify this last assertion, we apply Theorem~\ref{tcyc} to a
finite net in the compact family of test functions
$\rho_\varepsilon(X-\cdot)b$, $(\tau,X)\in\supp\psi$, and use the
uniform $L^2$ bound on $f_1$ from \eqref{e:cycle} at $k=1$. Since
$t_h+\sigma_h h\tau\to t_*$ uniformly on $I$, the assertion now
follows from the strong continuity of free transport in $L^2$.

We may now let $\varepsilon\to0$. By Lemma~\ref{l:trace} and
approximation in the mixed Sobolev norm,
\begin{equation}
 \|(F_{2,\varepsilon}-F_2)(\tau,X,X,v_1,v_2)\|_{L^2_{\tau,X,v_1,v_2}}
 \lesssim\|D_{\bfx}^s(F_{2,\varepsilon}-F_2)\|_{L^2_{\tau,\bfx,\bfv}}
 \longrightarrow0 .
\end{equation}
On the other hand, $\|g_b\|_2\le\|b\|_2\|f_0\|_2$ by Cauchy--Schwarz,
whence
\begin{equation}
 \|(\rho_\varepsilon*g_b)^2-g_b^2\|_1
 \le 2\|g_b\|_2\|\rho_\varepsilon*g_b-g_b\|_2\longrightarrow0 .
\end{equation}
By the arbitrariness of $\psi$, we conclude that for a.e.\ $(\tau,X)$,
\begin{equation}\label{diagpositive}
 \int b(v_1)b(v_2) F_2(\tau,X,X,v_1,v_2)\dd v_1\dd v_2
 \geq \left(\int b(v) f_0(X-t_*v,v)\dd v\right)^2 .
\end{equation}
Since $f_0\ge0$ and $f_0\ne0$, we may choose $b$ so that the
right-hand side of \eqref{diagpositive} is not identically zero,
proving \eqref{e:nonzero}.

In \eqref{e:split}, we have $D_h\rightharpoonup0$ by
Proposition~\ref{t:cycles} and continuity of the trace. Moreover,
\begin{equation}
 A_h\rightharpoonup A(\tau,X,u,v)=
 \int e^{\ii[(u+v)\cdot v_1+(u-v)\cdot v_2]}
 F_2(\tau,X,X,v_1,v_2)\dd v_1\dd v_2 ,
\end{equation}
which is nonzero in $L^2$ by \eqref{e:nonzero}.
We now return to the second equation of the hierarchy. Let
$J\in C_c^\infty(I\times\R^{12})$ satisfy
\begin{equation}\label{zeros}
 \int J(\tau,X,z,u,v)\dd z=0,\qquad
 \int J(\tau,X,z,u,v)\dd v=0
\end{equation}
for each choice of the remaining variables. Rescaling time in
\eqref{e:micro} and integrating by parts, we obtain
\begin{equation}\label{pairweak}
 \begin{aligned}
 (1-2/N)\langle\mathcal E_h,J\rangle+\langle DK_h,J\rangle
 &=-\frac{\ii\sigma_h}{\sqrt h}\langle K_h,\pa_\tau J\rangle
 +\frac{\sqrt h}2\langle K_h,\nabla_X\cdot\nabla_uJ\rangle\\
 &\quad+\frac1{\sqrt h}\langle K_h,\nabla_z\cdot\nabla_vJ\rangle.
 \end{aligned}
\end{equation}
Since $A_h$ is independent of $z$ and $D_h$ of $v$, it follows from
\eqref{zeros} and integration by parts that
\begin{equation}
 \langle A_h+D_h,\pa_\tau J\rangle
 =\langle A_h+D_h,\nabla_z\cdot\nabla_v J\rangle=0 .
\end{equation}
Inserting these cancellations into \eqref{pairweak} and applying
\eqref{e:split}, we arrive at the estimate
\begin{equation}
\begin{aligned}
 &|(1-2/N)\langle\mathcal E_h,J\rangle+\langle DK_h,J\rangle|\\
 &\qquad\lesssim_J h^{-1/2}\|K_h-A_h-D_h\|_{L^2(\supp J)}
       +h^{1/2}\|K_h\|_{L^2(\supp J)}
 \lesssim_J h^{\alpha-1/2}+\sqrt h=o(1).
\end{aligned}
\end{equation}
Since $\langle DK_h,J\rangle\to\langle DA,J\rangle$ by the
preceding weak convergences, we conclude that
\begin{equation}\label{e:must}
 \lim_{h\to0}\langle\mathcal E_h,J\rangle=-\langle DA,J\rangle.
\end{equation}
Since $DA$ is nonzero in $L^2(I\times\R^{12})$ by
\eqref{nonperiod}, we may choose $J\in C_c^\infty(I\times\R^{12})$
satisfying \eqref{zeros} such that $\langle DA,J\rangle\ne0$.
Indeed, given $b,\psi\in C_c^\infty(\R^3)$ with $\int\psi=1$,
the function
\begin{equation}
 b_\lambda\coloneqq b-\bigg(\int b\bigg)\lambda^{-3}\psi(\cdot/\lambda)
 \qquad(\lambda>0)
\end{equation}
has integral zero and satisfies
\begin{equation}
 \|b_\lambda-b\|_2=\lambda^{-3/2}\left|\int b\right|\|\psi\|_2
 \xrightarrow[\lambda\to\infty]{}0.
\end{equation}
Approximating in this way the $z$ and $v$ factors in finite sums
of products of smooth compactly supported functions of $(\tau,X,u)$,
$z$, and $v$, respectively, we obtain the desired density.

\smallskip
\noindent\emph{The interaction with the third particle.}
We fix such a $J$ and show that $\langle\mathcal E_h,J\rangle\to0$.
Let $\chi$ be a smooth, even, compactly supported cutoff, with
$0\le\chi\le1$ and $\chi=1$ on the unit ball. For $R=h^{-\beta}$,
multiplication by $\chi(v_3/R)$ in the velocity variables amounts
to replacing evaluation at $u_3=0$ by integration against
$\kappa_R(u_3)=R^3(2\pi)^{-3}\wh\chi(Ru_3)$. Denoting the resulting
pairing by $\langle\mathcal E_h^{\le R},J\rangle$ and using
\eqref{pairtr}, which does not require product data, we have
\begin{equation}
 \begin{aligned}
 |\langle\mathcal E_h-\mathcal E_h^{\le R},J\rangle|
 &\le h^{-6}\int_0^1\int_{|v_3|>R}
 |a_3(X,z,w,v_1,v_2)| f_3(t,\bfx,\bfv)\dd\bfx\dd\bfv\dd\tau\\
 &\lesssim_{J,M} h^{-6}\int_0^1\int_{|v_3|>R}
 B_{M,h} f_3(t,\bfx,\bfv)\dd\bfx\dd\bfv\dd\tau=o(1),
 \end{aligned}
\end{equation}
where $a_3$ is formed from $J(\tau)$ and the variables $X,z,w$
are as in Section~\ref{s:contact}. Here, we have used the
nonnegativity of $f_3$ and rapid decay of $a_3$ in all its
arguments. It remains to estimate the term with the cutoff.
In the coordinates associated to $\pi\in S_3$, the contribution
of $G_{3,\pi}$ to the pairing with the cutoff has integrand
\begin{equation}\label{e:ret}
 J\Psi\,\kappa_R(u_3)G_{3,\pi}
 \big((X+h b_j)_{j=1}^3,\bfq\big),\qquad
 \begin{cases}
 b_j=(a_{\pi(j)}+a_j)/2+(u_{\pi(j)}-u_j)/4,\\
 q_j=a_{\pi(j)}-a_j+(u_{\pi(j)}+u_j)/2 .
 \end{cases}
\end{equation}
Let $I_\pi$ denote the integral of \eqref{e:ret} in
$X,z,u,v,w,u_3,\tau$. If $\pi(3)=3$, then $u_3=q_3$. Otherwise, we
can vary $u_3$ independently of $\bfq$. This distinction accounts
for the factor $R^{3/2}$ in the first case below.

\smallskip
\noindent\emph{Case $\pi(3)=3$.} We have $b_3=w$, $q_3=u_3$, and
\begin{equation}
 (b_1,b_2,q_1,q_2)=
 \begin{cases}
 (z/2,-z/2,u+v,u-v)&\text{if }\pi=\id,\\
 (-v/2,v/2,u-z,u+z)&\text{if }\pi=(12).
 \end{cases}
\end{equation}
Set $d=z$ in the first case and $d=v$ in the second. Then
$\dd z\dd u\dd v=2^{-3}\dd q_1\dd q_2\dd d$, and at fixed
$(\tau,X,\bfq)$ we have $\int J\dd d=0$ by \eqref{zeros}.

For $j=1,2$, we have $b_j+q_j/2=a_{\pi(j)}+u_{\pi(j)}/2$
and $b_j-q_j/2=a_j-u_j/2$. Reindexing the terms containing $a_j+u_j/2$
in \eqref{e:Psi}, we obtain
\begin{equation}
 \begin{aligned}
 \Psi&=\sum_{j=1}^2\big(\phi(b_j+q_j/2-w)-\phi(b_j-q_j/2-w)\big),\\
 \int e^{\ii hw\cdot\eta_3}\Psi\dd w
 &=2\ii\wh\phi(h\eta_3)\sum_{j=1}^2
 e^{\ii hb_j\cdot\eta_3}\sin(hq_j\cdot\eta_3/2).
 \end{aligned}
\end{equation}
Let $\mathcal R_h$ be the difference between $\int\Psi G_{3,\pi}\dd w$
in \eqref{e:ret} and its value at $d=0$ with $\bfq$ fixed.
Since $\int J\dd d=0$, this subtraction does not change $I_\pi$.
Writing $\eta_3=\eta-\eta_1-\eta_2$ as in the proof of
Lemma~\ref{l:trace}, we obtain
\begin{equation}
 \begin{aligned}
 \wh{\mathcal R}_h(\eta)
 &=\frac{2\ii}{(2\pi)^6}\int
 \wh\phi(h\eta_3)\wh G_{3,\pi}(\tau,\eta_1,\eta_2,\eta_3,\bfq)\\
 &\quad\times\sum_{j=1}^2
 \big(e^{\ii h(b_1\cdot\eta_1+b_2\cdot\eta_2+b_j\cdot\eta_3)}-1\big)
 \sin(hq_j\cdot\eta_3/2)\dd\eta_1\dd\eta_2 .
 \end{aligned}
\end{equation}
Choose $3\beta/2<\lambda<3\delta$. Since $\lambda/2<1$ and
$b_1,b_2,q_1,q_2$ are bounded on $\supp J$, the absolute value
of the sum is
\begin{equation}
 \lesssim_J h^\lambda
 (|\eta_1|+|\eta_2|+|\eta_3|)^{\lambda/2}|\eta_3|^{\lambda/2}
 \lesssim_J h^\lambda\sum_{j=1}^3\br{\eta_j}^\lambda .
\end{equation}
Since $\lambda<3\delta<s$ and $6s-2\lambda>6$, the argument
of \eqref{tracecalc} and Plancherel's theorem give
\begin{equation}
 \|\mathcal R_h\|_{L^2_X}
 \lesssim_J h^\lambda\|\phi\|_1
 \|D_{\bfp}^sG_{3,\pi}(\tau,\cdot,\bfq)\|_{L^2_{\bfp}}.
\end{equation}
The same argument with $\lambda=0$ bounds each term before
subtraction, justifying the computation by density at fixed $R$.
By Cauchy--Schwarz in $(X,\tau,\bfq)$ and compact support in $d$,
we conclude that
\begin{equation}\label{fixedloss}
 |I_\pi|\lesssim_J h^\lambda\|\phi\|_1
 \|G_{3,\pi}\|_{L^2(I;\cH_3^s)}\|\kappa_R\|_2
 \lesssim_J h^{\lambda-3\beta/2}=o(1),
\end{equation}
where we used $\|\kappa_R\|_2=R^{3/2}\|\kappa_1\|_2$.

\smallskip
\noindent\emph{Case $\pi(3)\ne3$.} Let
$0<\lambda<\min(1,3\delta)$. We now keep $u_3$ fixed and make
a change of variables from $(z,u,v,w)$ to $(\bfq,d)$, where $d$
is one of $z,v$. Up to interchanging labels 1 and 2, there are two
possibilities. By \eqref{e:ret},
\begin{equation}
 \begin{aligned}
  \pi=(13)\colon\quad
  \bfq&=\big(w-z/2+(u+v+u_3)/2,\ u-v,\ z/2-w+(u+v+u_3)/2\big),\\
  \pi=(123)\colon\quad
  \bfq&=\big(u-z,\ w+z/2+(u-v+u_3)/2,\ z/2-w+(u+v+u_3)/2\big).
 \end{aligned}
\end{equation}
For $\pi=(13)$, we take $d=z$, since $u+v=q_1+q_3-u_3$ and
$u-v=q_2$ determine $u,v$, and $q_1$ then determines $w$.
For $\pi=(123)$, we take $d=v$. The sum of the three components
of $\bfq$ determines $u=(q_1+q_2+q_3-u_3)/2$, whence $z=u-q_1$.
We then recover $w$ from $q_2$. In both cases,
$\dd z\dd u\dd v\dd w=2^{-3}\dd\bfq\dd d$. Moreover,
at fixed $(z,u,v,w)$, it follows from \eqref{e:ret} that
\begin{equation}
 \bfq(u_3)=\bfq(0)+E_\pi u_3,\qquad
 (E_\pi a)_j=\tfrac12\big(\mathbf1_{\{\pi(j)=3\}}+\mathbf1_{\{j=3\}}\big)a .
\end{equation}

Let $\Delta G$ denote the difference between the coefficient in
\eqref{e:ret} and $D_3G_{3,\pi}(\tau,X,\bfq)$. At fixed $u_3,d$, the
size of the shifts divided by $h$ is $O(\br{(\bfq,d,u_3)})$.
By the slice estimate of Lemma~\ref{l:trace} and Cauchy--Schwarz,
\begin{equation}
 \begin{aligned}
  \int |J\Psi\,\Delta G|\dd X\dd\bfq\dd d\dd\tau
  &\lesssim h^\lambda\|G_{3,\pi}\|_{L^2(I;\cH_3^s)}
  \int\|\br{(\bfq,d,u_3)}^\lambda J\Psi\|_{L^2_{\tau,X,\bfq}}\dd d
  \\
  &\lesssim_J h^\lambda\br{u_3}^\lambda .
 \end{aligned}
\end{equation}
In the last inequality, we have translated $\bfq$ by $E_\pi u_3$ and
used the rapid decay of $J\Psi$ in $(\bfq,d)$ at $u_3=0$. Note that
we kept $u_3$ fixed in applying Cauchy--Schwarz. Consequently, in
place of the factor $\|\kappa_R\|_2$ in \eqref{fixedloss}, we need
only the bound
\begin{equation}
 \int\br{u_3}^{\lambda}|\kappa_R(u_3)|\dd u_3
 =\int\br{a/R}^\lambda|\kappa_1(a)|\dd a\lesssim1 .
\end{equation}
Denoting by $J_{\pi,u_3}$ the integral of $2^{-3}J\Psi$ in $d$ in
the new variables, we have shown that
\begin{equation}
 I_\pi=\left\langle D_3G_{3,\pi},
 \int\kappa_1(a)J_{\pi,a/R}\dd a\right\rangle+O_J(h^\lambda).
\end{equation}
As $d$ and $J\Psi$ are independent of $u_3$ in the original variables,
\begin{equation}
 J_{\pi,u_3}(\tau,X,\bfq)
 =J_{\pi,0}(\tau,X,\bfq-E_\pi u_3).
\end{equation}
In particular, since $J_{\pi,0}$ is Schwartz in $\bfq$ with compact
support in $(\tau,X)$ and $\int\kappa_1=1$, we have
\begin{equation}
 \left\|\int\kappa_1(a)J_{\pi,a/R}\dd a-J_{\pi,0}\right\|_2
 \le\frac{\|\nabla_{\bfq}J_{\pi,0}\|_2}{R}
       \int|E_\pi a|\,|\kappa_1(a)|\dd a
 \lesssim_J R^{-1}.
\end{equation}
Since $D_3G_{3,\pi}\rightharpoonup0$ in $L^2$ by
Proposition~\ref{t:cycles} and Lemma~\ref{l:trace}, we conclude that
\begin{equation}
 I_\pi=\langle D_3G_{3,\pi},J_{\pi,0}\rangle
          +O_J(h^\lambda+R^{-1})=o(1).
\end{equation}
Summing over $\pi$ and using the estimate for $|v_3|>R$,
we obtain $\langle\mathcal E_h,J\rangle\to0$, contradicting
\eqref{e:must} and our choice of $J$.
\end{proof}

\subsection{Local particle counts}
To bound the quantity in \eqref{e:tail} from above, we count the
particles of bounded velocity in a ball of radius $h$ about the
third particle. We use $\mathbb E_t,\mathbb P_t$ for expectation and
probability with
respect to the full Wigner function at a \emph{single} time $t$.
In particular, we make no assumption on the existence of a joint
law at different times. For $r\geq1$, let
\begin{equation}
 L_r(y)=\#\{j:|x_j-y|\leq h,\ |v_j|\leq r\}.
\end{equation}

\begin{lemma}\label{l:count}
Given $\eta,P,D>0$, for each $t$ there is an event of
$\mathbb P_t$-probability at least $1-Ch^D$ on which
\begin{equation}\label{e:count}
 L_r(y)\leq C h^{-1/2+\delta-\eta}r^{3/2}
\end{equation}
simultaneously for $|y|\le h^{-P}$ and $1\le r\le h^{-P}$.
The constant is uniform in $t$. One needs only a fixed level
$k$ large enough in terms of $P,D,\eta$.
\end{lemma}

\begin{proof}
For $k$ distinct particles, we majorize the indicator that all lie
in the box by a product of nonnegative smooth compactly supported
cutoffs $\chi((x_i-y)/h)\chi(v_i/r)$, with $\chi=1$ on the unit
ball. In the variables $(\bfx,\bfu)$, the corresponding test function and its
$L^2$ norm are given by
\begin{equation}
 J(\bfx,\bfu)=\prod_{i=1}^k
 \left[\chi\left(\frac{x_i-y}h\right)\frac{r^3}{(2\pi)^3}\wh\chi(ru_i)\right],
 \qquad
 \|J\|_2=\left(\frac{(hr)^{3/2}}{(2\pi)^{3/2}}\|\chi\|_2^2\right)^k .
\end{equation}
On the support of $J$, we have
$|x_i-y|\lesssim h$, so that if $\max_i|u_i|\le L$ for some
$L\ge1$, then $|p_i^\pi-y|\lesssim hL$ for every $i$ and $\pi$.
By Sobolev embedding in each of the $k$ variables $p_i$,
\begin{equation}\label{boxtensor}
 \left\|\mathbf{1}_{\{\max_i|p_i-y|\lesssim h L\}}G_{k,\pi}
 \right\|_2\lesssim_k (hL)^{ks}\norm{G_{k,\pi}}_{\cH_k^s}.
\end{equation}
Indeed, by H\"older's inequality and Sobolev embedding on $\R^3$,
\begin{equation}
 \|\mathbf1_{B(y,ChL)}\br{\nabla}^{-s}b\|_2
 \le |B(y,ChL)|^{s/3}\|\br{\nabla}^{-s}b\|_{6/(3-2s)}
 \lesssim (hL)^s\|b\|_2 .
\end{equation}
Taking the tensor product of these $k$ operators and applying
it to $D_{\bfp}^sG_{k,\pi}$ gives \eqref{boxtensor}.
Moreover, for $L=2,4,\ldots$ and any $A>0$, we have
\begin{equation}
 \|\mathbf1_{\{L/2<\max_i|u_i|\le L\}}J\|_2
 \lesssim_{k,A}(rL)^{-A}(hr)^{3k/2}
 \le L^{-A}(hr)^{3k/2}
\end{equation}
by the rapid decay of $\wh\chi$. For $L=1$, we use the full norm of
$J$ to bound its norm on $\max_i|u_i|\le1$. Denote by
$(n)_k=n(n-1)\cdots(n-k+1)$ the falling factorial. By
Cauchy--Schwarz and summation first over $\pi$ and then over $L$, we
obtain the factorial moment bound
\begin{equation}
 \begin{aligned}
 \mathbb E_t(L_r(y))_k
 &=(N)_k\mathbb P_t\big(|x_i-y|\le h,\ |v_i|\le r,\ 1\le i\le k\big)\\
 &\lesssim_{k,A} N^k(hr)^{3k/2}\sum_{L\ge1}L^{-A}(hL)^{ks}
 \lesssim_k\big(h^{-1/2+\delta}r^{3/2}\big)^k,
 \end{aligned}
\end{equation}
where the sum is dyadic, $A>ks$, and we have used that $Nh^3=1$.
Since
$(n)_k\ge(n/2)^k$ for $n\ge2k$ and $h^{-1/2+\delta-\eta}\to\infty$,
Markov's inequality gives
\begin{equation}
 \mathbb P_t\big(L_r(y)>h^{-1/2+\delta-\eta}r^{3/2}\big)
 \lesssim_k h^{k\eta}.
\end{equation}
Taking a grid of mesh $h$ for the centers, enlarging the balls by a
fixed factor, and rounding $r$ up to the next dyadic number, we
deduce from the union bound that
\begin{equation}
 \mathbb P_t\left(
 \sup_{\substack{|y|\le h^{-P}\\1\le r\le h^{-P}}}
 \frac{L_r(y)}{r^{3/2}}>C h^{-1/2+\delta-\eta}\right)
 \lesssim_k h^{-3(P+1)}(1+|\log h|)h^{k\eta}=O(h^D),
\end{equation}
upon taking $k\eta>D+3(P+1)$.
\end{proof}

Covering $\{|x|\le h^{-P}\}$ by balls of radius $h$ with bounded
overlap, we deduce from Lemma~\ref{l:count}, with a slightly larger
$P$, that on the same event, for $|y|\le h^{-P}/2$, $1\le r\le h^{-P}$,
and $K$ sufficiently large,
\begin{equation}\label{e:soft}
 \sum_{j:\,|v_j|\leq r}\br{(x_j-y)/h}^{-K}
 \lesssim h^{-1/2+\delta-\eta} r^{3/2}.
\end{equation}
Indeed, the suprema of the weight on the balls are summable
uniformly in $y$, and the terms with $|x_j|>h^{-P}$ contribute
at most $C_K N h^{K(P+1)}$. For $P>3$, \eqref{e:soft} also holds
for $r>h^{-P}$, since there are only $N$ particles.

Let us now use the count in \eqref{e:soft} to estimate the integral
appearing in Lemma~\ref{l:short}. For $M$ sufficiently large and
$R\ge1$, we shall show that
\begin{equation}\label{e:cellhigh}
 \begin{aligned}
 &h^{-6}\int_{|v_3|>R} B_{M,h} f_3(t,\bfx,\bfv)\dd\bfx\dd\bfv\\
 &\qquad\lesssim h^{-1+2\delta-2\eta}
 \mathbb E_t\big[\br{x_1}^{-3}
 \mathbf1_{\{|x_1|\le h^{-1},\,|v_1|>R\}}\big]+o(1),
 \end{aligned}
\end{equation}
where the $o(1)$ is uniform in $t,R$. Indeed, using
\begin{equation}
 \br{x_3}\lesssim\br{x_1}\br{(x_1-x_3)/h},\qquad
 \br{(x_2-x_3)/h}\lesssim\br{(x_1-x_2)/h}\br{(x_1-x_3)/h},
\end{equation}
we see that the contribution of $|x_3|>h^{-1}$ is $O_M(h^{M-6})$
and that
\begin{equation}
 B_{M,h}\lesssim_M\br{x_3}^{-3}
 \prod_{i=1}^2\br{(x_i-x_3)/h}^{-(M-3)/2}\br{v_i}^{-M}.
\end{equation}
Averaging over all ordered triples of distinct labels and adding
the nonnegative diagonal terms, we bound the remaining contribution by
\begin{equation}\label{orderedtriples}
 \frac{C_M h^{-6}}{(N)_3}\mathbb E_t\sum_{l=1}^N
 \br{x_l}^{-3}\mathbf1_{\{|x_l|\le h^{-1},\,|v_l|>R\}}
 \left(\sum_{i\ne l}\br{(x_i-x_l)/h}^{-(M-3)/2}\br{v_i}^{-M}\right)^2 .
\end{equation}
On the event where \eqref{e:soft} holds, the sum inside the square
is bounded by
\begin{equation}\label{localsquaresum}
 C h^{-1/2+\delta-\eta}\sum_{j\ge0}2^{-jM}2^{3(j+1)/2}
 \lesssim h^{-1/2+\delta-\eta}.
\end{equation}
On the complementary event, we bound the square by $N^2$. Inserting
\eqref{localsquaresum} into \eqref{orderedtriples} on the first
event and using symmetry and $h^{-6}N/(N)_3\lesssim1$, we conclude
that
\begin{equation}
\begin{aligned}
 &h^{-6}\int_{|v_3|>R} B_{M,h} f_3(t,\bfx,\bfv)\dd\bfx\dd\bfv\\
 &\qquad\lesssim h^{-1+2\delta-2\eta}
 \mathbb E_t\big[\br{x_1}^{-3}\mathbf1_{\{|x_1|\le h^{-1},\,|v_1|>R\}}\big]
 + h^{M-6}+N^2h^D .
\end{aligned}
\end{equation}
The last two terms, due respectively to $|x_3|>h^{-1}$ and the
exceptional set in Lemma~\ref{l:count}, are $o(1)$ uniformly in
$t,R$ for $M,D>6$. This proves \eqref{e:cellhigh}.

Combining \eqref{e:cellhigh} with Lemma~\ref{l:short}, we see
that for $R=h^{-\beta}$, $0<\beta<2\delta$, and any $\eta>0$,
\begin{equation}\label{e:fast}
 \int_0^1\mathbb E_{t_h+\sigma_h h\tau}
 \big[\br{x_1}^{-3}\mathbf1_{\{|x_1|\le h^{-1},\,|v_1|>R\}}\big]\dd\tau
 \gtrsim h^{1-2\delta+2\eta}.
\end{equation}
The bound is uniform over all intervals as in Lemma~\ref{l:short},
since otherwise we could choose a sequence contradicting that lemma.
Note that the right-hand side tends to zero, so that even if $f_0$
has mass one, tightness alone does not give a contradiction.

\subsection{Proof of Theorem~\ref{t:oneinstant}(i)}
A uniform bound on the $m$-th moment throughout the interval
would give an upper bound $O(R^{-m})$ in \eqref{e:fast} by
Chebyshev's inequality. In arguing by contradiction, however,
we may only assume a uniform bound at a single time $t_h$,
possibly depending on $h$. We show that a suitable truncation
of the moment propagates over an interval of length $h$ in
either time direction.

For $0<\beta<2\delta$, let $R=h^{-\beta}$ and
$0<\eta<\delta-\beta/2$. Given $m>0$, we consider a smooth
nonnegative function $a_R$ satisfying
\begin{equation}
 a_R(v)\asymp \min(\br{v}/R,1)^m,\qquad a_R(v)=1\quad(|v|\geq 2R).
\end{equation}
We choose $a_R$ to agree with $R^{-m}\br v^m$ for $|v|\le R$
and interpolate by means of a fixed smooth cutoff on $R<|v|<2R$.
For every $\ell\ge1$, the derivatives of order $\ell$ are bounded
by $C_\ell R^{-m}\br v^{m-1}$ for $|v|\le2R$.
\begin{lemma}\label{trunclem}
Let $t_h,\sigma_h$ be as in Lemma~\ref{l:short}, and suppose
$\sup_h\mathbb E_{t_h}\br{v_1}^m<\infty$. Then for every $B>0$,
\begin{equation}\label{e:trunc}
 \sup_{0\leq\tau\leq1}
 \mathbb E_{t_h+\sigma_h h\tau}
 [\mathbf{1}_{\{|x_1|\leq h^{-B}\}}a_R(v_1)]
 \lesssim R^{-m}.
\end{equation}
\end{lemma}
\begin{proof}
For $a\in C_c^\infty(\R^6)$, let
\begin{equation}
 \mathcal I_a(x,v,z)
 =-\frac{\ii}{(2\pi)^3}\int e^{\ii q\cdot z}\wh\phi(q)
 [a(x,v+q/2)-a(x,v-q/2)]\dd q .
\end{equation}
For $t=t_h+\sigma_h h\tau$, we obtain by Fourier inversion in
\eqref{source}
\begin{equation}\label{momentweak}
 \begin{aligned}
  \sigma_h\frac{\dd}{\dd\tau}\mathbb E_t a(x_1,v_1)
  &=h\mathbb E_t[v_1\cdot\nabla_x a(x_1,v_1)]\\
  &\quad+\frac{\sqrt h}{N}\mathbb E_t\sum_{i\ne j}
  \mathcal I_a(x_i,v_i,(x_i-x_j)/h).
 \end{aligned}
\end{equation}
Indeed, multiplication by $e^{\pm\ii q\cdot u/2}$ amounts to
translating $a$ by $\pm q/2$ in the velocity variable, and we have used symmetry to average the interaction
over the $N(N-1)$ ordered pairs.
The identity \eqref{momentweak} follows first for smooth states
and then by trace norm approximation at fixed $N$, since the
commutators of $\Op_h(a)$ with the kinetic and potential energies
are bounded. By the Fourier multiplier formula for translations,
\eqref{momentweak} also holds for test functions $a=a(v)$ in
$C_c^\infty(\R^3)$.

To justify the localization in position, let $p=\min(1,m)$. On the
short interval,
\begin{equation}\label{e:crude}
 \mathbb E_t\br{v_1}^{p}
 \leq \mathbb E_{t_h}\br{v_1}^{p}+C h^{-5/2}.
\end{equation}
For $S\ge1$, let $b_S(v)=\br v^p\chi(v/S)$, where
$0\le\chi\le1$ is smooth, equal to one on the unit ball, and
supported in the ball of radius two. Differentiating $b_S$ and using that
$0<p\le1$ yields, uniformly in $S$,
\begin{equation}
 |\nabla b_S(v)|\lesssim\br v^{p-1}
   + S^{-1}\br v^p\mathbf1_{\{S\le|v|\le2S\}}\lesssim1 .
\end{equation}
For $0\le\tau\le1$, applying \eqref{momentweak} with test function
$b_S$ yields
\begin{equation}
\begin{aligned}
 |\mathbb E_t b_S(v_1)-\mathbb E_{t_h}b_S(v_1)|
 &\le\sqrt h(N-1)\sup_{v,z}|\mathcal I_{b_S}(v,z)|\\
 &\lesssim\sqrt h(N-1)\int |q|\,|\wh\phi(q)|\dd q
 \lesssim h^{-5/2}.
\end{aligned}
\end{equation}
Here, $\mathcal I_{b_S}$ is independent of $x$. Letting
$S\to\infty$, we obtain \eqref{e:crude} by Fatou's lemma at time
$t$ and dominated convergence at time $t_h$.

Since $a_R$ is one at large velocities, we introduce a second
velocity cutoff to control the transport term. To this end,
we choose $U,L$ to be powers of $h^{-1}$ such that
$U^{-p}h^{-5/2}\le h^{m\beta+4}$ and
$L\ge\max(h^{-B},U h^{-m\beta-5})$. With $\chi$ as above,
we set $\theta(x)=\chi(x/L)$ and
$Y(\tau)=\mathbb E_t[\theta(x_1)a_R(v_1)\chi(v_1/U)]$.
By \eqref{e:crude},
\begin{equation}
 \sup_{0\le\tau\le1}\mathbb P_t(|v_1|>U/2)
 \lesssim U^{-p}(1+h^{-5/2})\lesssim h^{m\beta+4}.
\end{equation}
For $|q|\le U$ and $|v_1|\le U/2$, inserting $\chi(\cdot/U)$ does
not affect either translate of $a_R$. It follows from
\eqref{momentweak} that
\begin{equation}\label{Yeq}
 \begin{aligned}
 &\left|\sigma_h Y'(\tau)-\frac{\sqrt h}N\mathbb E_t
 \sum_{i\ne j}\theta(x_i)\mathcal I_{a_R}(v_i,(x_i-x_j)/h)\right|\\
 &\qquad\lesssim\frac{hU}L+
 h^{-5/2}\left(\mathbb P_t(|v_1|>U/2)+
 \int_{|q|>U}|\wh\phi(q)|\dd q\right)
 \lesssim h^{m\beta},
 \end{aligned}
\end{equation}
where the first term on the right-hand side bounds the transport term.
To estimate the interaction term, we first show that for every
$K,J>0$,
\begin{equation}\label{e:commvel}
 |\mathcal I_{a_R}(v,z)|\lesssim_{K,J,m}
 \br z^{-K}R^{-m}\br v^{m-1}\br{v/R}^{-J}.
\end{equation}
Let $\Delta_q a_R(v)=a_R(v+q/2)-a_R(v-q/2)$. Choosing an integer $n$
with $2n\ge K$, we integrate by parts to obtain
\begin{equation}
 \br z^{2n}|\mathcal I_{a_R}(v,z)|
 \lesssim_n\sum_{|\alpha|+|\gamma|\le2n}
 \int|\pa^\alpha\wh\phi(q)|\,|\pa_q^\gamma\Delta_q a_R(v)|\dd q .
\end{equation}
On the set $|q|\le\br v/2$, we have $\br{v+\theta q}\asymp\br v$ for
$|\theta|\le1/2$. Using the fundamental theorem of calculus for
$\gamma=0$ and the derivative bounds on $a_R$ for $|\gamma|>0$, we
deduce in either case that
\begin{equation}
 |\pa_q^\gamma\Delta_q a_R(v)|
 \lesssim_{\gamma,m} R^{-m}\br v^{m-1}\br q\,\mathbf1_{\{|v|\le4R\}},
\end{equation}
where the restriction on $v$ follows from the constancy of $a_R$
outside $B(0,2R)$. On the complement $|q|>\br v/2$, we use
$|\pa_q^\gamma\Delta_q a_R(v)|\lesssim_{\gamma,m}R^{-m}\br q^{m+1}$.
By rapid decay of $\wh\phi$ and its derivatives, we conclude that
\begin{equation}
 \begin{aligned}
  \br z^{2n}|\mathcal I_{a_R}(v,z)|
  &\lesssim_{n,m,A} R^{-m}\big(\br v^{m-1}\mathbf1_{\{|v|\le4R\}}
  +\br v^{-A}\big)\\
  &\lesssim_{n,m,J} R^{-m}\br v^{m-1}\br{v/R}^{-J},
 \end{aligned}
\end{equation}
where we have taken $A>J+1$. In particular, \eqref{e:commvel}
holds also for $0<m<1$.

We now estimate the sum in \eqref{Yeq}. For each ordered pair
$(i,j)$, let $l$ denote the label of the faster particle, choosing
the smaller index in case of equality. Since
\begin{equation}
 \theta(x_i)\le\theta(x_l)+\frac{Ch}L\left|\frac{x_i-x_j}h\right|,
\end{equation}
the error incurred in using $\theta(x_l)$ as an upper bound is
$\lesssim h^{-5/2}h/L$ after summation, by \eqref{e:commvel}.
Consider a configuration for which \eqref{e:soft} holds with
$P>3$ so large that $4L\le h^{-P}$. For each $l$ with
$\theta(x_l)>0$, we claim that
\begin{equation}\label{e:charge}
 \sum_{(i,j)\text{ assigned to }l}
 \left|\mathcal I_{a_R}\big(v_i,(x_i-x_j)/h\big)\right|
 \lesssim h^{-1/2+\delta-\eta}R^{1/2}a_R(v_l).
\end{equation}
For brevity, let $I_{ij}$ denote the absolute value in
\eqref{e:charge} and put $b=\br{v_l}$. We may count ties in both of
the following estimates. For $i=l$, it follows from
\eqref{e:commvel} and \eqref{e:soft} with $r=b$ that
\begin{equation}
\begin{aligned}
 \sum_{\substack{j\ne l\\ \br{v_j}\le b}}I_{lj}
 &\lesssim R^{-m} b^{m-1}\br{b/R}^{-J}
 \sum_{j:\,|v_j|\le b}\br{(x_l-x_j)/h}^{-K}\\
 &\lesssim h^{-1/2+\delta-\eta}R^{-m}b^{m+1/2}\br{b/R}^{-J}.
\end{aligned}
\end{equation}
For $j=l$, the velocity in \eqref{e:commvel} is that of the
slower particle. Summing over dyadic $r\ge1$ and applying
\eqref{e:soft} with radius $2r$, we obtain
\begin{equation}
 \begin{aligned}
  \sum_{\substack{i\ne l\\ \br{v_i}\le b}} I_{il}
  &\lesssim R^{-m}\sum_{r\le b}r^{m-1}\br{r/R}^{-J}
  \sum_{i:\,r\le\br{v_i}<2r}\br{(x_i-x_l)/h}^{-K}\\
  &\lesssim h^{-1/2+\delta-\eta}R^{-m}
  \sum_{r\le b}r^{m+1/2}\br{r/R}^{-J}.
 \end{aligned}
\end{equation}
Splitting the dyadic sum at $R$ and taking $J>m+1$, we bound the two
contributions together by
\begin{equation}
 Ch^{-1/2+\delta-\eta}R^{-m}\min(b,R)^{m+1/2}
 \lesssim h^{-1/2+\delta-\eta}R^{1/2}a_R(v_l),
\end{equation}
proving \eqref{e:charge}.

By Lemma~\ref{l:count}, the contribution of the exceptional set is
$O(h^{D-5/2})$, which is $O(h^{m\beta})$ for $D\ge m\beta+5/2$.
Finally, $\mathbb E_t[\theta(x_1)a_R(v_1)]=Y(\tau)+O(h^{m\beta+4})$
by \eqref{e:crude} and the choice of $U$. Inserting \eqref{e:charge}
into \eqref{Yeq}, summing over $l$, and using symmetry, we conclude that
\begin{equation}
 \begin{aligned}
 |Y'(\tau)|&\lesssim\sqrt h\,h^{-1/2+\delta-\eta}R^{1/2}
 \mathbb E_t[\theta(x_1)a_R(v_1)]+h^{m\beta}\\
 &\lesssim h^{\delta-\eta-\beta/2}Y(\tau)+h^{m\beta}.
 \end{aligned}
\end{equation}
We have $Y(0)\lesssim R^{-m}\mathbb E_{t_h}\br{v_1}^m\lesssim R^{-m}$.
Since $\delta-\eta-\beta/2>0$ and $h^{m\beta}=R^{-m}$,
Gronwall's inequality and the bound for the discarded velocities
give \eqref{e:trunc}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:oneinstant}(i)]
Suppose the $m$-th moment is bounded at times $t_h$ along a
subsequence. Since $2m\delta>1-2\delta$, we may choose
$0<\beta<2\delta$ and then $0<\eta<\delta-\beta/2$ so that
$m\beta>1-2\delta+2\eta$. Using $a_R\gtrsim\mathbf1_{\{|v|>R\}}$
and taking $\sigma_h$ as in Lemma~\ref{l:short}, we find by
\eqref{e:fast} and Lemma~\ref{trunclem} with $B=1$ that
\begin{equation}
 h^{1-2\delta+2\eta}
 \lesssim\sup_{0\le\tau\le1}\mathbb E_{t_h+\sigma_h h\tau}
 [\mathbf1_{\{|x_1|\le h^{-1}\}}a_R(v_1)]
 \lesssim R^{-m}=h^{m\beta},
\end{equation}
a contradiction as $h\to0$.
\end{proof}

\begin{remark}\label{moments}
The weights in \eqref{weighted} need not give a uniform bound on
any positive velocity moment, even if the limiting probability
density is a Maxwellian. Indeed, let $a(x)=\pi^{-3/2}e^{-|x|^2}$,
$L=L(h)\to\infty$, $L\ge4$, and set
\begin{equation}
 g_h(x,v)=\bigg(1-\frac1{\log L}\bigg)a(x)a(v)
 +\frac1{\log L}a(x)L^{-3}a(v/L).
\end{equation}
Both products are Wigner functions of positive trace-one operators.
For the second, it suffices in \eqref{gaussmix} to take $v_0$
of covariance $(L^2-h)I/2$. Clearly, $g_h\to a\otimes a$ in
$L^1\cap L^2$. For $0<\epsilon<1$ and $m>0$, a change of variables gives
\begin{equation}
 \begin{aligned}
 \|\br v^{1/2+\epsilon}L^{-3}a(v/L)\|_2
 +\|\br v^{2+\epsilon}L^{-3}a(v/L)\|_\infty
 &\lesssim_\epsilon L^{-1+\epsilon},\\
 \int |v|^m g_h(x,v)\dd x\dd v
 &\ge\frac{L^m}{\log L}\int |v|^m a(v)\dd v\longrightarrow\infty.
 \end{aligned}
\end{equation}
Taking tensor products, we thus have the bounds \eqref{weighted}
with $\epsilon_1=\epsilon_2=\epsilon$ and the analogue of
\eqref{e:core} at every level at time zero. By Theorem~\ref{t:heavy},
the cycle regularity condition fails on every fixed time interval
$[0,T]$.
\end{remark}

\subsection{Proof of Theorem~\ref{t:oneinstant}(ii)}\label{s:res}

For part (ii), we again use exchange symmetry to estimate how long
fast particles remain in a bounded region. We may take $5/4<s<3/2$
throughout this subsection.
\begin{lemma}\label{l:res}
Under the hypotheses of Theorem~\ref{t:oneinstant} with $5/4<s<3/2$,
for $R\geq1$,
\begin{equation}\label{e:res}
 \int_0^T\mathbb E_t[
 \mathbf{1}_{\{|v_1|\geq R\}}\br{x_1}^{-3}]\dd t
 \leq C_T(R^{-1}+\sqrt h).
\end{equation}
\end{lemma}
\begin{proof}
Let $\chi$ and $\theta$ be smooth nonnegative cutoffs, with $\chi$
supported in $1/2\le|v|\le4$ and equal to one on $1\le|v|\le2$,
and $0\le\theta\le1$ supported in the ball of radius two and
equal to one on the unit ball. For $r,L\ge1$, we set
\begin{equation}
 F_L(x)=\theta(x/L)\nabla\br x,\qquad
 a_{r,L}(x,v)=F_L(x)\cdot \frac v r\chi(v/r).
\end{equation}
Note that $\|F_L\|_2\lesssim L^{3/2}$ and $\|\nabla F_L\|_2\lesssim
L^{1/2}$. Since
\begin{equation}
 v\cdot\nabla^2\br x\,v
 =\frac{|v|^2}{\br x}-\frac{(x\cdot v)^2}{\br x^3}
 \ge\frac{|v|^2}{\br x^3},
\end{equation}
it follows from $|\nabla_x[\theta(x/L)]|\lesssim L^{-1}$ and $\br
x^{-3}\le L^{-3}$ for $|x|\ge L$ that
\begin{equation}
 v\cdot\nabla_x a_{r,L}\geq
 r\mathbf{1}_{\{r\leq|v|\leq 2r\}}\br{x}^{-3}
 -C(r/L)\mathbf{1}_{\{r/2\leq |v|\leq4r\}} .
\end{equation}
We estimate the interaction in the derivative of the expectation
of $a_{r,L}$ using \eqref{source}. The test function $J$ is a constant multiple of
$F_L(x)\cdot r^3 b(ru)$, where $b$ is a fixed Schwartz function.
Recalling the definition of $V$ in \eqref{intro:first}, we shall use
\begin{equation}\label{potentialdiff}
 |V(z,u)|\lesssim_m |u|\br{u}^m\br z^{-m}
\end{equation}
for any $m\geq0$. Indeed, we apply the fundamental theorem of calculus and use
$\br z\lesssim\br{z+\theta u}\br u$ for $|\theta|\le1/2$.
For the core term, we need the restriction to $u_2=0$.
As in \eqref{offset}, by \eqref{e:core},
\begin{equation}
 \sup_{u,a}\left\|D_{\bfx}^s\int e^{\ii(u\cdot v_1+a\cdot v_2)}
 F_{2,\id}(\bfx,\bfv)\dd\bfv\right\|_{L^2_{\bfx}}
 \le\|D_{\bfx}^s F_{2,\id}\|_{L^2_{\bfx}L^1_{\bfv}}\lesssim1 ,
\end{equation}
and dominated convergence gives continuity in $(u,a)$ with
values in the spatial Sobolev space. Since $2s-3/2>1$,
Lemma~\ref{l:trace} with $\lambda=1$ bounds the $L^2_x$ norm
of the difference of the two translates of the core term in the numerator of \eqref{odd} by $Ch|z|$.
Its contribution to the pairing is therefore bounded by
\begin{equation}
 C\sqrt h\,\|F_L\|_2\int |z|r^3|b(ru)V(z,u)|\dd z\dd u
 \lesssim \sqrt h\,L^{3/2}/r .
\end{equation}

For the transposition term, we first make the change of variables
$X=x-hz/2$. Up to the prefactor in \eqref{source}, the integrand is
\begin{equation}\label{centerintegrand}
 F_L(X+hz/2)\cdot r^3 b(ru)\,V(z,u)\,
 G_{2,(12)}(X-hu/4,X+hu/4,-z+u/2,z+u/2).
\end{equation}
We average with the integrand at $-z$, using that $V(-z,u)=-V(z,u)$
and applying Lemma~\ref{l:sym}. With the notation
\begin{equation}
 F_\pm=F_L(X\pm hz/2),\qquad
G_\pm=G_{2,(12)}(X\mp hu/4,X\pm hu/4,u/2-z,u/2+z),
\end{equation}
we decompose the resulting difference as
\begin{equation}
 F_+G_+-F_-G_-=(F_+-F_-)G_++F_-(G_+-G_-).
\end{equation}
Since we have kept $X$ fixed, the translations in $G_+-G_-$ are
of size $h|u|/2$ in each spatial variable. In view of the factor
$b(ru)$ in \eqref{centerintegrand}, the resulting factor of $|u|$
gives a gain of $r^{-1}$ in \eqref{scaledb} below. Indeed,
by the fundamental theorem of calculus and Lemma~\ref{l:trace},
\begin{equation}
 \begin{aligned}
 \|F_+-F_-\|_{L^2_X}
 &\le h|z|\|\nabla F_L\|_2\lesssim h|z|L^{1/2},\\
 \|G_+-G_-\|_{L^2_X}
 &\lesssim h|u|\|D_{\bfp}^sG_{2,(12)}(\cdot,\bfq)\|_{L^2_{\bfp}},
 \qquad \bfq=(u/2-z,u/2+z).
 \end{aligned}
\end{equation}
Finally, for $j=0,1$, we have
\begin{equation}\label{scaledb}
 \big\||u|^j\br{z}r^3 b(ru)V(z,u)\big\|_{L^2_{z,u}}
 \lesssim r^{1/2-j}.
\end{equation}
Indeed, using \eqref{potentialdiff} with $m=3$ and making the
change of variables $u'=ru$, we bound the square of the
left-hand side by
\begin{equation}
 Cr^{6-3-2(j+1)}\int \br z^{-4}\dd z
 \int |u'|^{2(j+1)}\br{u'}^6|b(u')|^2\dd u'
 \lesssim r^{1-2j}.
\end{equation}
Consequently, using
$\dd z\dd u=\dd q_1\dd q_2$ and applying Cauchy--Schwarz first in
$X$ and then in $(z,u)$, we bound the transposition contribution by
\begin{equation}
 \begin{aligned}
  &C\sqrt h\int \big(L^{1/2}|z|+L^{3/2}|u|\big)r^3|b(ru)V(z,u)|
  \|D_{\bfp}^sG_{2,(12)}(\cdot,\bfq)\|_2\dd z\dd u\\
  &\qquad\lesssim\sqrt h\big(L^{1/2} r^{1/2}+L^{3/2}r^{-1/2}\big).
 \end{aligned}
\end{equation}
Integrating in physical time, using boundedness of $a_{r,L}$ at
the endpoints, and dividing by $r$, we conclude that
\begin{equation}
 \begin{aligned}
  \int_0^T\mathbb E_t[\mathbf1_{\{r\le|v_1|\le 2r\}}\br{x_1}^{-3}]\dd t
  &\lesssim_T \frac1r+\frac1L\int_0^T\mathbb P_t(r/2\le|v_1|\le4r)\dd t
  \\
  &\quad+\sqrt h\left((L/r)^{1/2}+(L/r)^{3/2}\right),
 \end{aligned}
\end{equation}
where we have absorbed the core term using $r\ge1$.
We sum over $r=2^jR$, $j\ge0$, keeping the \emph{same} $L$ for
each shell. By Tonelli's theorem and bounded overlap,
\begin{equation}
\begin{aligned}
 &\frac1L\sum_{j\ge0}\int_0^T
 \mathbb P_t(2^{j-1}R\le|v_1|\le 2^{j+2}R)\dd t\\
 &\qquad=\frac1L\int_0^T\mathbb E_t\sum_{j\ge0}
 \mathbf1_{\{2^{j-1}R\le|v_1|\le2^{j+2}R\}}\dd t
 \le\frac{4T}L .
\end{aligned}
\end{equation}
Summing the remaining geometric series, we obtain
\begin{equation}\label{e:resopt}
 C_T\left(R^{-1}+L^{-1}
 +\sqrt h\left[(L/R)^{1/2}+(L/R)^{3/2}\right]\right)
\end{equation}
as an upper bound for the left-hand side of \eqref{e:res}.
Taking $L=R$ completes the proof of \eqref{e:res}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:oneinstant}(ii)]
Suppose $f_0\ne0$. Since $\delta>1/4$, we may take
$R=h^{-1/2}$ in \eqref{e:fast}. Applying this bound on each of
the $\lfloor T/h\rfloor$ successive intervals of length $h$ and
returning to physical time, we find by Lemma~\ref{l:res} that
\begin{equation}
 (T-h)h^{1-2\delta+2\eta}
 \lesssim\int_0^T\mathbb E_t
 [\br{x_1}^{-3}\mathbf1_{\{|v_1|>h^{-1/2}\}}]\dd t
 \lesssim_T\sqrt h .
\end{equation}
Choosing $0<\eta<\delta-1/4$, we arrive at a contradiction.
\end{proof}

\subsection{The zero limiting datum}
We conclude by showing that the analytic conditions of
\cite[Sec.~1.1]{CH} can be satisfied by the exact interacting
dynamics if one allows zero as the weak limit in \cite[(1.21)]{CH}.
The idea is to let the mass escape to infinity in both position and
velocity.

\begin{proposition}\label{p:zero}
Fix $T<\infty$ and a real even Schwartz potential. There exists
a sequence of mixed product initial states $\Gamma_N(0)$ such
that, for the solutions of \eqref{e:hn}, the full Wigner functions
are strictly positive on $[0,T]$ and the marginals satisfy
\cite[(1.12)--(1.20)]{CH} with only the core term. Moreover, for
each fixed $k$, $f_k\to0$ strongly in $L^2$, uniformly on $[0,T]$.
\end{proposition}
\begin{proof}
In this proof, constants may depend on $N,T$. For $R\ge1$, let
$w_R(z)=c_m R^{-3}\br{z/R}^{-m}$ have unit mass on $\R^3$, with
$m$ a sufficiently large fixed integer, say $m=40$. Averaging
the projectors onto the wave functions \eqref{coherent} against
$w_R(x_0)w_R(v_0)\dd x_0\dd v_0$, we obtain a positive trace-one
operator with Wigner function
\begin{equation}
 g_R(x,v)=(\pi h)^{-3}\iint e^{-(|x-x_0|^2+|v-v_0|^2)/h}
 w_R(x_0)w_R(v_0)\dd x_0\dd v_0.
\end{equation}
By the inequality $\br{(x+y)/R}\lesssim\br{x/R}\br{y/R}$ and
Gaussian integration,
\begin{equation}\label{gRderiv}
 g_R\asymp w_R(x)w_R(v),\qquad
|\pa^\alpha g_R|\leq C_\alpha R^{-|\alpha|}g_R,
\end{equation}
where in the second estimate we have moved the derivatives onto the
two factors of $w_R$.
With $F_R=g_R^{\otimes N}$ as initial datum, we write the full
Wigner function in freely transported coordinates as
$G(t)=S_N(-t)f_N(t)$, where $S_N(t)F(\bfx,\bfv)=F(\bfx-t\bfv,\bfv)$.
For $i<j$, let $q_{ij}\in\R^{3N}$ be given by
$(q_{ij})_i=q$, $(q_{ij})_j=-q$, and $(q_{ij})_\ell=0$ for
$\ell\notin\{i,j\}$. Conjugating
the full Wigner equation by the free transport, we find that
$\pa_tG=\mathcal A(t)G$, where
\begin{equation}\label{fulltranslation}
 \begin{aligned}
 \mathcal A(t)U(\bfx,\bfv)
 &=-\frac{\ii}{(2\pi)^3\sqrt h}\sum_{i<j}\int
 e^{\ii q\cdot(x_i-x_j+t(v_i-v_j))/h}\wh\phi(q)\\
 &\qquad\times\sum_{\sigma=\pm1}\sigma
 U(\bfx+\sigma tq_{ij}/2,\bfv-\sigma q_{ij}/2)\dd q .
 \end{aligned}
\end{equation}
For the norm $\|U\|_*=\sup |U|/F_R$, we shall use the two estimates
\begin{equation}
 \|\mathcal A(t)U\|_*\leq C_{N,T}\|U\|_*,
 \qquad \|\mathcal A(t)F_R\|_*\leq C_{N,T}/R .
\end{equation}
Let $Z_\theta=(\bfx+\theta t q_{ij},\bfv-\theta q_{ij})$. Since only
particles $i,j$ are translated, it follows from \eqref{gRderiv} that
\begin{equation}
 F_R(Z_\theta)\lesssim_T\br q^{4m} F_R(\bfx,\bfv),
 \qquad |\theta|\le1/2 .
\end{equation}
Inserting this bound into \eqref{fulltranslation} proves the first
inequality. For the second, we use the derivative bound in
\eqref{gRderiv} to obtain
\begin{equation}
\begin{aligned}
 |F_R(Z_{1/2})-F_R(Z_{-1/2})|
 &\le\int_{-1/2}^{1/2}
 |q_{ij}\cdot(t\nabla_{\bfx}-\nabla_{\bfv})F_R(Z_\theta)|\dd\theta\\
 &\lesssim_T R^{-1}|q|\br q^{4m}F_R(\bfx,\bfv).
\end{aligned}
\end{equation}
Consequently,
\begin{equation}
 \|\mathcal A(t)F_R\|_*
 \lesssim_T \frac{N(N-1)}{R\sqrt h}
 \int |q|\br q^{4m}|\wh\phi(q)|\dd q
 \lesssim_{N,T} R^{-1}.
\end{equation}
Applying the second inequality to the innermost factor and the
first to all the others, we obtain for every $j\ge1$,
\begin{equation}
 \left\|\int_{0<t_j<\cdots<t_1<t}
 \mathcal A(t_1)\cdots\mathcal A(t_{j-1})\big[\mathcal A(t_j)F_R\big]\,
 \dd t_j\cdots\dd t_1\right\|_*
 \le\frac{t^j}{j!}\,C_{N,T}^{j-1}\frac{C_{N,T}}{R}.
\end{equation}
The time-ordered series therefore converges absolutely pointwise and
in $L^2$ and gives the exact solution by uniqueness in $L^2$, since
the interaction is bounded there for fixed $N,h$. Changing $q$ to
$-q$ in \eqref{fulltranslation} after complex conjugation, we see
that each term is real. Summing over $j\ge1$, we conclude that
\begin{equation}\label{uniformdifference}
 \sup_{0\le t\le T}\|G(t)-F_R\|_*
 \le\frac{e^{C_{N,T}T}-1}{R}.
\end{equation}
For the spatial derivatives, a bound uniform in $R$ suffices.
Differentiating the phase in $\mathcal A(t)$ up to $2N$ times
produces a factor bounded by $C_{N,h}\br q^{2N}$, still integrable
against $\br q^{4m}|\wh\phi(q)|$. By the Leibniz rule,
\begin{equation}
 \sum_{|\alpha|\le 2N}\|\pa_{\bfx}^\alpha\mathcal A(t)U\|_*
 \le C_{N,T}\sum_{|\alpha|\le 2N}\|\pa_{\bfx}^\alpha U\|_* .
\end{equation}
Applying the preceding estimate term by term in the series and
recalling \eqref{gRderiv}, we obtain the bound
\begin{equation}
 \sum_{|\alpha|\le 2N}\|\pa_{\bfx}^\alpha G(t)\|_*
 \le \sum_{j\ge0}\frac{(C_{N,T}t)^j}{j!}
 \sum_{|\alpha|\le 2N}\|\pa_{\bfx}^\alpha F_R\|_*
 \lesssim_{N,T}1 .
\end{equation}
Returning to the original coordinates and integrating out $N-k$
particles gives the estimate
\begin{equation}\label{productdecay}
 \left|\prod_{j=1}^k(1-\Delta_{x_j})f_k(t)\right|
 \leq C_{N,T}\prod_{j=1}^k w_R(x_j-tv_j)w_R(v_j).
\end{equation}
The same bound holds without derivatives. For each factor in
\eqref{productdecay}, we have
\begin{equation}
\begin{aligned}
 b_R(x,v)&\coloneqq w_R(x-tv)w_R(v)
 \lesssim_T R^{-6}\br{x/R}^{-m/2}\br{v/R}^{-m/2},\\
 \|\br v^\sigma b_R\|_{L^2_xL^p_v}
 &\lesssim_T R^{-6+\sigma+3/2+3/p},
 \qquad 0\le\sigma\le5/2,\quad 1\le p\le\infty .
\end{aligned}
\end{equation}
In particular,
\begin{equation}
 \|b_R\|_{L^2_xL^1_v}\lesssim_T R^{-3/2},\qquad
 \|\br v b_R\|_2\lesssim_T R^{-2},\qquad
 \|\br v^{5/2}b_R\|_{L^2_xL^\infty_v}\lesssim_T R^{-2}.
\end{equation}
Lower spatial orders follow by convolution with integrable Bessel
kernels. Enlarging $C_{N,T}\ge1$ to cover the finitely many levels
$1\le k\le N$, we see from \eqref{productdecay} and the preceding
estimates that each of the three norms in \cite[(1.14)--(1.16)]{CH}
is bounded by $C_{N,T}R^{-3k/2}$. We now choose
\begin{equation}
 R=R_N\ge\max\{1,\,2(e^{C_{N,T}T}-1),\,(NC_{N,T})^{2/3}\}.
\end{equation}
Then $G(t)\ge F_R/2$ on $[0,T]$ by \eqref{uniformdifference}, and
the three norms are at most $1/N$ at every level. This completes
the proof.
\end{proof}


\begin{thebibliography}{BBCRV08}
\rightskip=0pt plus 2em\relax
\bibitem[BGGL16]{BGGL} C.~Bardos, I.~M.~Gamba, F.~Golse and C.~D.~Levermore,
\emph{Global solutions of the Boltzmann equation over $\mathbb R^D$ near global Maxwellians with small mass},
\href{https://doi.org/10.1007/s00220-016-2687-7}{Comm. Math. Phys. \textbf{346} (2016), 435--467}, \mbox{\href{https://arxiv.org/abs/1409.1430v1}{arXiv:1409.1430v1}}.
\bibitem[BBCRV08]{BBCRV} J.~A.~Barcel\'o, J.~M.~Bennett, A.~Carbery, A.~Ruiz and M.~Cruz Vilela,
\emph{A note on weighted estimates for the Schr\"odinger operator},
\href{https://doi.org/10.5209/rev_REMA.2008.v21.n2.16405}{Rev. Mat. Complut. \textbf{21} (2008), 481--488}.
\bibitem[BG13]{BRG} C.~L.~Benavides-Riveros and J.~M.~Gracia-Bond\'ia,
\emph{Physical Wigner functions},
\href{https://doi.org/10.1103/PhysRevA.87.022118}{Phys. Rev. A \textbf{87} (2013), 022118}, \mbox{\href{https://arxiv.org/abs/1207.0062v3}{arXiv:1207.0062v3}}.
\bibitem[BCEP04]{B04} D.~Benedetto, F.~Castella, R.~Esposito and M.~Pulvirenti,
\emph{Some considerations on the derivation of the nonlinear quantum Boltzmann equation},
\href{https://doi.org/10.1023/B:JOSS.0000037205.09518.3f}{J. Stat. Phys. \textbf{116} (2004), 381--410}, \mbox{\href{https://arxiv.org/abs/math-ph/0301025v1}{arXiv:math-ph/0301025v1}}.
\bibitem[BCEP05]{BCEP} D.~Benedetto, F.~Castella, R.~Esposito and M.~Pulvirenti,
\emph{On the weak-coupling limit for bosons and fermions},
\href{https://doi.org/10.1142/S0218202505000984}{Math. Models Methods Appl. Sci. \textbf{15} (2005), 1811--1843}, \mbox{\href{https://arxiv.org/abs/math/0503319v1}{arXiv:math/0503319v1}}.
\bibitem[BCEP08]{B08} D.~Benedetto, F.~Castella, R.~Esposito and M.~Pulvirenti,
\emph{From the $N$-body Schr\"odinger equation to the quantum Boltzmann equation: a term-by-term convergence result in the weak coupling regime},
\href{https://doi.org/10.1007/s00220-007-0347-7}{Comm. Math. Phys. \textbf{277} (2008), 1--44}.
\bibitem[BPS13]{BPS} A.~V.~Bobylev, M.~Pulvirenti and C.~Saffirio,
\emph{From particle systems to the Landau equation: a consistency result},
\href{https://doi.org/10.1007/s00220-012-1633-6}{Comm. Math. Phys. \textbf{319} (2013), 683--702}, \mbox{\href{https://arxiv.org/abs/1207.5987v1}{arXiv:1207.5987v1}}.
\bibitem[CHo23]{H23} T.~Chen and M.~Hott,
\emph{On the emergence of quantum Boltzmann fluctuation dynamics near a Bose--Einstein condensate},
\href{https://doi.org/10.1007/s10955-023-03082-x}{J. Stat. Phys. \textbf{190} (2023), 85}, \mbox{\href{https://arxiv.org/abs/2106.03825v5}{arXiv:2106.03825v5}}.
\bibitem[CHo25]{H25} T.~Chen and M.~Hott,
\emph{Derivation of renormalized Hartree--Fock--Bogoliubov and quantum Boltzmann equations in an interacting Bose gas},
\href{https://doi.org/10.1016/j.jfa.2025.111096}{J. Funct. Anal. \textbf{289} (2025), 111096}, \mbox{\href{https://arxiv.org/abs/2401.06298v3}{arXiv:2401.06298v3}}.
\bibitem[CG15]{CG} X.~Chen and Y.~Guo,
\emph{On the weak coupling limit of quantum many-body dynamics and the quantum Boltzmann equation},
\href{https://doi.org/10.3934/krm.2015.8.443}{Kinet. Relat. Models \textbf{8} (2015), 443--465}, \mbox{\href{https://arxiv.org/abs/1412.1775v1}{arXiv:1412.1775v1}}.
\bibitem[CH23]{CH} X.~Chen and J.~Holmer,
\emph{The derivation of the Boltzmann equation from quantum many-body dynamics}, \mbox{\href{https://arxiv.org/abs/2312.08239v2}{arXiv:2312.08239v2}} (2023).
\bibitem[EMS09]{EMS} L.~Erd\H os, A.~Michelangeli and B.~Schlein,
\emph{Dynamical formation of correlations in a Bose--Einstein condensate},
\href{https://doi.org/10.1007/s00220-009-0828-y}{Comm. Math. Phys. \textbf{289} (2009), 1171--1210}, \mbox{\href{https://arxiv.org/abs/0808.0207v1}{arXiv:0808.0207v1}}.
\bibitem[ESY04]{ESY} L.~Erd\H os, M.~Salmhofer and H.-T.~Yau,
\emph{On the quantum Boltzmann equation},
\href{https://doi.org/10.1023/B:JOSS.0000037224.56191.ed}{J. Stat. Phys. \textbf{116} (2004), 367--380}, \mbox{\href{https://arxiv.org/abs/math-ph/0302034v1}{arXiv:math-ph/0302034v1}}.
\bibitem[GSR05]{GSR} F.~Golse and L.~Saint-Raymond,
\emph{Hydrodynamic limits for the Boltzmann equation},
\href{https://www.rivmat.unipr.it/fulltext/2005-4ss/pdf/01.pdf}{Riv. Mat. Univ. Parma (7) \textbf{4**} (2005), 1--144}.
\bibitem[GPTW26]{GPTW} M.~P.~Gualdani, N.~Pavlovi\'c, J.~Toyota and D.~Wynter,
\emph{From the quantum Boltzmann operator to the quantum Landau operator},
\href{https://doi.org/10.1063/5.0333467}{J. Math. Phys. \textbf{67} (2026), 101503}, \mbox{\href{https://arxiv.org/abs/2511.19823v1}{arXiv:2511.19823v1}}.
\bibitem[Nor28]{N} L.~W.~Nordheim,
\emph{On the kinetic method in the new statistics and its application in the electron theory of conductivity},
\href{https://doi.org/10.1098/rspa.1928.0126}{Proc. Roy. Soc. London A \textbf{119} (1928), 689--698}.
\bibitem[Pau22]{Paul} T.~Paul,
\emph{Husimi, Wigner, T\"oplitz, quantum statistics and anticanonical transformations}, \mbox{\href{https://arxiv.org/abs/2207.10322v1}{arXiv:2207.10322v1}} (2022).
\bibitem[Ros]{comp} M.~Rosenzweig,
\emph{Fast particles and cycle regularity in the quantum Boltzmann limit}, in preparation.
\bibitem[RV94]{RV} A.~Ruiz and L.~Vega,
\emph{Local regularity of solutions to wave equations with time-dependent potentials},
\href{https://doi.org/10.1215/S0012-7094-94-07636-9}{Duke Math. J. \textbf{76} (1994), 913--940}.
\bibitem[Seo19]{Seo} I.~Seo,
\emph{A note on the Schr\"odinger smoothing effect},
\href{https://doi.org/10.1002/mana.201800502}{Math. Nachr. \textbf{292} (2019), 2481--2487}, \mbox{\href{https://arxiv.org/abs/1811.05112v3}{arXiv:1811.05112v3}}.
\bibitem[UU33]{UU} E.~A.~Uehling and G.~E.~Uhlenbeck,
\emph{Transport phenomena in Einstein--Bose and Fermi--Dirac gases. I},
\href{https://doi.org/10.1103/PhysRev.43.552}{Phys. Rev. \textbf{43} (1933), 552--561}.
\end{thebibliography}
\end{document}